\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\bL}{\overline L}
\newcommand{\ip}[1]{\left\langle #1\right\rangle}
\newcommand{\ep}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\newcommand{\cF}{\mathcal F}
\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\HS}{\mathrm{HS}}
\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Conformal symmetry and states invisible to disks in critical percolation},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, Virasoro algebra, Riemann surfaces, sewing, Ward identities}}
\title{\bfseries Conformal symmetry and states invisible\\to disks in critical percolation}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25772893}{\nolinkurl{https://doi.org/10.5281/zenodo.25772893}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
Consider critical triangular site percolation on closed Riemann surfaces. We construct two commuting Virasoro actions of central charge zero at each circle of a cut, on all finite radial grades of the exact cluster densities. We show that even two fixed tori detect infinitely many states invisible to disk tests on both sides. The quotient carrying these states contains a highest-weight vector whose descendants force exponential growth of the trace norm at short lengths. We also prove real analyticity on framed smooth surfaces and give the Ward differentials and finite coordinate jets of individual expansion coefficients. A continuous operation on states with several circles closes a handle. Operators on a single circle that preserve the shared cluster names can lose the result of this operation.
\end{abstract}

\section{What is measured at a cut}

Cut a closed surface along a separating circle. If one side is a disk, the marked connections on that side can be tested against an exterior of any genus. Suppose instead that each side carries a handle. Can the disk measurements, made on both sides and at every scale, determine the pairing of the two pieces?

The answer is negative. In one example on two fixed tori, each side has zero pairing with every disk through order $85/4$, yet the two sides have a positive coefficient at precisely that order. One can impose the disk cancellations through any larger finite order by adjusting the two linear combinations of marked configurations. In the completed space one obtains an entire family of states invisible at every length. Both chiral halves of the conformal symmetry act on the algebraic sum of the finite grades of the invisible quotient. This sum is dense in the realization with trace-norm reconstruction.

\subsection{The diagrams}

Throughout we use critical independent triangular sites with open probability $1/2$.
The density for a partition of the marked points is the intrinsic one of
\cite[Section~1 and Appendix~A]{Surface}. The marked sites must be open, with two in the same open cluster precisely when they belong to the same block. Each block has size at least two. Divide by the open one-arm probability $\pi_\delta(1)$ once for each mark at mesh $\delta$. A prescribed local coordinate $z$ gives the additional factor $|dw/dz|^x$ in a flat mesh chart $w$, where $x=5/48$. Holding the surface, marks and frames fixed, first take the mesh limit. Use density one for no marks.

Take two such diagrams, each with $k$ numbered disjoint closed coordinate disks extending a little farther, clear of the marks. The surfaces are compact and may have several connected components. Each side specifies private blocks of size at least two and $r$ ordered shared names. Each shared name occurs at least once on each side. Matching names combine into a single block, and different names must stay distinct. Denote the two pieces by $U,V$. Attach positive extra lengths $a,b$ and real angles $u,v$, one entry per disk. For $X=(U,a,u)$ and $Y=(V,b,v)$ write $K(X,Y)$ for the density on the surface obtained by sewing with
\[
 z_j y_j=p_j,\qquad p_j=\exp(-a_j-b_j+\ii(u_j+v_j)).
\]
Here $z_j,y_j$ are the disk coordinates. We set the pairing to zero for mismatched counts and extend bilinearly. At one circle we call the test a disk test when the component carrying the circle has genus zero. The example above uses no shared names.

\subsection{The results}

Increase the lengths by $t_j$ and the angles by $\theta_j$. The expansion terms have the form
\[
 \prod_{j=1}^k e^{-\rho_j t_j+\ii\ell_j\theta_j}t_j^{d_j},
 \qquad \rho_j\ge0,\quad \ell_j\in\Z,\quad d_j\in\Z_{\ge0}.
\]
We use the fixed orders in \cite{Surface} and their recovery by smooth sums in \cite{Sewing}. An order and spin vector $\alpha=(\rho,\ell)$ specifies a joint grade. Its finite-dimensional state space remembers the pairings with all the test diagrams. In Sections~\ref{sec:joint} and \ref{sec:shifts} we realize the pairings as
\[
 K(X+t+\theta,Y)=f(Y)S(t)R(\theta)i(X)
\]
in a single Hilbert space for each $k$. Here $i(X)$ is a state, $f(Y)$ is a continuous linear functional, and $S$ and $R$ implement the indicated length and angle shifts. Smooth spectral sums with independent cutoffs converge in trace norm when all $t_j$ stay bounded below by a positive constant. This extends the single-circle operator result of \cite{Sewing}. On a joint grade write $H_j=\rho_j I+N_j$ with $N_j$ nilpotent, and $J_j=\ell_j I$, so the evolution there is $\prod_j \exp(-t_j H_j+\ii\theta_j J_j)$.

Theorem~\ref{geometry:variation} gives real analyticity on smooth framed surfaces and the Ward poles of weight $5/96$. At an end of a pinching collar, a coefficient of order $\rho_j$ uses only the embedding jet of degree $\lfloor\rho_j\rfloor+1$. Theorem~\ref{modes:actions} gives two Virasoro actions of charge zero per circle on the algebraic sum of the joint grades, with zero modes $(H_j\pm J_j)/2$.

At $k=1,r=0$ let $D_0$ be the closed span of the disk states and $A_0$ the common kernel of the disk functionals. By Theorem~\ref{tori:pair} and its consequences the quotient $A_0/(A_0\cap D_0)$ has nonzero spin-zero grades at orders $((4n+8)^2-1)/12$ for every $n\ge2$. For its induced evolution $S_{\rm q}$, Theorem~\ref{growth:thm} gives
\[
 \liminf_{t\downarrow0}t\log\|S_{\rm q}(t)\|_1\ge\frac{4\pi^2}{27}.
\]
Here $\|\cdot\|_1$ denotes the trace norm. The grade with $n=4$ suffices. Its two weights constrain the possible relations among descendants.

Finally, consider a cut leaving a connected surface with two circles. Theorem~\ref{closure:theorem} gives a Banach space for each number of circles on which one can close any pair continuously. The graded spaces agree with the Hilbert construction. Theorem~\ref{cups:connected} explains the need to keep the two circles together. A sequence of connected spheres with two ordinary marks induces operators tending to zero on the single-circle spaces, even with all shared counts retained. Yet the corresponding torus densities stay bounded away from zero. The operators in this example preserve the given names. The conclusion leaves room for a construction that exposes additional cluster information at the cut.
\section{Independent shifts at several circles}\label{sec:joint}

An exterior can join a cluster at one circle to a cluster at another.
We therefore record the connections at all the circles together.
To propagate through a positive distance at every circle we can
choose the recording bands thinner than the shortest distance.
This argument loses its bound as soon as one circle stays fixed.
We will change the Hilbert norm by integrating over the possible
positions of all the circles. The weight in this integral allows
arbitrarily large differences between their displacements.

We extend the one-circle construction of
\cite[Theorem~2.1 and Section~2]{Disk}. Fix $k\ge1$ and take
$X=(U,a,u)$ and $Y=(V,b,v)$ as above. The surfaces may be disconnected.
The $k$ numbered closed unit disks have disjoint extensions.
We use the exact partition test, with at least two marks per private
block and at least one mark on each side per shared name. Allow all
counts $r\ge0$, with zero for mismatches. In the prescribed frames
take disjoint mark disks of radii $l_i$ clear of the sewing disks,
with room to spare. Set
\[
 D_U=C_0^{\#\mathrm{marks}}\prod_i l_i^{-x},
 \qquad x=5/48,
\]
and similarly for $D_V$, with $C_0$ an absolute constant large enough
for the one-arm estimates below. Empty lists have cost one.

Write $\mathbb T=\R/(2\pi\Z)$ and $X[t,\theta]=(U,a+t,u+\theta)$
for $t\in[0,\infty)^k$ and $\theta\in\mathbb T^k$, with the same
convention for $Y$. Write $\id$ for the vector of ones and put
\[
 m(t)=\min_j t_j,\qquad d(t)=\max_j t_j-m(t).
\]
The offsets $a,b$ are strictly positive throughout.

\begin{theorem}[Propagation at a cut]\label{joint:realization}
For $0<c<x$ there is a separable complex Hilbert space $H$, an
orthogonal sum over $r$, with densely spanning rows $i(X)$ and
separating continuous linear functionals $f(Y)$, such that
\begin{align*}
 f(Y)i(X)&=K(X,Y),\\
 i(X[t,\theta])&=S(t)R(\theta)i(X),&
 f(Y[t,\theta])&=f(Y)S(t)R(\theta).
\end{align*}
The length shifts form a strongly continuous semigroup on the closed
orthant with $S(0)=I$. The twists form a commuting strongly continuous
unitary torus action. Both preserve $r$ and fix a common vacuum line.
For $D(h)=S(h\id)$ we have
\[
 \|S(t)\|\le(1+d(t))^{k/2},\qquad
 \|D(h)\|\le1,\qquad
 \|D(h)|_{\mathrm{vac}^{\perp}}\|\le e^{-ch}.
\]
On the full sum, $S(t)$ is trace class and continuous in trace norm
for $m(t)>0$. Uniformly for $m(b)\ge\ve>0$,
\[
 \|i(X)\|\le C_{k,c}D_U,\qquad
 \|f(Y)\|\le C_{k,c,\ve}D_V .
\]

For any $h>0$ the nonzero generalized eigenspaces of $D(h)$ split
into the same finite-dimensional joint blocks $\Pi_\alpha H$,
$\alpha=(\rho,\ell)\in\C^k\times\Z^k$. On such a block
\begin{equation}\label{joint:action}
 \begin{aligned}
 H_j&=\rho_j I+N_j,\qquad J_j=\ell_j I,\\
 S(t)R(\theta)&=e^{-t\cdot\rho+\ii\theta\cdot\ell}
                     \exp\Big(-\sum_j t_jN_j\Big),
 \end{aligned}
\end{equation}
where the $N_j$ are commuting nilpotents and $\Re\rho_j\ge0$.
Write $\rho_*=\sum_j\rho_j$, $\ell_*=\sum_j\ell_j$ and
$N_*=\sum_j N_j$ on each block. Apart from the vacuum we have
$\Re\rho_*\ge x$. For every $L\ge0$ there is $\eta_L>0$ such
that, as $T\to\infty$,
\begin{equation}\label{joint:finite}
 D(T)R(\phi\id)=
 \sum_{\alpha\,:\,\Re\rho_*\le L} e^{-T\rho_*+\ii\phi\ell_*}
                  e^{-T N_*}\Pi_\alpha
       + O_L(e^{-(L+\eta_L)T}).
\end{equation}
The sum is finite and the error is in operator norm, uniformly
in $\phi\in\mathbb T$.
After grouping by $(\rho_*,\ell_*)$ these are exactly the terms
of the full matrix of \cite[Proposition~4.1]{Surface}. The coefficient
of $T^0$ at each pair has rank the dimension of the grouped space.
The top degree is the largest $j$ with $N_*^j\ne0$ there.
\end{theorem}

The projection onto a block need not be orthogonal. In particular,
\eqref{joint:finite} alone leaves open whether the blocks span densely.
Section~\ref{sec:shifts} will use extra conditions in the construction
to recover operators by smooth sums.

\subsection{One record across all the rims}\label{joint:records}

Let $g=(s,\psi)\in G=\R^k\times\mathbb T^k$. Use separate planes
with coordinates $w^{(j)}$ and set
\[
 \begin{aligned}
 P_j&=e^{s_j-a_j+\ii(\psi_j+u_j)},&
       w^{(j)}&=P_j/z_j &&\text{on the row},\\
 Q_j&=e^{s_j+b_j+\ii(\psi_j-v_j)},&
       w^{(j)}&=Q_j y_j &&\text{on the column}.
 \end{aligned}
\]
Keep the row inside the circle of radius $|P_j|$ and the column
outside that of radius $|Q_j|$ in these charts. Insert the planar
annulus between them. Then $z_jy_j=P_j/Q_j=p_j$ and the circle
of radius $e^{s_j}$ is strictly between the cuts. The same physical
row $(U,P)$ may be read at many choices of $g$.

On a finite list, use the common grid construction of
\cite[Lemma~2.1]{Surface}. We can keep the exterior of each $U$
fixed even as $P$ changes, as in \cite[Section~9.1]{Sewing}.
Choose $\lambda>0$ small enough for all the chart extensions and
mark clearances. Use one mesh of $U$ down to cuts near
$|z_j|=1+2\lambda$, with prescribed mark developments. At each cut
insert a sphere annulus with coordinate $\zeta$ and disjoint
collars developed in $z_j=\zeta$ near $|\zeta|=1+2\lambda$
and $w^{(j)}=P_j/\zeta$ near $|\zeta|=1$. Continue on the plane grid
as far as necessary. Reuse the same piece for each occurrence of
the same physical parameter. In particular the growing regions
of one physical row coincide up to the smaller reading radius at
each rim. On each column prescribe the $Q_j y_j$ collars directly.

Matching grids have the same scale and phase. Cut along simple
lattice cycles winding once inside the overlaps, sampling each
identified site once. Distinct copies of a chart carry independent
colors even if their planar images overlap. For the chosen list
all margins are positive. Taking the mesh $\delta$ to zero before
removing the chart error gives $K$ for every prescribed closed
pairing, with divisor $\pi_\delta(1)$ per mark and the frame factors
of \cite[Theorem~A.1]{Surface}.

\paragraph{The information at the frontiers.}
For $l\ge1$ put $d_l=2^{-l}$. The reading at $(g,l)$ uses the union
of the $k$ bands
\[
 s_j+d_l<\log|w^{(j)}|\le s_j+2d_l .
\]
We use the record of \cite[Section~4.1]{Surface}. For conditioning
on a planar band and the resulting Hilbert space factorization see
Gandolfi \cite[Lemma~5.4 and Theorem~5.5]{Gand}, and for the cluster
transfer rule see Jacobsen and Saleur \cite[Appendix~A.1]{JS}.

Retain the full band configuration $W$. A transmitting component
is an open component of a band meeting both frontiers, defined by
adjacency to sites of the neighboring regions. Record the partition
of \emph{all} transmitting components by actual connections through
the processed region, including the bands. Flag its classes carrying
marks, partition the flagged classes by required equality, and
number the shared groups in order. Even two components on different
rims can already be in the same class. A component meeting only
the outgoing frontier has no earlier links.

As new regions are sampled, merge actual connections and reject any
merger of different demands. Before discarding a class which leaves
the frontier, check that if it carries marks it completes an entire
private demand in that class. Apply this check also in the initial
region, where every row mark is already present. A discarded
component cannot meet any later site. Thus joining the remaining
record to the whole column and checking the partition gives the
exact test, including the requirement of distinct final blocks.

Give $W$ its product law and the records over it counting measure,
including the sum over $r$. With $q$ transmitting components the
count is at most
\[
 \Bell(q)^2 2^q\sum_{r=0}^q(q)_r ,
\]
where $(q)_r$ is a falling factorial. Indeed the two partitions,
flags and ordered names suffice. The crossing estimate of
\cite[Section~4.1]{Surface}, using the quadratic cost of Aizenman
\cite[Section~3]{Aiz}, gives a tail $C'_l e^{-c_l n^2}$ for at
least $n$ transmissions in one band, uniformly in scale for
sufficiently fine mesh. If the total is at least $n$, one band
has at least $n/k$. This union bound and the
$O((q+1)\log(q+2))$ bound on the logarithm of the count show
that the record measure $\mu_{g,l}$ has mass at most $M_l\ge1$
depending only on $k,l$. The mesh threshold can depend on the
radii.

\paragraph{Comparison of readings.}
Denote by $J_{g,l}(X)$ the density of the surviving record relative
to $\mu_{g,l}$, including the row normalization. Pointwise this
is at most $D_U$ on every fixed finite list for fine enough
approximations. Each mark must send an arm across a fixed fraction
of its own disk, even when a private demand closes. These events
are independent of one another and of $W$. Apply the center ratio
of \cite[Lemma~A.4]{Surface}, increasing $C_0$ once. If
$2d_l<m(b)$ the averaged test on the remaining gaps and column
is bounded by $D_V$ for the same reason.

Choose $w_l>0$ with $\sum_l w_l^2M_l\le1$. For a finite set of
widths $\Lambda$ use the Gram form of the vectors
\begin{equation}\label{joint:stack}
 (w_l J_{g,l}(X))_{l\in\Lambda}
       \ \in\ \bigoplus_{l\in\Lambda}L^2(\mu_{g,l}).
\end{equation}
Write $n_g$ for the resulting seminorm, also in the limit below.
Thus $n_g(X)\le D_U$. Pairing a single density against the terminal
test gives the normalized lattice pairing exactly. Consequently
for every finite row combination $\xi$, Cauchy--Schwarz gives
in the limit
\begin{equation}\label{joint:column}
 |K(\xi,Y)|\le C_l D_V n_g(\xi),\qquad
 C_l=\sqrt{M_l}/w_l,\qquad 2d_l<m(b).
\end{equation}

Write $T(t,\theta)$ for the formal shift on rows and
$T(t)=T(t,0)$. For $m(t)>0$ compare $X$ at $g'=(s-t,\psi)$
with $X[t,0]$ at $g$. Their physical parameters $P_j$ agree.
Choose a source index $l$ with $2d_l<m(t)$. From this record
process the fresh gaps up to each requested target reading,
separately for each width. Given the target colors, the kernel
for an output record is the probability over the gaps of that
output. It is at most one relative to the target measure. Hence
the squared Hilbert--Schmidt norm from this source to the weighted
sum of targets is at most $M_l\sum_{j\in\Lambda}w_j^2M_j\le M_l$.
The target bands may overlap one another. Selecting the source
in \eqref{joint:stack} costs $1/w_l$. Composing with the map
taking the standard basis to a given list of source vectors gives
\begin{equation}\label{joint:gram}
 \sum_i n_g(T(t)\xi_i)^2\le
 C_l^2\big\|[\ip{\xi_i,\xi_j}_{g'}]_{ij}\big\|_{\mathrm{op}} .
\end{equation}
At unchanged radii equality of physical rows also gives
$n_g(T(0,\theta)\xi)=n_{(s,\psi+\theta)}(\xi)$.

Take a cluster point of all Gram entries in the product of their
bounded closed disks, setting unspecified entries temporarily to
zero. Direct the choices by increasing finite lists of parameters,
comparisons and widths and by vanishing errors in the prescribed
scalar pairings. Use the same finite $\Lambda$ throughout each
list, including every required source index. The common grids
above realize any finite selection. This leaves room to impose the
additional simultaneous comparisons of Section~\ref{sec:shifts}.
Positivity, \eqref{joint:column}, \eqref{joint:gram} and the angular
equalities pass to the limit. On one vector \eqref{joint:gram}
gives a bounded map after removal of null spaces and completion.
Applying it by density to finite orthonormal lists then gives
Hilbert--Schmidt norm at most $C_l$.

\subsection{A common norm for all reading positions}\label{joint:mean}

At each $g$ divide the preceding completion by the closed common
kernel of all column tests. The shift comparisons descend since
\begin{equation}\label{joint:transpose}
 K(T(t,\theta)\xi,Y)=K(\xi,Y[t,\theta]).
\end{equation}
Indeed this identity extends by density whenever the comparison
is bounded. Lifting orthogonally at the source and projecting at
the target preserves the Hilbert--Schmidt bound. Angular shifts
are isometries by the inverse comparison. The algebraic row span
modulo the radical of $K$ now embeds densely in every such space.
Call it $E$. All formal shifts, including those with some $t_j=0$,
act on $E$ by \eqref{joint:transpose}.

On each finite-dimensional $F\subset E$ the metric matrices $A_g$
lie in a compact subset of the positive definite cone. The row
costs bound them above on a basis, and finitely many separating
columns bound them below by \eqref{joint:column}. The input and
output in \eqref{joint:gram} use different positions. We recall
how to average the metrics while retaining this estimate.

Take a translation-invariant mean $M$ on all bounded functions
of $G$. For a finite list of generators average over the image,
with multiplicities, of an integer box of side $n$ in these
generators. Since $G$ is abelian, translation by a listed
generator changes the average of a function bounded by one by
at most $2/n$. Take a weak-star cluster point as the list increases
and $n\to\infty$. This requires no measurability of the Gram limits.

For each such family use the Karcher mean $\overline A$ given by
\begin{equation}\label{joint:karcher}
 M_g\log(\overline A^{-1/2}A_g\overline A^{-1/2})=0 .
\end{equation}
We use the comparison of \cite[Lemma~2.2]{Disk}. For the order
and compression properties see \cite[Theorems~6.3--6.4]{FlowPalfia}
and for the tensor identity for finite weighted means see
\cite[Lemma~2.1]{FlowSeo}. We recall the argument since the same
averaging variable must serve both sides of a shift.

Minimize $M_g\operatorname{Tr}\log^2(P^{-1/2}A_gP^{-1/2})$ over
positive definite $P$. The uniform spectral bounds on $A_g$ give
coercivity as an extreme eigenvalue of $P$ tends to zero or infinity,
and continuity is uniform on compact sets. A change of basis acts
on the normalized relative matrices by common unitary conjugation.
In coordinates making a minimizer $I$, differentiate along
$P=e^{vF_0}$ with $F_0$ Hermitian. Differentiation under the trace
gives $-2\operatorname{Tr}(F_0 M_g\log A_g)$ at zero, uniformly
justified by compactness. This gives \eqref{joint:karcher}.

Suppose $T^* B_g T\le C^2 A_g$ for a fixed nonzero linear map and
choose coordinates making both candidate means identities.
Set $b=\|T\|$ in these coordinates and $Z=T/b$. For $\delta>0$,
\begin{align*}
 Z^*(\log B_g)Z+(\log\delta)(I-Z^*Z)
 &\le\log\big(Z^* B_g Z+\delta(I-Z^*Z)\big)\\
 &\le\log\big((C/b)^2 A_g+\delta I\big).
\end{align*}
The first inequality compresses $B_g\oplus\delta I$ by the isometry
$v\mapsto(Zv,(I-Z^*Z)^{1/2}v)$, as in Jensen's operator inequality
\cite[Theorem~2.1]{FlowHansen}. Both inequalities follow by integrating
$(1+u)^{-1}I-(B+uI)^{-1}$ over $u>0$ to obtain $\log B$.
Compression of an inverse dominates the inverse of the compression
by the Schur complement, and inversion reverses order.
On a maximizing unit vector for $Z$ the $\log\delta$ term vanishes.
Average and let $\delta\downarrow0$ to get $0\le2\log(C/b)$.
Thus $b\le C$. Comparison of two solutions by the identity in
both directions proves uniqueness.

In coordinates with identity means, logarithms of dual metrics are
negative transposes and logarithms of tensor products are sums on
the respective factors. Hence the mean respects duals and tensor
products for the common variable $g$. Applying the operator
comparison from the scalar line to $T$ viewed as a vector in
the target tensored with the source dual gives the same comparison
for Hilbert--Schmidt norms.

For $F\subset F'$ the inclusion is pointwise isometric, hence
contractive on means. The restrictions of the larger means decrease
to a limiting form on $F$. Uniform bounds for vectors and functionals
persist by comparison from and to the scalar line, so the separating
columns keep this limit positive definite. For a fixed $F$ apply
the Hilbert--Schmidt comparison to $T(t)$ from $F'\supset F$ into
$F'+T(t)F'$. Use the source metric at $g'=(s-t,\psi)$ and target
metric at $g$. Translation invariance leaves the source mean unchanged.
Restrict to $F$ and $T(t)F$ with the induced metrics. The bound
$C_l$ persists, and both metrics converge on these fixed spaces
since the two enlargements are cofinal. Taking all $F$ gives
the same bound on the completion. The operator comparison in
both directions treats the angles. Distinct $r$ remain orthogonal
because the records retain $r$, the columns test one count at a
time, and finite direct sums of sector subspaces are cofinal.
Equation~\eqref{joint:karcher} respects these direct sums.

Complete and again divide by the common column kernel. Denote the
space and maps by $H_0,i_0,f_0,S_0,R_0$. The semigroup law for
strictly positive vectors and commutation with rotations hold
by density. In particular,
\begin{equation}\label{joint:first}
 \|i_0(\xi)\|_0\le\sup_g n_g(\xi),\qquad
 \sup_{m(t)\ge\ve}\|S_0(t)\|_{\HS}<\infty\quad(\ve>0).
\end{equation}
For the second estimate choose $2d_l<\ve$. We have used no uniform
bound as $\ve\downarrow0$.

\subsection{The diagonal spectrum and the vacuum}\label{joint:diagonal}

Smooth interpolation in collars at fixed positive clearances gives
continuity of scalar pairings under shifts by
\cite[Proposition~A.8]{Surface}. The row span is dense and the
columns span a dense subspace of the Hilbert dual by separation.
Thus \eqref{joint:first} gives weak operator continuity for $S_0$
in the interior. For $R_0$ the same test and unitarity give
strong continuity. Insert fixed shifts $\ve\id$ on both sides of
a variable interior shift. Approximating both outside factors in
Hilbert--Schmidt norm by finite-rank maps, with the middle uniformly
bounded on $m(t)\ge\ve$, gives trace class and trace-norm continuity
locally in the interior. Indeed the finite-rank products depend
on just finitely many continuous matrix entries and the trace-norm
error tends uniformly to zero by the Hilbert--Schmidt product
inequality. Also $H_0$ is separable. Each
$D_0(1/n)=S_0(\id/n)$ has separable range closure and every row lies
in one such range by shortening all its offsets.

Fix $h>0$. The generalized eigenspaces of the compact operator
$D_0(h)$ for nonzero eigenvalues are invariant under all the shifts
on $H_0$ by commutation. On each, $D_0(T)=S_0(T\id)$ is
invertible, first for $0<T<h$ by factoring $D_0(h)$ and then by
subdivision. Continuity at $h$ therefore gives continuity at zero
on this finite space. A continuous matrix semigroup $A(T)$ starting
at $I$ is exponential. Indeed $\int_0^\delta A(u)\,\dd u$ is
invertible for small $\delta$, and multiplication by this integral
makes $A(T)$ differentiable by translation of the interval. The
semigroup law then gives the constant-coefficient differential
equation. Split the space by the characters of $R_0(\phi\id)$
and by the generalized eigenspaces of the diagonal generator.
This gives terms of the form in \eqref{joint:finite} with a single
exponent, spin and nilpotent per summand. Distinct complex
exponents giving the same eigenvalue at time $h$ are separated
by the generator.

Remove all generalized eigenspaces for $|\lambda|\ge e^{-Lh}$ by
their Riesz projections. On the complementary invariant space the
spectral radius of $D_0(h)$ is strictly less than $e^{-Lh}$.
Writing $T=nh+v$, $h\le v\le2h$, use the spectral radius formula
on the powers and \eqref{joint:first} on $D_0(v)$. This gives
the remainder in \eqref{joint:finite} for $H_0$. Unitarity makes
the bound uniform in the twist.

\paragraph{Detecting all coefficients.}
On any finite sum of the resulting spaces the projected rows span
and the restricted columns separate. In fact it suffices to use
$a=b=(\log 2)\id$, $u=v=0$. For a finite spanning list move every
row forward by a common large diagonal time $A$. The shifted row
can be represented with these standard offsets and angles by
replacing its $j$th coordinate with
\[
 z'_j=e^{a_j+A-\log 2-\ii u_j}z_j .
\]
This shrinks the embedded unit disk, preserving admissibility.
Substitution gives the same pairings against every column, so
separation gives equality of states. The common time shift is
invertible on the finite sum. Similarly rescale $y_j$ using
$b_j,v_j$ for a finite separating list of columns. This proves
the assertion for the standard tests, which give exactly
$z_j y_j=\tfrac14 e^{-T+\ii\phi}$ under diagonal shifts.

The degree-zero coefficient at a fixed exponent and spin thus
factors through a surjection onto the grouped space followed by
an injection. Its rank is the dimension there. Inserting the
highest nonzero nilpotent power between these two maps gives a
nonzero coefficient as well. Uniqueness identifies the terms with
those of \cite[Proposition~4.1]{Surface}. Indeed take angular
Fourier coefficients, isolate the least real order and highest
degree there, and average the remaining finite sum of oscillations
against each frequency. It can tend to zero only if every
coefficient vanishes.

\paragraph{The first gap.}
Apply the mixed difference of \cite[Theorem~1.2]{Surface} to every
nonempty subset of the $k$ pairs with the other pairs unsewn.
Summing the differences and the empty term recovers the sewn
density. Each nonempty subset contributes $O(e^{-xT})$ for fixed
$X,Y$ as $T\to\infty$. The empty term vanishes for $r>0$ and
otherwise is the product of the two capped densities. It has rank
one over all counts since the empty lists have mass one.
Uniqueness and detection therefore give just a simple vacuum at
zero and no other exponent of real part below $x$.

Let $P$ denote this projection on $H_0$. It commutes with every
strict shift and rotation. The capped product is unchanged by
shifting any of the offsets or angles. Taking the diagonal limit
in each pairing therefore gives $PT(t,\theta)\xi=P\xi$ for
$\xi\in E$, even for formal shifts on the faces. In particular
all the bounded actions fix the vacuum. For $c<c'<x$ the diagonal
estimate through $c'$ gives
$\|D_0(h)(I-P)\|\le C e^{-c'h}$ for $h\ge1$. Splitting off
$D_0(m(s)-1)$ and using \eqref{joint:first} on the remaining
factor gives
\begin{equation}\label{joint:gap}
 \|S_0(s)(I-P)\|\le C' e^{-c'm(s)}
       \qquad(m(s)\ge2).
\end{equation}

\subsection{Allowing some circles to stay fixed}\label{joint:faces}

For $k=1$ an exponentially weighted integral along the orbit suffices
\cite[Section~2.4]{Disk}. For several circles the minimum length
controls the decay in \eqref{joint:gap}. At a fixed minimum the
other lengths are unbounded, so we also weight their spread.
Identify $E$ with its image in $H_0$ and use
\begin{equation}\label{joint:orbit}
 \begin{aligned}
 \|\xi\|_*^2&=\|P\xi\|_0^2+
  \int_{(0,\infty)^k} W(s)\|S_0(s)(I-P)\xi\|_0^2\,\dd s,\\
 W(s)&=e^{2cm(s)}(1+d(s))^{-k}.
 \end{aligned}
\end{equation}
For $m(s)\le2$ the shifted row still costs at most $D_U$ in
$H_0$ and its vacuum part costs at most $\|P\|D_U$. For larger
$m(s)$ use \eqref{joint:gap}. Where one specified coordinate
is minimal, use it and the $k-1$ nonnegative differences from it
as variables. The inverse $k$th power of one plus the maximum
difference is integrable in those $k-1$ variables. For $k=1$
only the minimum remains. Its tail is integrable since $c'>c$.
This proves the asserted row bound. If the norm vanishes,
continuity gives $S_0(s)\xi=0$ throughout the interior. Letting
$s$ tend diagonally to zero in all scalar pairings gives $\xi=0$.

The formal shift $T(t)$ fixes the first component of
\eqref{joint:orbit} and translates the second by $t$, since
$S_0(s)T(t)\xi=S_0(s+t)\xi$ on $E$. For every $t\ge0$
coordinatewise,
\[
 \frac{W(s)}{W(s+t)}
 \le e^{-2cm(t)}(1+d(t))^k
\]
by superadditivity of the minimum and subadditivity of the spread.
Changing variables bounds the squared norm of the second component
by this factor times its former value. Rotations are isometries.
These maps are strongly continuous on $E$ by dominated convergence
in \eqref{joint:orbit}. For each fixed interior $s$ use continuity
there, and for domination use the row cost at small minimum and
\eqref{joint:gap} at large minimum, uniformly for shifted rows.
Local boundedness extends strong continuity to the completion
$\widetilde H$. It is separable by its isometric embedding in the
sum of a line and a weighted $L^2$ space with values in $H_0$.
Projection onto the first component preserves this completion,
being the operator-norm limit of diagonal shifts as $h\to\infty$.

For every $\ve>0$ the shift $T(\ve\id)$ extends to bounded maps
in both directions,
\begin{equation}\label{joint:bridges}
 A_\ve\colon\widetilde H\longrightarrow H_0,\qquad
 B_\ve\colon H_0\longrightarrow\widetilde H .
\end{equation}
For $A_\ve$ use
\[
 D_0(\ve)(I-P)\xi
   =S_0(\ve\id-s)S_0(s)(I-P)\xi
   \qquad(s\in[\ve/3,2\ve/3]^k).
\]
Bound the first factor by \eqref{joint:first}, square and integrate
against $W$ on this cube of positive mass. The vacuum term is
direct. For $B_\ve$ insert $D_0(\ve)\xi$ in \eqref{joint:orbit},
using \eqref{joint:first} on $s+\ve\id$ for $m(s)\le2$ and
\eqref{joint:gap} for the tail. For $m(t)>2\ve$ the shift on
$\widetilde H$ is therefore
\[
 B_\ve S_0(t-2\ve\id) A_\ve .
\]
This gives trace class and trace-norm continuity. The trace norm
is uniformly bounded for $m(t)\ge3\ve$ by factoring the middle
shift into two equal Hilbert--Schmidt factors. Each column with
$m(b)>\ve$ acts as $f_0(V,b-\ve\id,v)A_\ve$. Taking $\ve$ smaller
than half a given lower bound on $m(b)$ gives the uniform column
bound by \eqref{joint:column}.

Finally divide $\widetilde H$ by the common column kernel to get
$H$. Both actions preserve this kernel by \eqref{joint:transpose},
as does the orthogonal vacuum projection by the operator-norm limit.
The vacuum survives since its scalar pairing is nonzero.
Orthogonal lifting and projection preserve the bounds, including
the contraction by $e^{-ch}$ off the vacuum. We use the same
notation in \eqref{joint:bridges} with $H$ replacing $\widetilde H$.
For $B_\ve$ compose with the quotient. For $A_\ve$ observe that
$f_0(Y)A_\ve$ is the shifted column on $\widetilde H$, so $A_\ve$
annihilates the kernel by separation in $H_0$.

\subsection{Joint blocks and two convergent sums}\label{joint:blocks}

Apply the diagonal argument of Section~\ref{joint:diagonal} to $H$.
Each nonzero generalized eigenspace of $D(h)$ is now invariant
under every coordinate semigroup and the full torus. Split by
torus characters, then by simultaneous generalized eigenspaces of
the commuting generators, using the matrix exponential argument
on each coordinate. This gives \eqref{joint:action}, with
$\Re\rho_j\ge0$ by the polynomial norm bound on the $j$th axis.
A block lies in a nonzero generalized eigenspace at every other
diagonal time. Comparing both ways gives the same joint spaces.
Their projections are obtained by composing the Riesz projections
with the finite-dimensional splittings. They commute with all
shifts, hence with the other Riesz projections and splittings.
Commuting projections with the same range agree.

The diagonal action on each block has exponent $\rho_*$, spin
$\ell_*$ and nilpotent $N_*$. The same detection argument gives
\eqref{joint:finite} with the asserted ranks and degrees, proving
Theorem~\ref{joint:realization}. In particular the entire sum
through $L$ at $T=\phi=0$ between the standard tests has rank
the dimension of that sum, by spanning and separation on the
finite sum itself. It is a submatrix of the translated truncation
in \cite[Proposition~4.1]{Surface}. Thus with the band transfer
bound $B_{h,k}$ there,
\begin{equation}\label{joint:rank}
 \sum_{\alpha\,:\,\Re\rho_*\le L}\dim\Pi_\alpha H
 \le B_{h,k}^{\,2} e^{2hL}\qquad(h>0).
\end{equation}
This counts all $r$ together. In sector $r$ the same proposition
gives $\Re\rho_*\ge c_k r^2-C_k$ since the tests within that sector
still detect its blocks.

\begin{proposition}[Trace and angular series]\label{joint:sums}
For $m(t)>0$ one has the absolutely convergent trace formula
\begin{equation}\label{joint:trace}
 \operatorname{Tr}(S(t)R(\theta))
   =\sum_\alpha(\dim\Pi_\alpha H)e^{-t\cdot\rho+\ii\theta\cdot\ell}.
\end{equation}
The angular Fourier series for $S(t)R(\theta)$ converges absolutely
in trace norm. For the orthogonal character projections $Q_\ell$
of $R$ and every integer $n\ge1$,
\[
 \sup_{m(t)\ge\ve}\sum_{\ell\in\Z^k}
      \|S(t)Q_\ell\|_1^{1/n}<\infty \qquad(\ve>0).
\]
\end{proposition}

\begin{proof}
A nonzero generalized eigenspace of $S(t)R(\theta)$ is finite
dimensional and invariant under $D$. The diagonal semigroup acts
invertibly there by continuity at zero and subdivision. Thus
the space lies in a finite sum of the diagonal spectral spaces.
Conversely \eqref{joint:action} gives the nonzero eigenvalues with
their multiplicities, adding dimensions when values coincide.

For a direct trace argument as in \cite[Section~2.5]{Disk}, choose
any half-angle and put $A=S(t/2)R(\theta/2)$. Approximate $A$ by
finite orthogonal compressions converging in trace norm. Their
eigenvalues in decreasing modulus satisfy
$|\lambda_j|\le\|A\|_1/j$, by unitary triangularization and the
trace norm bound on the sum of absolute diagonal entries. The
squared tails are uniformly summable. Away from zero the eigenvalues
converge with multiplicity by resolvent projections on isolating
circles. The traces of the squares thus tend both to the absolutely
convergent sum of the squared eigenvalues of $A$ and to
$\operatorname{Tr}(A^2)$, giving \eqref{joint:trace}.

The $Q_\ell$ sum strongly to $I$ by convolution with the product
Fej\'er kernels. They commute with every shift, so
\[
 \sum_\ell\|S(t)Q_\ell\|_1
 \le\sum_\ell\|S(t/2)Q_\ell\|_{\HS}^2
 =\|S(t/2)\|_{\HS}^2.
\]
This proves absolute trace-norm convergence to the operator with
the given characters. Taking powers within each character gives
$\|S(t)Q_\ell\|_1^{1/n}\le\|S(t/n)Q_\ell\|_1$.
The uniform interior trace bound proved using
\eqref{joint:bridges} finishes the proof.
\end{proof}

The Fourier series keeps the entire action at each spin.
The trace calculation required no completeness assertion for
the radial blocks.

\subsection{A cyclic space for one sewn pair}\label{joint:cyclic}

Take $k=2$, $r=0$ and let $v_0$ be the row of the unmarked sphere
with charts $z_1=z$, $z_2=4/z$, offsets $\log 2$ and zero angles,
as in \cite[Section~4.2]{Surface}. After shifting the row by
$(t,\theta)$, elimination of $z$ gives
\[
 y_1y_2=\frac1{16}
 \exp\big(-t_1-t_2-b_1-b_2+\ii(\theta_1+\theta_2+v_1+v_2)\big).
\]
For a standard column this is $e^{-h+\ii\phi}/64$ with
$h=t_1+t_2$, $\phi=\theta_1+\theta_2$. The column may carry both
ends on one connected surface. Equality for every column shows
by separation that the row state depends only on the two totals.
On the closed span of these translates the corresponding actions are
\[
 D(h/2),\qquad R((\phi/2,\phi/2)).
\]
The latter is $2\pi$-periodic there. Thus the single sewing
parameter has grades $(\rho_*/2,\ell_*/2)$ from the surviving
diagonal terms, with $\ell_*$ even. We can further divide by the
common kernel of the standard columns and their translates,
which is invariant by \eqref{joint:transpose}. Strong continuity,
contractivity, trace class at positive length and the two sum
formulas persist by restriction and quotient, applying the same
spectral and trace arguments on the resulting space.

At each exponent and spin in either cyclic realization the
projection of $v_0$ generates the whole block. Indeed projection
commutes with the shifts and the translates of $v_0$ span densely.
Rotation is scalar there, so the block is spanned by powers of the
radial nilpotent applied to a single vector. It consists of a
single Jordan chain.
In the quotient the standard columns already detect its highest
degree. Otherwise all would annihilate the last nonzero nilpotent
power applied to the projected vector. That vector is an eigenvector,
so all translated tests would annihilate it too, contradicting
separation. Thus the quotient detects exactly the terms in
\cite[Section~4.2]{Surface} as the column varies. A term of highest
degree $j$ contributes multiplicity $j+1$ to its trace. The actual
sewing of the two ends evaluates a column on a translated $v_0$.
Section~\ref{sec:modes} uses the single-chain restriction to test
which conformal actions this smaller space can support.
\section{Independent lengths and twists in trace norm}\label{sec:shifts}

A cut along several circles can be very asymmetric. One annulus
may become arbitrarily long while all the others keep a fixed
width. We will recover the propagator uniformly in this regime,
with a separate spectral cutoff at each circle. There are two issues.
We need estimates for linear combinations of translations in a
common Hilbert norm. We also need to exclude a part of the space
invisible to every finite-order expansion. For this second step
it suffices to vary all lengths together.

Use the translated matrix of Section~\ref{sec:joint}, with $k\ge1$,
all shared counts and both sides allowed to be disconnected. Put
\[
 U(t,\theta)=S(t)R(\theta),\qquad D(h)=S(h\id),
 \qquad \id=(1,\ldots,1).
\]
The joint label $\alpha=(\rho,\ell)$ includes the whole vector of
orders and the whole vector of spins. On $\Pi_\alpha H$ write
$H_j=\rho_j I+N_j$. For a smooth multiplier $p$ at a real order
we use the finite Taylor formula
\[
 p(H_j)=\sum_{a\ge0}\frac{p^{(a)}(\rho_j)}{a!}N_j^a .
\]
Take the smooth windows $m_n$ of \cite[(7.8)]{Disk}. On the
nonnegative ray they equal one through
$\lfloor n/\log^2 n\rfloor-2$ and vanish from $2n$ onwards.

\begin{theorem}[Independent windows]\label{shifts:windows}
For each $k$ the realization of Section~\ref{sec:joint} can be
chosen so that the following hold simultaneously. All $\rho_j$
are real and nonnegative. The joint blocks span a dense subspace
of $H$, and $\bigcap_\alpha\ker\Pi_\alpha=\{0\}$. For $d>0$,
$t_j\ge d$ and all real twists, put
\begin{equation}\label{shifts:sum}
 U_{\bm n}(t,\theta)=
 \sum_{\alpha=(\rho,\ell)} e^{\ii\ell\cdot\theta}
 \left[\prod_{j=1}^k e^{-t_jH_j}m_{n_j}(H_j)\right]\Pi_\alpha .
\end{equation}
The sum is finite. For integers $n_j$ chosen independently above
a common threshold we have
\begin{equation}\label{shifts:bound}
 \|U(t,\theta)-U_{\bm n}(t,\theta)\|_1
 \le C\sum_{j=1}^k e^{-c n_j/\log n_j}
\end{equation}
in trace norm. The estimate holds on a fixed complex neighborhood
of this entire product and for each fixed mixed derivative on a
smaller neighborhood. The constants can depend on the realization,
$k,d$ and the derivative. Mixed differences on a subset of the
circles satisfy the product bound \eqref{shifts:mixed} below.
Rectangular groups of consecutive dyadic differences are absolutely
summable in trace norm.
\end{theorem}

The one-circle result on compact length intervals is
\cite[Theorem~1.2]{Sewing}. The scalar analogue on a whole product
of rays is \cite[Theorem~1.1]{Sewing}. We begin by relating the
coefficients in that scalar result to the joint blocks.

\subsection{Separating labels of equal total order}

\begin{lemma}\label{shifts:identify}
In the expansion of $f(Y)U(s,\psi)i(X)$ in the additional
lengths and angles, the full polynomial multiplying
$e^{-\rho\cdot s+\ii\ell\cdot\psi}$ is
\begin{equation}\label{shifts:poly}
 f(Y)\exp\left(-\sum_j s_jN_j\right)\Pi_\alpha i(X),
\end{equation}
with zero understood for absent labels. The one-coordinate orders,
spins and polynomial degrees on the blocks belong to a common list
finite through each real order. In each coordinate $\rho_j=0$
implies $\ell_j=0$ and $N_j=0$. Every other order is at least $x$.
\end{lemma}

\begin{proof}
Write $F$ for the intrinsic density of the graph joining the two
sides, with the prescribed exact partition, taking zero for a
mismatch. For $s_j>0$ and $u_0\ge0$ compare
\[
 f(Y)S(u_0\id+s)R(\psi)i(X)
   = F(a+b+s+u_0\id,u+v+\psi).
\]
On the right we use \cite[Theorem~1.3 and Sections~4.2--4.3]{Surface}
and the reality of active orders in \cite[Theorem~1.1]{Sewing}.
Here the one-coordinate list uses the physical length and twist.
Indeed the auxiliary sphere with coordinates $z,4/z$ converts a
simultaneous depth $T$ and twist $\omega$ to the parameter
$e^{-2T+2\ii\omega}/64$. The odd simultaneous frequencies vanish
by $\pi$-periodicity. We halve both the simultaneous exponent and
frequency, absorbing $\log 64$ into the coefficients. Further
translation by the offsets preserves the upper bounds on degrees.

Choose $L>0$ avoiding the real parts of all total exponents on
the left and all sums of orders on the right. Such $L$ are
arbitrarily large by compactness of $D(1)$ and finiteness of
the scalar lists. On the left remove the Riesz spaces of $D(1)$
with eigenvalue modulus greater than $e^{-L}$. On the complement
the spectral radius is strictly less than $e^{-L}$. Taking powers
and using a bounded remaining time in $[0,1]$ gives error
$O(e^{-Lu_0})$ for fixed $X,Y,s,\psi$. On the right expand
through a strict cutoff above $L$ in each variable. The rectangular
error is $O(e^{-Lu_0})$, and terms of total order greater than
$L$ can be discarded with that error.

These expansions agree coefficient by coefficient in the continuous
variable $u_0$. Indeed, at the smallest remaining real order divide
out its exponential decay and the highest power of $u_0$. The
resulting finite oscillatory sum tends to zero. Averaging against
each frequency recovers zero for every coefficient. Descend in
degree and repeat. This also distinguishes imaginary parts that
give the same eigenvalue at time one.

For total exponent $\Lambda$ the coefficient of $u_0^0$ on
the left is
\[
 \sum_{\alpha:\,\sum_j\rho_j=\Lambda}
 e^{-\rho\cdot s+\ii\ell\cdot\psi}
 f(Y)\exp\left(-\sum_j s_jN_j\right)\Pi_\alpha i(X).
\]
On the right it is the sum of the scalar terms of that total
evaluated at $a+b+s,u+v+\psi$. Fourier uniqueness in $\psi$
separates the spins. In each $s_j$ distinct exponentials with
polynomial coefficients are independent on any open interval.
To isolate one exponent, apply powers of $\partial_{s_j}+\lambda'$
for every other exponent $\lambda'$, taking each power above its
polynomial degree. This preserves the degree of a nonzero polynomial
at the selected exponent. Applying the argument in all coordinates
gives \eqref{shifts:poly}, including the polynomial value at $s=0$.

Every nonzero projection is detected there by some row and column,
by density and separation. Thus every $\rho_j$ is real and
nonnegative. If $N_j^a\Pi_\alpha\ne0$, the same tests detect the
coefficient of $s_j^a$ with all other powers zero, since that
operator occurs with factor $(-1)^a/a!$. The asserted list and
the conclusions at zero and below $x$ now follow from the scalar
expansion. Independently, bounded rectangles contain only finitely
many joint labels, since their total order is bounded.
\end{proof}

\subsection{Varying one annulus with all other rims present}

Write $H_0$ for the first Hilbert space in
Section~\ref{sec:joint}, before the change to the orbit norm, and
$S_0,R_0$ for its actions. Let $e_j$ be the $j$th coordinate vector.
For positive constants $\ve,A,B,C_*$ put
\begin{equation}\label{shifts:domain}
 \begin{aligned}
 \Omega&=\{z:\operatorname{dist}(z,[0,\infty))<\ve\}
       \ \cup\ \{z:\Re z>A+B|\Im z|^{1/2}\},\\
 w(z)&=\exp\big(C_*\log^2(2+|\Im z|)\big).
 \end{aligned}
\end{equation}

\begin{lemma}\label{shifts:active}
One choice of the Gram limits in Section~\ref{sec:joint} gives,
for every $h>0$ and $j$, a holomorphic continuation in operator
norm of
\[
 V_j(s,\phi)=S_0(h\id+s e_j)R_0(\phi e_j),
 \qquad s\ge0,\quad\phi\in\R .
\]
On $\Omega\times\{|\Im\phi|<\ve\}$ it satisfies
$\|V_j(z,\phi)\|_{\rm op}\le C w(z)$. The constants and domain
may depend on $h$.
\end{lemma}

\begin{proof}
Call rim $j$ active. All other rims will be held fixed while we
compare a finite list of values of $(s,\phi)$. The extra condition
on the Gram forms will concern a linear combination of the resulting
translations. Its source level must be the same for every summand.

\paragraph{The two readings.}
Denote the formal shift of a row $X$ by $T(s,\phi)X$, adding
$h\id+s e_j$ and $\phi e_j$ to its offsets and angles. For target
level $g=(y,\psi)$ set $\Lambda_i=e^{y_i+\ii\psi_i}$ and take
source level
\[
 g'=(y-h(\id-e_j),\psi).
\]
In the planar development $w_i=P_i/z_i$ the source row $X$ at $g'$
and the shifted row at $g$ have exactly the same physical parameters
$P_i=\Lambda_i e^{-h-a_i+\ii u_i}$ for $i\ne j$. At the active
rim the source parameter is $P_j=\Lambda_j e^{-a_j+\ii u_j}$
and the target parameter is $qP_j$, where
\[
 \tau=h+s,\qquad q=e^{-\tau+\ii\phi}.
\]

Implement this choice in the common meshes of
\cite[Section~9.1]{Sewing}. For each unshifted marked surface
choose $\lambda>0$ with room for the disjoint charts through
$1+6\lambda$, clear of the mark disks after at most halving their
radii. Keep a single exterior down to cuts near $|z_i|=1+2\lambda$.
At each rim use a separate sphere annulus with coordinate $\zeta$,
developed by $z_i=\zeta$ near the cut and $w_i=P_i/\zeta$ near
$|\zeta|=1$. Reuse this extension for the same physical parameter,
continuing the planar grids as far as needed. The overlaps are
disjoint, so \cite[Lemma~2.1]{Surface} applies to each finite
catalogue, including the connectors below. Matching developments
agree in grid scale and phase. Distinct copies carry independent
sites. This preserves the equal-parameter comparisons and the
closed pairings of Section~\ref{sec:joint}. We take the mesh
limit at fixed nonzero parameters and fixed chart accuracy before
removing the chart error.

For $d_l=2^{-l}$ select one input width index $m$ with
$2d_m<h/16$. Use the joint record of all $k$ input bands at $g'$
and any output width $l$ at $g$. In each inactive coordinate
the input band ends at least $h-2d_m$ before the target level in
log radius. Continue on the same grid there. At $j$ use two
copies $u_\pm=w_\pm/\Lambda_j$ of the active chart and join them by
\[
 u_+=q u_- .
\]
As in \cite[Section~9.2]{Sewing}, cuts near $|u_-|=e^{\tau/3}$
and $|u_+|=e^{-\tau/3}$ lie strictly between the two bands.

Write $\mu',\mu$ for the two record measures, of mass bounded
by $M_m,M_l$, respectively. For input record $i$ and the band
colors of output record $o$, let $A(s,\phi;o,i)$ be the probability
of exactly $o$ after sampling all intervening and connector sites.
Rejection gives zero. As an operator $A$ integrates the input
against $\mu'$, including the input colors once.

\paragraph{Holding both records fixed.}
First sample the gaps at all inactive rims. Their law is common
to the list. Conditional on these sites the active collars are
fresh. After exposing both ends as in \cite[Section~9.3]{Sewing},
the event specifying $o$ is a bounded test of the entire open
terminal partition of the remaining annulus. Indeed take the
equivalence closure with the revealed connections and the past
relation of $i$, including joins across rims. A path can revisit
the annulus, using the same terminal partition on every visit.
A merger of different demands persists, and a class lost from the
frontier has no future edge. Only a private demand completed in
one class may disappear. A component meeting only the outgoing
frontier of the input band has no earlier link. These rules allow
the checks on the combined graph even for formal inputs. They also
read all transmitting output components, including those without
any input ancestor.

The test thus has modulus at most one independently of the
inactive records. We detail the uniformity in the application of
\cite[Proposition~6.1 and Lemma~9.2]{Sewing}. The two active disk
coordinates are $1/u_-$ and $u_+$. The bands are outside the
disks of radius $e^{-h/8}$, so the two explorations, the restart
bounds for close switches and the comparison of terminal laws
in \cite[Section~9.3]{Sewing} apply with lower time bound $h$.
The first stopped switch count $b$ charges only these two ends.
Its conditional tail is bounded by $C_h e^{-c_h b^2}$ on compact
time intervals. At large times, using $D$ disjoint buffered trial
bands, the bound is $C_D e^{-cD b^2}$ with $c>0$ independent of $D$.
The paths counted here are physically disjoint even when their
ends have already been identified.

For fixed retained histories the prescribed terminal test has
a holomorphic expectation bounded on a complex neighborhood of a
compact interval by $C_\eta e^{\eta b^2}$, with $\eta<c_h$ chosen
by narrowing the neighborhood. At large times its bound is
\[
 C_D e^{C b^2}(2+|\Im\tau|)^{b/2+1},
 \qquad
 \Re\tau>A_D+2\log(2+|\Im\tau|),\quad |\Im\phi|<\sigma .
\]
Here $C,\sigma$ are fixed before $D$. In particular the cap
estimate uses a finite cover of rotation pairs with overlap slack
and integrates over the independent cap clocks, allowing the
terminal charts to depend on the surviving angles
\cite[Section~6.3]{Sewing}. A bounded $D$-dependent displacement
of the modulus costs at most a factor of the form $C_D^{b+1}$,
absorbed into $C'_D e^{b^2}$. Choose $D$ with $cD>C+1$ for the
resulting quadratic cost, then increase the late threshold to
protect the required overlaps. With $Y=\log(2+|\Im\tau|)$
the sum over counts costs at most
\[
 C_D\sum_{b\ge0}\exp\big(-b^2+(b/2+1)Y\big)
 \le C'_D\exp(C'_D Y^2).
\]

Consequently, on a finite real list in either range and for
$\gamma>0$, each transition is approximated to within $\gamma$
on that list by some member of a common compact convex balanced
family $\cF$ of periodic holomorphic functions of $(s,\phi)$.
Take the envelope just obtained, translated by $h$, with the
topology of compact convergence. Local normality gives compactness.
The approximation holds at sufficiently high chart accuracy and
then sufficiently small mesh on the fixed catalogue, by the real
comparison and discard estimates of \cite[Lemma~9.2]{Sewing}.
Averaging the approximants over the inactive gaps preserves
$\cF$ and the tolerance, since this is a finite experiment
with the same probabilities on the whole list.

\paragraph{Starting from a marked row.}
For the densities $J$ of Section~\ref{sec:joint} we also need
\begin{equation}\label{shifts:read}
 \sup_o\left|
 J_{g,l}(T(s,\phi)X)(o)
 -[A(s,\phi)J_{g',m}(X)](o)\right|\longrightarrow0 .
\end{equation}
Here the input band on the active side is integrated with its
original product law. It lies inside the fresh middle in the
comparison of \cite[Lemma~9.1]{Sewing}. Couple all inactive sites
identically through the output, using equality of their physical
parameters. Couple the common marked exterior and the active
output side as in that lemma, keeping the output colors fixed.
Eliminating $u_-$ from $z_j u_-=P_j/\Lambda_j$ and $u_+=q u_-$
gives the direct attachment $z_j u_+=qP_j/\Lambda_j$.
Its modulus $e^{-a_j-h-s}$ gives the required slack at the
marked-side cut outside the unit circle and the output collar.
All additional joins enter only in the bounded terminal test.

Both successes require every mark to leave its own small disk.
A lone shared mark has to survive and a completed private demand
contains at least two marks. The necessary short arms in the common
exterior are independent of the output colors and cost at most
$D_U$ after dividing by $\pi_\delta(1)$ per mark at mesh $\delta$
\cite[Lemma~A.4]{Surface}. Thus this cost multiplies the conditional
errors uniformly in $o$. Choose the count cutoff large and then
the angular gap tolerance small. At these fixed choices take the
successive mesh and chart limits described above. The discard
bounds can be made arbitrarily small, giving \eqref{shifts:read}
for every fixed finite catalogue.

\paragraph{One family of Gram forms.}
For parameters $(s_a,\phi_a)$ in one range and scalars $c_a$ set
\[
 T_c=\sum_a c_a T(s_a,\phi_a),\qquad
 B_c=\sup_{f\in\cF}\left|\sum_a c_a f(s_a,\phi_a)\right|.
\]
Integrating the squared pointwise bound against $\mu'\times\mu$
gives
\[
 \left\|\sum_a c_a A(s_a,\phi_a)\right\|_{\HS}
 \le\sqrt{M_m M_l}\left(B_c+\gamma\sum_a|c_a|\right).
\]
Use \eqref{shifts:read} first on each fixed row combination $\xi$.
The error tends to zero in $L^2(\mu)$ by the mass bound.
Sum the squared output estimates with the weights of
Section~\ref{sec:joint}, using $\sum_l w_l^2 M_l\le1$, and
select the input band at cost $1/w_m$. In the Gram limit this gives
\begin{equation}\label{shifts:gram}
 n_g(T_c\xi)\le C_m B_c n_{g'}(\xi),
 \qquad C_m=\sqrt{M_m}/w_m .
\end{equation}
More precisely, adjoin each finite selection of these requirements
to the original ones, including every selected source width in
the common finite set of widths and testing against all output
widths in that set. The row bounds allow the tolerances to be
chosen after the finite list of combinations is fixed. The mesh
construction meets these requirements with arbitrarily small
errors. The inequalities are closed in the finitely many Gram
entries they involve. Taking the cluster net as in
Section~\ref{sec:joint} therefore imposes them for all $j,h$
at once, as in the one-rim argument of \cite[Lemma~9.3]{Sewing}.

The column shift identity carries the common column kernel at $g'$
into the one at $g$ for each summand. Orthogonal lifting and
projection thus preserve \eqref{shifts:gram} on the quotients.
On the common algebraic row space apply the matrix comparison of
\cite[Lemma~2.2]{Disk} to $T_c$ from a finite subspace $E'$ to
$E'+T_c E'$. The source metric is taken at $g'$ and the target
metric at $g$. The translation $g\mapsto g'$ is fixed for the
entire sum, so the invariant mean gives precisely the original
source mean. Restrict to a fixed $E\subset E'$ and its image
with their induced metrics and increase $E'$ cofinally. The two
enlargements are cofinal, so both forms converge to the limiting
ones. Completion and the next column quotient give
\[
 \left\|\sum_a c_a V_j(s_a,\phi_a)\right\|_{\rm op}\le C_m B_c .
\]

Test against a unit vector and a unit functional. On every finite
list the values belong to the restriction of $C_m\cF$, since a
separating real linear functional would contradict the last bound
by balancedness. Compactness gives one extension on the whole
range. Uniqueness in each variable gives bilinearity after scaling
to general probes. The envelope and Hilbert space duality give a
bounded operator at every point, and scalar Cauchy estimates give
its locally convergent power series in operator norm.
Choose the late range first and extend the compact interval past
its threshold. On a connected overlap the continuations agree by
uniqueness. Retaining a thin tube and the smaller region
$\Re z>A+B|\Im z|^{1/2}$ gives \eqref{shifts:domain}.
\end{proof}

\subsection{Trace bounds and completeness on the diagonal}

Fix $d>0$ and put $\beta=d/k$, $\delta=\beta/8$ and
$h=\beta-4\delta$. Let $A_\delta:H\to H_0$ and
$B_\delta:H_0\to H$ implement the length shift $\delta\id$
between the two norms of Section~\ref{sec:joint}. For the map
into $H$ compose with the final quotient. The map into $H_0$
descends because each column of $H_0$ composed with it is the
translated column on the orbit completion, and the columns of
$H_0$ separate. As in \cite[Section~9.6]{Sewing}, on rows and
then by continuity we have
\begin{align}
 F_j(s,\phi)&=S(\beta\id+s e_j)R(\phi e_j) \notag\\
 &= [B_\delta S_0(\delta\id)]\,V_j(s,\phi)\,
    [S_0(\delta\id)A_\delta].\label{shifts:factors}
\end{align}
The two outer factors are Hilbert--Schmidt. The trace norm is
bounded by the product of their Hilbert--Schmidt norms times the
operator norm of the middle factor. Thus each $F_j$ continues in
trace norm with the bound of Lemma~\ref{shifts:active}.
Shrink to a common domain for the finitely many $j$. Since
$k\beta=d$, for $s\ge0$ coordinatewise the product and its
continuation give
\begin{equation}\label{shifts:product}
 \begin{aligned}
 U(d\id+s,\theta)&=\prod_j F_j(s_j,\theta_j),\\
 \|U(d\id+z,\theta)\|_1&\le C\prod_j w(z_j)
 \qquad (z_j\in\Omega,\ |\Im\theta_j|<\ve).
 \end{aligned}
\end{equation}
Multiplication is bounded multilinear in trace norm. This proves
joint holomorphy, and the factors commute by uniqueness.

Set all extra lengths equal to $z$ and all twists equal to zero.
The resulting continuation of $D(d+z)$ satisfies the growth
hypothesis of \cite[Proposition~7.1]{Disk}, since
$\log^2(2+|Y|)=O(1+|Y|^{1/2})$. On the real ray we have asymptotics
in trace norm through every strict total cutoff. Indeed, use the
complementary spectral radius estimate in the proof of
Lemma~\ref{shifts:identify} at time $d/2+z$, then multiply by the
fixed trace-class operator $D(d/2)$. This restores the exact
translation on each retained block.

Apply \cite[Proposition~7.1]{Disk} at $z=0$ to every functional
in the dual unit ball of trace class. Its error depends only on
the common continuation domain and bound. Taking the dual
supremum gives trace-norm convergence to $D(d)$ of the finite sums
\[
 \sum_\alpha \exp\left(-d\sum_j H_j\right)
              m_n\left(\sum_j H_j\right)\Pi_\alpha .
\]
Indeed the nilpotent for this variable is $\sum_jN_j$, and
$D(d)$ supplies the fixed translation factor. Coincident totals
use the same window on their entire sum. Thus $D(d)$ has range in
the closed span of the joint blocks and kills the common kernel
of their projections. Taking $d\downarrow0$ in the same realization
proves density and separation by strong continuity.

For a fixed $t$ with $\min_j t_j>0$ and real $\theta$ the action
on each block is a nonzero scalar times a unipotent matrix. Only
finitely many labels contribute to any given nonzero eigenvalue,
since $t\cdot\rho\ge(\min_j t_j)\sum_j\rho_j$. Its Riesz projection
agrees on the dense block span, hence everywhere, with the sum of
the corresponding $\Pi_\alpha$. The grouped spectral spaces
therefore also span densely and their projections separate.
In fact every real $U(t,\theta)$ for $t\ge0$ is injective with
dense range. It commutes with the separating projections and is
invertible on each block.

\subsection{Recovering each joint projection}

For clarity we recall the two operations from
\cite[Section~8.1]{Sewing}. They use the random intervals of
\cite[Sections~3--4]{Products} and the contour and Taylor
procedure of \cite[Sections~13.2, 13.4--13.5]{Sphere} with the
choices in \cite[Section~7.1]{Disk}. Let $Z$ be the sum of
independent uniforms on $[0,b_i]$, with
$b_i$ proportional to $1/(i\log^2(i+1))$ and $\sum_{i\ge1}b_i=1$.
For independent copies $Z_0,\ldots,Z_n$ put
\[
 \varphi_n(r)=\mathbb P\left\{
 Z_0-2\le r\le Z_0-2+\sum_{i=1}^n(1+Z_i)\right\},
 \qquad K_n(v)=\int_\R e^{vr}\varphi_n(r)\,\dd r .
\]
The smooth function $\varphi_n$ equals one on $[0,n-2]$ and
vanishes above $2n-1$. Use the upward contour
$\Gamma=\{A_1+\ii y+D_1(1+\ii y)^{1/2}:y\in\R\}$ with $D_1$
and then $A_1$ sufficiently large for the second region of
\eqref{shifts:domain}. Define
\[
 Q_n f(s)=\frac1{2\pi\ii}\int_\Gamma f(z)K_n(z-s)\,\dd z .
\]
For large $n$ let $v_n=\sqrt{\log\log n}$,
$\eta_n=1-1/\log n$ and $l_n=\lfloor n/\log^2 n\rfloor$. Set
\[
 \begin{aligned}
 T_n g(s)&=\sum_{a=0}^n[\zeta^a]\,
 g\big(s+v_n+v_n^{-1}\log(1-\eta_n\zeta)\big),\\
 P_n&=T_n Q_n+(I-T_n)Q_{l_n}.
 \end{aligned}
\]
Here $[\zeta^a]$ denotes a Taylor coefficient at zero.

Apply these operations in the first argument of $F_j$. The
integral converges absolutely in trace norm, locally uniformly
in $s$. Indeed, for fixed $n$ and bounded $s$ the transform
estimate of \cite[Section~8.1]{Sewing} gives decay on $\Gamma$
of the form $C_n\exp(C_n|y|^{1/2}-c|y|^\nu)$ for some
$1/2<\nu<1$, absorbing the weight $w$. By
\cite[Lemma~8.1 and its proof]{Sewing}, applied to trace-class
dual tests of norm at most one, there is a fixed thin tube about
$[0,\infty)$ and a twist strip on which
\begin{equation}\label{shifts:ray}
 \begin{aligned}
 \|(P_n-I)F_j(s,\phi)\|_1&\le C e^{-c n/\log n},\\
 \|(Q_n-I)F_j(s,\phi)\|_1&\le C e^{2\Re s}(C_1e^{-\Re s})^n
                    &&(\Re s\ge R).
 \end{aligned}
\end{equation}
Only the holomorphic bound on $F_j$ enters these estimates.
An asymptotic expansion in the single variable $s$ for general
vectors is still to be proved.

On a fixed joint block the function is a finite exponential
polynomial. Restriction commutes with the integral and the
Taylor operation. By \cite[Lemma~8.2]{Sewing} the restrictions of
$Q_n F_j$ and $P_n F_j$ are
\begin{equation}\label{shifts:restrict}
 S(\beta\id)e^{\ii\ell_j\phi}e^{-sH_j}p(H_j),
 \qquad p=\varphi_n\quad\text{and}\quad p=m_n,
\end{equation}
respectively. In fact $s^a e^{-\lambda s}$ contributes
$(-\partial_\lambda)^a[e^{-\lambda s}p(\lambda)]$. Its matrix
coefficient $(-N_j)^a/a!$ cancels the sign, giving exactly the
Taylor expansion of the product at $\lambda=\rho_j$. This
accounts for all derivatives falling on the window.

Fix $j,n$. On the dense block span $Q_n F_j$ is a linear combination,
with operator coefficients, of the functions
\[
 e^{-\lambda s+\ii m\phi}s^a,\qquad 0\le\lambda\le 2n,
\]
from the finite one-coordinate list of Lemma~\ref{shifts:identify},
including all lower degrees. Remove duplicates. By the independence
argument of that lemma the evaluation vectors on any open interval
of positive real lengths times the real circle span the coordinate
space. Invert one such finite evaluation matrix on the actual
trace-class values of $Q_n F_j$. This gives trace-class coefficient
operators whose expansion agrees on the dense span and therefore
on $H$. This use of fixed interpolation follows
\cite[Section~8.4]{Sewing}.

For $\lambda<n-2$ the coefficient $C_j(\lambda,m,a)$ acts on
blocks with $(\rho_j,\ell_j)=(\lambda,m)$ as
$S(\beta\id)(-N_j)^a/a!$, and vanishes on the others.
Indeed $\varphi_n$ is constant there with all positive derivatives
zero, including at zero by smoothness. This characterizes the
coefficient independently of $n$. For a proposed joint label,
multiplication gives
\begin{equation}\label{shifts:interp}
 \prod_j C_j(\rho_j,\ell_j,r_j)
  = S(d\id)\left[\prod_j\frac{(-N_j)^{r_j}}{r_j!}\right]\Pi_\alpha ,
\end{equation}
first on the dense span and then everywhere, with zero for an
absent label. Multiply by $e^{d\sum_j\rho_j}(-d)^{\sum_j r_j}$
and sum over the finite degrees. The resulting exponential
$e^{d\sum_jN_j}$ cancels the nilpotent translation. This recovers
$\Pi_\alpha$ by finite interpolation after contour integration,
including when several joint labels coincide on the diagonal.

\begin{proof}[Completion of the proof of Theorem~\ref{shifts:windows}]
By \eqref{shifts:restrict} the product of $P_{n_j}F_j(s_j,\theta_j)$
equals \eqref{shifts:sum} at $t=d\id+s$ on every block.
Only labels with $\rho_j\le 2n_j$ for all $j$ contribute. This
finite sum agrees with the product everywhere by density. For
$\varnothing\ne J\subseteq\{1,\ldots,k\}$ the bounds
\eqref{shifts:factors} and \eqref{shifts:ray} give, suppressing
the arguments,
\begin{equation}\label{shifts:mixed}
 \left\|\prod_{j\in J}\big[(P_{n_j}-I)F_j\big]
                 \prod_{j\notin J} F_j\right\|_1
 \le C\prod_{j\in J} e^{-c n_j/\log n_j}.
\end{equation}
On the fixed tubes and strips every unchanged factor is uniformly
bounded. Expanding each $P_{n_j}$ as the identity plus its error
gives \eqref{shifts:bound}. No estimates on growing interpolation
matrices enter the error.

In each variable take an initial window of sufficiently large
index $n_0$ and then the successive differences at
$2^a n_0,2^{a+1}n_0$ for $a\ge0$. Each difference is bounded by
the sum of two errors in \eqref{shifts:ray}. Products of these
bounds sum over independent dyadic indices, also when some factors
are initial windows. The absolute values here are taken after each
rectangle has been grouped. Cauchy estimates on smaller fixed
neighborhoods give the same assertions for mixed derivatives.
\end{proof}

\subsection{Infinite depth and zero depth}

In one coordinate let $L>0$ be strict, meaning that $L$ lies
outside the one-coordinate order list. On the same thin tube and
strip, in trace norm,
\begin{equation}\label{shifts:strict}
 F_j(s,\phi)=
 \sum_{\lambda<L,\,m,\,a}
 e^{-\lambda s+\ii m\phi}s^a C_j(\lambda,m,a)
 + O_1(e^{-L\Re s}).
\end{equation}
Indeed fix an integer $n>L+2$ large enough for \eqref{shifts:ray}.
The contour error at large $\Re s$ is $O_1(e^{-(n-2)\Re s})$
with a constant depending on $n$. In the interpolated expansion
of $Q_nF_j$ the retained coefficients are on the plateau and
every discarded polynomial has an exponential margin, because
its order strictly exceeds $L$. Bounded $\Re s$ is covered by
the holomorphic estimate and the finite sum. The constants can
depend on $L$. By multiplication, errors on any selected subset
of coordinates satisfy the product of the corresponding bounds.

For $0<L<x$ the retained sum is just $C_j(0,0,0)$. Thus any
subset of depths may tend independently to infinity when the
others stay above $d$. The limits in trace norm are obtained by
substituting those constant factors in \eqref{shifts:product}.
They also obey the window estimates, since the zero-order
multiplier is one, and the derivative bounds follow on smaller
neighborhoods. When all lengths tend to infinity,
\eqref{shifts:interp} gives the vacuum projection.

\begin{proposition}\label{shifts:faces}
For $t_j>0$ and real $\theta$ we have
\begin{equation}\label{shifts:lower}
 \|U(t,\theta)\|_1 \ge \operatorname{Tr}S(t)
 \ge \prod_{j=1}^k\left(1+
          \frac{e^{-xt_j}}{(1-e^{-t_j})^2}\right).
\end{equation}
At every finite $t\ge0$ with a zero coordinate the propagator is
noncompact. On each fixed generating row $i(X)$ the windows
\eqref{shifts:sum} still converge in Hilbert norm uniformly for
$t\ge0$ and real twists.
\end{proposition}

\begin{proof}
At one circle take two spheres with coordinates $z,y$, with
one shared pair of marks at $z=2$ and $y=2$ in the translated
frames $z-2,y-2$. After sewing by $zy=q$ the two marks are
$2,q/2$ in $z$. The map $w=(z-2)/(z-q/2)$ sends them to zero
and infinity. The derivative modulus of $w$ at the first mark
is $2/|4-q|$. At the second, that of $1/w$ in the $y$ frame
is $|q|/(2|4-q|)$. By \cite[Section~1 and Theorem~A.1]{Surface}
the density is therefore
\[
 C\left(\frac{|q|}{|4-q|^2}\right)^x
 = C\,16^{-x}|q|^x(1-q/4)^{-x}(1-\overline q/4)^{-x},
 \qquad C>0 .
\]
Every coefficient in the two binomial series is positive.
Thus for integers $p,r\ge0$ we detect all the distinct labels
$(x+p+r,p-r)$. Fixed offsets and angles multiply the coefficients
by nonzero factors.

Use independent sphere pairs on any subset of the circles,
with a separate shared name for each pair and empty spheres
elsewhere. The density is the product, so
Lemma~\ref{shifts:identify} detects every corresponding tuple
with $(0,0)$ at the unused circles. The trace formula of
Section~\ref{sec:joint} at zero twist counts each such label
with multiplicity at least one. Summing the geometric series
and using unitary invariance of trace norm gives
\eqref{shifts:lower}. In particular the trace norm diverges
whenever any one length tends to zero, regardless of the other
positive lengths.

At $t_j=0$ the infinitely many labels supported on circle $j$
alone give independent fixed vectors of $S(t)$, since all other
coordinates have zero nilpotent there. This precludes compactness,
which is preserved under multiplication by a unitary in either
direction. Finally, halve the offsets of $X$ to obtain $X'$.
Then $i(X)=S(a/2)i(X')$. Apply \eqref{shifts:bound} at $t+a/2$
to $i(X')$ with $d=\min_j a_j/2$. Each finite sum agrees exactly
with the sum at $t$ applied to $i(X)$, by the block exponential
law. This gives the stated convergence with a constant depending
on the row.
\end{proof}

These conclusions concern smooth windows in the chosen Hilbert
realization. Convergence under sharp cutoffs and absolute convergence
of the individual block terms remain separate questions.
\section{Deforming the marked surface}\label{sec:geometry}

A change of length or twist at a given set of seams may leave some
directions in moduli space untested. We can supply the missing
directions inside ordinary unmarked disks. The choice of coordinate
matters. Dilation in a round disk coordinate extends across the disk
and has no effect there. We shall choose an annular coordinate in
which dilation tests the value of a quadratic differential at the
center. The same construction works when finitely many derivatives
of the local coordinates at other points have to be preserved.
The resulting simple pole is a Schiffer variation. For this method
of constructing local coordinates see
\cite[Section~2 and Theorem~4.1]{Schiffer}.

Write $F$ for the intrinsic density of an exact partition without
singletons on a smooth closed Riemann surface $\Sigma$, allowing
disconnected surfaces and finite linear combinations of tests. We keep
the mark frames and the normalization of \cite[\S1 and Theorem~A.1]{Surface}.
All variations act on the density after taking the mesh limit.
An embedding jet of order $b$ is the Taylor expansion through degree
$b$ of a holomorphic disk embedding at zero, expressed in any local
chart on the surface. It specifies the point at order zero and also
a tangent frame at order one. A mark with coordinate $z$ uses the
first jet of the inverse coordinate.

\begin{theorem}[Variation of densities and coefficients]\label{geometry:variation}
The density $F$ is real analytic in every local analytic family of
smooth compact surfaces with distinct framed marks. This includes
variations of the pieces and end embeddings in a finite sewing at
strictly positive clearances. Its $(1,0)$ derivative in the complex
structure is represented by a meromorphic quadratic differential
$T_F$ with the primary Ward poles of weight $5/96$ at the marks.
Successive insertions at distinct points satisfy the two chiral Ward
identities at central charge zero.

Select any set of edges of a finite sewing graph and use the physical
parameters $p_e=\exp(-\tau_e+\ii\theta_e)$. Fix the coefficient $C$
of a product
\begin{equation}\label{geometry:monomial}
 \prod_{e\ {\rm selected}}
     \exp(-\lambda_e\tau_e+\ii\ell_e\theta_e)\tau_e^{j_e},
 \qquad
 \lambda_e\ge0,\quad \ell_e\in\Z,\quad j_e\in\Z_{\ge0}.
\end{equation}
The remaining edges may first be sewn at any positive clearance.
On the resulting smooth normalization, $C$ depends real analytically
on the surface, the framed marks and the embedding jets of orders
\[
                   b_e=\lfloor\lambda_e\rfloor+1
\]
at the two preimages of each selected node. Separated stress insertions
off the nodes commute with extraction of $C$. The stress $T_C$ has pole
order at most $b_e+1$ at either preimage and the usual Ward poles at
the ordinary marks. The reflected derivative satisfies the conjugate
coordinate formulas.
\end{theorem}

Analyticity here is on local deformation spaces, with the values
identified by isomorphisms of the data. This leaves open regularity
in branched coordinates on a coarse quotient. At $p_e=0$ the assertion
concerns individual coefficients of the expansion in powers and
logarithms.

\subsection{Cotangent directions with prescribed jets}

Let $P$ be the finite set of specified points with jet orders
$b_a\ge0$. Choose local coordinates $z$ in which each prescribed jet
agrees with the identity. For the canonical bundle $K_\Sigma$ put
\[
 \mathcal Q =
 H^0\!\left(\Sigma,K_\Sigma^{\otimes2}
                \left(\sum_{a\in P}(b_a+1)a\right)\right).
\]
Thus $q\in\mathcal Q$ is a quadratic differential with poles allowed
only at the specified points. Write $q(z)$ for its local coefficient.
With $m\ge 3+\max(\{0\}\cup\{b_a\})$, let $\mathcal B$ be the Sobolev
space $H^m$ of Beltrami differentials. In the $H^{m+1}$ space of
complex tangent fields put
\[
 \mathcal V_0=\{v\mid \partial_z^jv(a)=0,\quad
                         a\in P,\quad 0\le j\le b_a\}.
\]
The constraints are on the pure derivatives. They are continuous by
Sobolev embedding.

\begin{lemma}\label{geometry:dual}
The range $\bar\partial\mathcal V_0$ is closed in $\mathcal B$.
Its complex annihilator consists precisely of the functionals
\begin{equation}\label{geometry:pair}
 [\mu,q]=-\frac1\pi\operatorname{pv}
                 \int_\Sigma \mu(z)q(z)\,\dd^2z,\qquad q\in\mathcal Q ,
\end{equation}
where the deleted disks are circular in the specified coordinates.
\end{lemma}

\begin{proof}
In local coordinates the symbol of $\bar\partial$ has modulus
$|\xi|/2$. A finite partition of unity gives
\[
 \|v\|_{H^{m+1}}\le C\big(\|\bar\partial v\|_{H^m}+\|v\|_{H^m}\big).
\]
The inclusion into the lower norm is compact by Fourier truncation on
local boxes. Thus the unit ball of the kernel is compact and the kernel
is finite dimensional. On its orthogonal complement in $\mathcal V_0$
we can drop the lower norm. Otherwise a unit sequence with images tending
to zero would converge along a subsequence in the lower norm, then by the
estimate in the higher norm, to a unit kernel vector in that complement.
The improved estimate gives closed range.

If $L$ belongs to the annihilator, $L(\bar\partial v)$ for arbitrary
$v$ factors through the finite list of pure jets. Regarding $L$ locally
as a distribution, its $\bar\partial$ thus vanishes away from $P$ and
at a specified point is a linear combination of
$\partial_z^j\delta_0$ for $0\le j\le b_a$. The required principal
parts follow from the identity for compactly supported smooth $v$
\begin{equation}\label{geometry:source}
 -\frac1\pi\operatorname{pv}\int z^{-j-1}\bar\partial v\,\dd^2z
                       =\frac{\partial_z^j v(0)}{j!}.
\end{equation}
Indeed integration by parts leaves the positive circle integral of
$z^{-j-1}v(z)\,\dd z/(2\pi\ii)$. A monomial $z^u\bar z^w$ contributes
only if $u-w=j$, and then carries the factor $r^{2w}$ on the circle
of radius $r$. The same angular cancellation in the area integral,
after subtracting a Taylor polynomial, makes each finite part
continuous on $H^m$.

Subtracting these principal parts leaves a holomorphic distribution
locally. For example, cut it off and convolve its $\bar\partial$ with
$1/(\pi z)$. The source is away from the smaller disk, so the result
is holomorphic there. The local densities transform as quadratic
differentials by duality with Beltrami differentials. Conversely,
\eqref{geometry:source} and integration by parts show that each
functional in \eqref{geometry:pair} vanishes on $\bar\partial\mathcal V_0$.
The space $\mathcal Q$ is finite dimensional since the principal parts
are finite lists and the sup-norm unit ball of the holomorphic
differentials is compact by local Cauchy estimates in a fixed smooth
metric.
\end{proof}

\subsection{A family of plumbings through the given surface}

Hinich and Vaintrob \cite[\S\S5.3.4--5.3.6]{HinichVaintrob}
construct local plumbing charts using a hyperbolic decomposition into
pairs of pants. See also the use of parametrized curves and caps by
Guillarmou, Kupiainen, Rhodes and Vargas \cite[\S3.3.3]{GKRV}.
Hinich's example \cite[\S2]{Hinich} shows why the rank of an arbitrary
choice of plumbing parameters needs checking. Here we choose the
parameters by duality with $\mathcal Q$, so we can prescribe jets and
also work on components with infinitesimal automorphisms.

First consider an annular transition
$z_{\rm out}=z_{\rm in}+s v(z_{\rm in})+O(s^2)$, with $v$ holomorphic
on the annulus. Let $\chi$ be smooth, equal to one near the inner
circle and zero near the outer circle. The velocities of an
identification with the new surface are $\chi v$ in the outside
chart and $(\chi-1)v$ in the inside chart. Their difference is $v$
and each extends by zero on its remote side. In the convention
$\mu=\bar\partial w/\partial w$ for a new coordinate $w$, the
infinitesimal Beltrami differential is $(\bar\partial\chi)v$ on the
annulus, zero elsewhere. The inner boundary has negative orientation,
so \eqref{geometry:pair} gives
\begin{equation}\label{geometry:contour}
 [(\bar\partial\chi)v,q]
          =\frac1{2\pi\ii}\oint v(z)q(z)\,\dd z
\end{equation}
on a counterclockwise circle. The formula holds on a curved annulus
with its corresponding positive contour.

Take an unmarked disk with $z=0$ at a test point $a$ off $P$ and use
the annular coordinate $w$ given by
\begin{equation}\label{geometry:annulus}
 z=H(w)=w\sqrt{1+2\kappa/w^2},\qquad
     0<2|\kappa|<r^2,\qquad r\le |w|\le R .
\end{equation}
Take the branch near one, leaving room on both sides inside the disk.
Since $\partial_\kappa H=1/H$, this is the time-$\kappa$ map of
the vector field $z^{-1}\partial_z$ used in Section~\ref{sec:modes}.
The map is odd and nonvanishing. Equality of two image points implies
equality of the squares of the arguments, hence injectivity. The two
image circles wind once around zero by continuation from $\kappa=0$.
Cap the outside at $R$ with disk coordinate $w/R$ and the inside at
$r$ with coordinate $r/w$. The coordinates extend past the closed
unit disks by the room on each side. The product parameter
$(r/R)e^s$ gives $w_{\rm out}=e^s w_{\rm in}$ and recovers the
original surface at $s=0$. It stays at positive depth for small $s$.
In physical coordinates the displacement and its pairing are
\begin{equation}\label{geometry:evaluate}
 v(z)=w H'(w)=z-\frac{2\kappa}{z},\qquad
 [(\bar\partial\chi)v,q]=-2\kappa q(a).
\end{equation}

Choose $\dim\mathcal Q$ test points with independent evaluations.
Indeed, as long as a nonzero differential vanishes at all points
already chosen, choose a new point where it is nonzero. By holomorphic
uniqueness we can use any open patches meeting each component. Take
the disks disjoint, away from the marked and retained disks, shrinking
the latter first as needed. By Lemma~\ref{geometry:dual}, the
directions \eqref{geometry:evaluate} form a basis of
$\mathcal B/\bar\partial\mathcal V_0$. Denote the simultaneous family
by $\Sigma_s$ with one complex parameter per annulus.

\begin{lemma}[Local comparison]\label{geometry:chart}
Every nearby analytic family through $\Sigma$ with the given orders
of jets is locally isomorphic fiberwise, preserving the jets, to
members of $\Sigma_s$ with analytically varying $s$. For changes
described by small Beltrami coefficients in $\mathcal B$ vanishing
near $P$, the choice of $s$ can be made holomorphic in the
coefficients.
\end{lemma}

\begin{proof}
We construct a map $E_s(x,u)$ into the fiber $\Sigma_s$ for
$x\in\Sigma$ and $u\in T_x\Sigma$ small. It is smooth in $x$ and
holomorphic in $(s,u)$, with $E_0(x,0)=x$ and derivative in $u$
the identity there. Use fiber charts $Z_i(s,y)$ and a smooth partition
$\gamma_i(x)$ with compact supports in the central charts. Invert in
$y$ near the central diagonal the equation
\[
 \sum_i\gamma_i(x)\big(\dd Z_i(0,x)\big)^{-1}
               \big(Z_i(s,y)-Z_i(0,x)\big)=u .
\]
The derivative in $y$ is the identity at the diagonal. The inverses
agree locally by uniqueness and have uniform room by compactness.
Near each specified point use its own chart alone, so $E$ is addition
in that chart.

Choose a closed complement $\mathcal V_*$ to the kernel of
$\bar\partial$ in $\mathcal V_0$. For $u\in\mathcal V_*$ set
$\phi(x)=E_s(x,u(x))$. Consider the map to $\mathcal B$ given by
\begin{equation}\label{geometry:beltrami}
 (s,u)\longmapsto \beta(\phi)
      =\frac{\bar\partial_x Z_i(s,\phi(x))}
             {\partial_x Z_i(s,\phi(x))}.
\end{equation}
The ratio is independent of the target chart. In smaller charts the
power series of $Z_i(s,E_s(x,u))$ in $(s,u)$ has geometric coefficient
bounds in $C^{m+1}$ in $x$, by Cauchy's estimates. Substitution
therefore converges for small $u$ in $H^{m+1}$ by the Sobolev
algebra bound. Differentiation takes values in $H^m$, where division
near the nonvanishing central denominator is analytic. The embedding
and product bounds here follow locally from Cauchy--Schwarz with the
square integrable Fourier weight $(1+|\xi|^2)^{-l/2}$ for $l>1$
and convolution for products. Thus \eqref{geometry:beltrami} is
holomorphic. The maps $\phi$ are diffeomorphisms for small parameters
by $C^1$ closeness to the central identification.

At zero the derivative in $u$ is $\bar\partial$. The derivative in
$s$ modulo its range is \eqref{geometry:evaluate}, since two choices
of the identification velocities differ by a global vector field
with zero prescribed jets. The full derivative is a bounded
isomorphism by the closed range and basis calculations. The complex
inverse function theorem solves $\beta(\phi)=\mu$ analytically for
every sufficiently small $\mu$.

In another family choose charts adapted to its moving points and jets
by finite polynomial changes with nonzero slopes. The construction
of $E$ at $u=0$ in this family pulls its complex structures back to
coefficients $\mu$ on $\Sigma$, zero near the specified points. The
dependence on the parameters is holomorphic for a holomorphic family
and real analytic for a real analytic one, using charts holomorphic
in the fiber variable. The two identifications with the same $\mu$
give a biholomorphism of the fibers by the chain rule. Near $P$ the
map $x\mapsto E_s(x,u(x))$ is holomorphic and $u\in\mathcal V_0$,
so it preserves the required jets.

For two basis families through the same fiber this comparison has
invertible parameter derivative, since it identifies the two bases
of $\mathcal B/\bar\partial\mathcal V_0$. The kernel dimension is
locally constant. On a sphere the holomorphic vector fields are the
sections of $\mathcal O(2)$, so the dimension after the jet conditions
is $\max(0,3-\sum_a(b_a+1))$. A torus has the one translation
direction exactly when it has no specified point. Higher genus
contributes zero since the tangent bundle has negative degree.
These dimensions add over components. The basis property therefore
persists on shrinking the parameter neighborhoods, by continuity of
the linearized maps in local trivializations and removal of the kernel
by a complement. A chosen central isomorphism suffices for comparison.
The scalar is invariant under the remaining automorphisms of the data.
\end{proof}

For example, $\mathcal Q$ vanishes on an unmarked sphere. With first
jets at zero and infinity it has basis $(\dd z/z)^2$. On an unmarked
torus the constant quadratic differential survives the translations.

Apply Lemma~\ref{geometry:chart} with first jets at the ordinary marks.
On $\Sigma_s$ the density is real analytic by
\cite[Proposition~7.1]{Sewing}, with auxiliary depths
$\log(R/r)-\Re s$ and twists $\Im s$ on the individual annuli.
An empty parameter list gives a locally constant scalar. The
comparison proves the first assertion of Theorem~\ref{geometry:variation}.
In particular, a family of varying univalent sewing charts with common
room on smaller overlaps gives such a family at every nonzero sewing
tuple. At a fixed smooth fiber the scalar is also real analytic as a
function of small $\mu\in\mathcal B$ supported away from the marks.
For a transition $g$ close to the identity on a fixed annulus one
may use the identification $z+\chi(z)(g(z)-z)$ in its outside
coordinate. It agrees with the inside identification near the inner
boundary and is the identity near the outer one. This gives smooth
dependence on transitions, including the second derivatives used
in Section~\ref{sec:modes}.

\subsection{Stress insertions and Ward poles}\label{geometry:ward}

For the planar Ward identities, see \cite[Section~8]{Gand}. We use
the independent collar directions above to include variations of
the complex structure of the surface. For a comparison in
Liouville theory at genus at least two see the metric variation
and moduli term in \cite[Theorem~1.1]{Oikarinen}.

Use the complex-linear Wirtinger derivative for the $(1,0)$ variation,
also for complex tests. In the inverse of \eqref{geometry:beltrami}
the $s$ component has zero differential on
$\bar\partial\mathcal V_0$. Hence the derivative of the scalar
on this parameter space is uniquely
\[
                         \partial F(\mu)=[\mu,T_F],
                   \qquad T_F\in\mathcal Q .
\]
In particular, varying the surface away from the mark disks determines
$T_F$ everywhere off the marks. A transition $z_{\rm out}=z+s/z$ near
an unmarked point $a$ at $z=0$ has derivative $T_F(a)$ by
\eqref{geometry:contour}. Equivalently, using just the single annulus
\eqref{geometry:annulus} gives
\begin{equation}\label{geometry:stress}
             T_F(a)=-\frac1{2\kappa}
                   \left.\partial_s F(\Sigma_s)\right|_{s=0}.
\end{equation}
On a surface of positive genus this prescription also fixes the
holomorphic part of the differential, which its poles alone could
leave undetermined.

Put one ordinary mark at $z=u$ with translation frame $z-u$. Take
$v$ holomorphic on the whole disk enclosing it. In the old surface
the perturbed disk embeds by $z\mapsto z+s v(z)$. This moves the
mark at velocity $v(u)$ and gives a factor $|1+s v'(u)|^{5/48}$
by \cite[\S1]{Surface}. Its Wirtinger derivative at zero is
$h v'(u)$ with $h=5/96$. Substituting in \eqref{geometry:contour} gives
\[
 \frac1{2\pi\ii}\oint v(z)T_F(z)\,\dd z
                 =v(u)\partial_u F+h v'(u)F .
\]
In particular,
\begin{equation}\label{geometry:poles}
 T_F(z)=\frac{hF}{(z-u)^2}+\frac{\partial_uF}{z-u}
                      +\text{a holomorphic function near }u .
\end{equation}
For a disk containing several ordinary marks the contour acts by
the sum of these operators, in particular for $v(z)=z^{n+1}$,
$n\ge-1$. For negative powers of $z$ the regular response at the
center can also contribute.

The reflected construction uses $\partial_{\bar s}$ and contours
positive in the conjugate coordinate. For complex tests we extend
both insertions complex linearly. Formula \eqref{geometry:stress}
in an analytic family gives real analytic amplitudes with a new
framed point. The new slot is tensorial by \eqref{geometry:pair},
of weights $(2,0)$ or $(0,2)$. Disjoint insertion disks admit
simultaneous variations, so all such insertions commute by joint
analyticity. In particular any one of them can be added last.
This proves inductively that each chiral stress is holomorphic in
its own coordinate off the other points and each reflected stress is
antiholomorphic there. Repeating the displacement calculation gives
\eqref{geometry:poles} at a previous insertion with its corresponding
weight. For two chiral stresses there are only the double and simple
poles, hence no central term. At a reflected slot both the chiral
weight and the chiral position derivative vanish.

For instance, on a sphere with all slots finite and infinity regular,
let $G$ denote the amplitude before one further chiral insertion.
In an affine coordinate the result is
\[
         T_G(z)=\sum_i\left(\frac{h_i}{(z-u_i)^2}
                         +\frac{1}{z-u_i}\partial_{u_i}\right)G,
                \qquad h_i\in\{5/96,2,0\}.
\]
Indeed the difference is entire and tends to zero at infinity. This
recovers the recursion of \cite[\S11.1]{Sphere} at $c=0$ from
variations of the density. The insertions here are functionals for
separated points. The construction requires neither a local random
stress variable nor a prescription for contacts.

\subsection{Uniformity as the other collars grow}

To compare end embeddings we need a bound on a fixed contour at one
end while the opposite end recedes. For each ordinary mark $i$ take
a disk of radius $l_i$ in its frame, with room beyond the circle,
disjoint from all other disks. Write
$D_0=C_0^{\#\mathrm{marks}}\prod_i l_i^{-5/48}$ as in
\cite[\S1.1]{Sewing}. We use the following uniformity of the proof
of \cite[Proposition~7.1]{Sewing}.

\begin{lemma}\label{geometry:uniform}
Fix the finite graph size, the numbers of marks and insertions,
a clearance $d>0$ and $0<b<1$. Use unit disks at the ends. Require
all end, mark and insertion disks to be disjoint with fixed room
for extension in their local coordinates. Fix a common positive lower
bound on the mark and insertion radii in the prescribed frames.
In the variables
$\xi_e=\tau_e-d$ the density and its separated stress insertions
admit joint holomorphic continuation in the independent depths and
twists to a product of domains
\begin{equation}\label{geometry:domain}
 \begin{aligned}
  \xi_e\in\Omega&=\{\xi\mid \operatorname{dist}(\xi,[0,\infty))<\ve\}\\
     &\quad{}\cup\{\xi\mid \Re\xi>A+B|\Im\xi|^b\},\qquad
                        |\Im\theta_e|<\sigma .
 \end{aligned}
\end{equation}
With $G$ any of these amplitudes, for a single partition test,
\begin{equation}\label{geometry:bound}
             |G|\le C D_0\prod_e w(\xi_e),\qquad
             w(\xi)=\exp\!\big(C\log^2(2+|\Im\xi|)\big).
\end{equation}
The positive constants can be chosen independently of the rest of
the exterior under these conditions. The estimate holds uniformly
for insertion centers on fixed compact contours admitting such
disks locally. In particular it is $O(1)$ on the real rays for
bounded mark costs.
\end{lemma}

\begin{proof}
First take the density alone. In \cite[\S\S7.1--7.2]{Sewing} the
physical collar radii are fixed by the clearance and the chosen
number $D$ of bands for large depths. In these bands the estimate
on the exposed histories of switch counts $N_e$ has the form
\[
 \mu\{N_e\ge k_e\text{ for every }e\}
 \le C_D D_0
     \prod_{e\ {\rm compact}} e^{-\alpha k_e^2}
     \prod_{e\ {\rm late}} e^{-\beta D k_e^2}.
\]
Here the compact range covers bounded depths and the late range
extends to infinity. The mark cost comes from disjoint arms in the
mark disks. Conditional on the initial exterior, the crossing
estimates use disjoint fresh bands, so $\alpha>0$ depends only on
the clearance and $\beta>0$ is independent of $D$. The remaining
connectivity test on the history is bounded by one, including for
loops of the graph.

In \cite[\S\S7.3--7.4]{Sewing} the clock times and complex
neighborhoods use these collar choices. For each partition at count
$N$ the compact bound is $C_\eta e^{\eta N^2}$ for any $\eta>0$
on a sufficiently small neighborhood. The late bound is
\[
      C_D e^{C_*N^2}(2+|\Im\xi|)^{N/2+1},
\]
where $C_*$ can be fixed before $D$. The partition count costs at
most $C_\eta e^{\eta N^2}$. Choose $2\eta<\alpha$ and then
$\beta D>C_*+\eta+1$. Completing the square in the remaining
Gaussian sums gives \eqref{geometry:bound}. In particular, accuracy
requirements on the surface charts and thresholds on the mesh
can depend on the individual surface. They drop out before taking
the holomorphic limit with this bound.

For \eqref{geometry:stress} cover a compact contour by finitely many
patches in which we can translate one small disk with fixed $r,R,\kappa$.
Include the auxiliary plumbings in the graph, decreasing the common
clearance if necessary. Their depths stay in a compact positive
interval and their twists have common complex neighborhoods.
Cauchy's estimate there gives \eqref{geometry:bound} with the original
product of weights. The same argument applies in several disjoint
disks. If a contour lies inside an end disk, first shrink that disk
past the contour. Shrinking the two end radii to $r_1,r_2$ replaces
$p_e$ by $p_e/(r_1r_2)$ in the bound, a fixed translation of depth
permitted on a sufficiently late ray.
\end{proof}

\subsection{Transport through a collar and dependence on jets}

On one empty collar write $zy=p$ and let $T_z,T_y$ be the coefficients
of the same quadratic differential. For $n\in\Z$ put
\[
          M_n^z=\frac1{2\pi\ii}\oint z^{n+1}T_z(z)\,\dd z
\]
on a positive circle, and use the same convention for $y$. The change
of variables gives
\begin{equation}\label{geometry:transport}
                         M_n^z=p^n M_{-n}^y .
\end{equation}
Indeed $T_z=T_y(\dd y/\dd z)^2$, and the sign in $\dd y/\dd z=-y/z$
cancels the reversal of orientation. In the inverse coordinates
$1/z,1/y$ the indices reverse, giving $p^{-n}$ as in
\cite[\S11.3]{Sphere}. For $n=0$ a logarithmic dilation from the
inside multiplies $p$ by $e^s$. Hence $M_0^z=p\partial_p F$.
Writing $p=e^{-\tau+\ii\theta}$ gives the action
\begin{equation}\label{geometry:zero}
 p\partial_p\big(e^{-\lambda\tau+\ii\ell\theta}\tau^j\big)
 =\frac{e^{-\lambda\tau+\ii\ell\theta}}2
                 \big((\lambda+\ell)\tau^j-j\tau^{j-1}\big),
\end{equation}
with the last term absent for $j=0$. The reflected action replaces
$\ell$ by $-\ell$ in the multiplier. This formula holds on the actual
asymptotic coefficients. Indeed the finite contour projection $Q_n$
of \cite[Lemmas~8.1--8.2 and their proofs]{Sewing} retains every
order below $n-2$ and, for fixed $n$, has error
$O_n(e^{-(n-2)\tau})$ late in a small complex tube. Cauchy's estimate
preserves this error after differentiating depth and twist on a
smaller tube. We give the coefficient extraction in detail below.

\begin{lemma}\label{geometry:jets}
If two embeddings at one end agree through degree $K\ge1$, changing
one to the other changes the density by $O(|p|^K)$ as $p\to0$
at fixed real depths and twists of positive clearance on the other
edges. Thus all joint coefficients with $\lambda<K$ at this edge
are unchanged.
\end{lemma}

\begin{proof}
Write the second embedding as $E\circ g$, where $E$ is the first and
$g(z)=z+O(z^{K+1})$. Interpolate by $g_u(z)=z+u(g(z)-z)$ for
$0\le u\le1$. On a common smaller disk the derivatives are uniformly
close to one, giving univalent maps with the other disks still
disjoint. In the coordinate of the current embedding $E\circ g_u$,
the transition to parameter $u+s$ is $g_u^{-1}\circ g_{u+s}$,
with velocity at $s=0$ given by
\[
                    \eta_u(z)=\frac{\partial_u g_u(z)}{g_u'(z)}
                              =O(z^{K+1}).
\]
Complexify the interpolation parameter locally to take its two
Wirtinger derivatives. By \eqref{geometry:contour} the chiral
derivative is the integral against $\eta_u$, and transporting it
as in \eqref{geometry:transport} gives
\begin{equation}\label{geometry:small}
 \frac1{2\pi\ii}\oint\eta_u(z)T_z(z)\,\dd z
     =\frac1{2\pi\ii}\oint y\,\frac{\eta_u(p/y)}{p/y}\,
                                      T_y(y)\,\dd y .
\end{equation}
On a fixed $y$-circle the vector coefficient is $O(|p|^K)$.
Lemma~\ref{geometry:uniform}, after shrinking the retained disks,
bounds $T_y$ there uniformly in $u$ and small $p$. The reflected
derivative has the same bound for its integral. Adding the two
derivatives and integrating along the real interval proves the
estimate, in the original parameter $p$.

At fixed real values of the other parameters, separate the twists
by Fourier uniqueness. A first nonzero exponential times a polynomial
at $\lambda<K$ would contradict the estimate, so all such terms
vanish in the difference. Extracting further edges successively
as in \cite[Theorem~1.3 and \S4.3]{Surface} proves the joint assertion.
For a self-gluing the two preimages still have disjoint disks in
the normalization, which is all the argument uses.
\end{proof}

The estimate allows a constant times $|p|^K$ itself. We therefore
take $K=\lfloor\lambda\rfloor+1$ even at an integer order.
Applying Lemma~\ref{geometry:jets} one end at a time gives the jet
orders in Theorem~\ref{geometry:variation}.

\subsection{Extracting the stress coefficients}\label{geometry:extraction}

It remains to differentiate the coefficients with respect to the
surface on which they live. The point is to use a fixed contour
operation and a fixed finite interpolation for each coefficient.

\begin{proposition}\label{geometry:interchange}
In a graph with additional auxiliary plumbings, extraction of any
fixed coefficient \eqref{geometry:monomial} leaves a holomorphic
function of the complexified remaining depths and twists on
\eqref{geometry:domain}, bounded by a constant times $D_0$ times the
product of their weights. On the real domain it gives the coefficient
obtained by first sewing all remaining edges. Derivatives in auxiliary
parameters commute with this operation. The differentiated scalar has
the differentiated coefficients, also for finitely many disjoint
stress insertions and their integrals over separated fixed contours.
\end{proposition}

\begin{proof}
We recall the interpolation in \cite[\S\S8.3--8.4]{Sewing}, based
on \cite[Proposition~7.1]{Disk}. For one selected edge use
$u=\tau-d$ on the real ray. Suppress all remaining variables, and
write $g$ for the density or a partial coefficient already obtained.
The operation is
\[
 Q_n g(s,\theta)=\frac{1}{2\pi\ii}
              \int_\Gamma g(\xi,\theta) K_n(\xi-s)\,\dd\xi,\qquad
 K_n(v)=\int_{\R}e^{vr}\varphi_n(r)\,\dd r .
\]
Here $\varphi_n$ is the smooth window of \cite[\S8.1]{Sewing},
supported in $[-2,2n-1]$ and equal to one on $[0,n-2]$.
The upward contour is $\xi=A_1+\ii y+D(1+\ii y)^b$ with $D$ and
then $A_1$ sufficiently large to lie inside $\Omega$. For fixed $n$
and $s$ in a compact set, the transform estimate there bounds
$|K_n(\xi-s)|$ by
$C_n\exp(C_n|y|^b-c|y|^\delta)$ for some $b<\delta<1$.
This is integrable even with the weight in \eqref{geometry:bound}.
The product bound gives domination on the product of all the
selected contours.

Initially take all remaining depths real and greater than
$\max(d,\log 64)$, with real twists. The successive real expansions of
\cite[\S4.3]{Surface} give the actual enlarged joint coefficients
at the next extraction, in any order. Denote them in the translated
variable $u$ by $b_{\lambda\ell j}$. By
\cite[Lemma~8.2]{Sewing},
\begin{equation}\label{geometry:projection}
 Q_n g(s,\theta)=
 \sum_{\lambda,\ell,j} b_{\lambda\ell j}\,e^{\ii\ell\theta}
           (-\partial_\lambda)^j
              \big[e^{-\lambda s}\varphi_n(\lambda)\big].
\end{equation}
The sum is finite. For a desired exponent choose $n>\lambda+2$.
At this exponent the window has value one and all its positive
derivatives vanish, also at zero. Thus the coefficient of
$e^{-\lambda s+\ii\ell\theta}s^j$ is exactly $b_{\lambda\ell j}$.

Take the common finite list through $2n$ from
\cite[Theorem~1.3]{Surface}, including all lower polynomial degrees
at each exponent and spin. On any open bounded interval of positive
$s$ times the twist circle these functions are linearly independent.
Fourier uniqueness separates the spins. At one spin, sufficiently
high powers of $\partial_s+\lambda'$ for every other exponent
$\lambda'$ kill the other terms and preserve the degree of a nonzero
polynomial at the chosen exponent. Thus the evaluation vectors span,
and we can invert one finite matrix of evaluations on this set.
Applying the resulting fixed linear combination to $Q_n g$ gives a
holomorphic extension with the required bound in the remaining
variables. Its constant may depend on the matrix. Induction proves
the assertion for all selected edges, with uniqueness from the real
open box. This also continues \eqref{geometry:projection} in the
remaining variables, since we can extract each coefficient in the
transition region of $\varphi_n$ using a larger fixed window.
Translating from $u$ back to $\tau$ makes a fixed invertible
triangular change in each polynomial, including the constant
exponential factor.

If some remaining depths are short, first sew all the remaining
edges at their fixed real parameters. The selected end disks are
unchanged, and the common list still applies. The density of this
smaller graph agrees for real selected variables with the original
specialization, so their holomorphic extensions in those variables
agree by uniqueness. We can take the same contours sufficiently far
to the right. The same interpolation therefore recovers the actual
coefficients there, even at these short depths.

Cauchy's formula in the auxiliary variables now commutes with the
integrals by the product domination. To identify the result also
as the coefficients of the differentiated scalar, apply the
fixed-$n$ late error bound for $Q_n$ used in
\eqref{geometry:zero}. It holds with the remaining product of weights
for the density and for each partial coefficient, by the bound just
proved and the one-variable estimate in the proof of
\cite[Lemma~8.1]{Sewing}. It therefore persists after Cauchy
differentiation on smaller neighborhoods. For any strict cutoff
below $n-2$, equation \eqref{geometry:projection} gives the claimed
coefficients through that cutoff. Repeating in successive variables
gives the joint assertion.

Finally, \eqref{geometry:stress} uses just such a derivative. For
centers moving on a fixed contour the holomorphic continuations
depend continuously on the centers on compact subsets. Indeed
Lemma~\ref{geometry:uniform} gives normality, and convergence on
the real box follows from the smooth-surface analyticity already
proved, determining every subsequential limit. The same uniform
bound and a finite cover give dominated integration around the
contour. This works also for a fixed finite collection of separated
contours.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{geometry:variation}]
On the smooth normalization take first jets at ordinary marks and
order $b_e$ at both preimages of a selected node. Use the auxiliary
annuli of Lemma~\ref{geometry:chart} away from these disks and
retain the selected plumbings as independent variables.
Proposition~\ref{geometry:interchange} gives analyticity of $C$ in
the auxiliary parameters. The local comparison preserves just the
jets we specified. By Lemma~\ref{geometry:jets} these suffice to
identify $C$ under the comparison. If a disk has to be shrunk, the
fixed translation of depth only mixes polynomial degrees at the
same exponent and spin. Thus $C$ is real analytic in the asserted
data.

By Lemma~\ref{geometry:dual}, $\partial C$ is represented by a
quadratic differential with pole orders at most $b_e+1$ at the
preimages. Formula \eqref{geometry:stress} and
Proposition~\ref{geometry:interchange} identify it pointwise away
from the specified points with the coefficient extracted from
$T_F$. In a chart at a preimage the residue of $v(z)T_C(z)\,\dd z$
for a holomorphic vector field $v$ gives the variation of the
embedding jet by $z\mapsto z+s v(z)$, by
\eqref{geometry:contour}. At ordinary marks
\eqref{geometry:poles} holds with $C$ in place of $F$.
The same argument in the conjugate variable gives the reflected
statement.
\end{proof}
\section{Virasoro operators at the individual rims}\label{sec:modes}

The vector field $\zeta^{-1}\partial_\zeta$ has a pole at the
center of a disk. Its flow still changes the transition function
across a ring around the center. In this way every Laurent monomial
gives a variation in the empty collar of a cap of any genus. It
has to respect every relation among projections of caps to a radial
block. The useful identity moves the transition across the sewing
annulus, where it acts on the cap used to test the relation. We will
also need the freedom to put two transitions in the same collar, in
either order.

For the planar actions, including closability and changes of coordinate
by finite jets, see \cite[Theorems~8.1 and 8.3, Proposition~9.2]{Gand}.
Our assertion here is algebraic and includes states tested by caps
of arbitrary genus.

\subsection{The pairing and the actions}

Fix $k\geq 1$ and use the intrinsic densities of critical triangular
site percolation, with exact partitions without singletons,
shared names and positive
offsets of Section~\ref{sec:joint}. We take the mesh limit at each
fixed smooth sewing before taking any derivatives or radial limits.
Allow all genera, disconnected caps and all shared counts $r$. Write
\[
 V_\alpha=\Pi_\alpha H,\qquad
 V=\bigoplus_\alpha V_\alpha,\qquad
 [X]_\alpha=\Pi_\alpha i(X)
\]
for the joint blocks, their algebraic direct sum and the projection
of a cap. A missing label denotes the zero space. We use $q_j=
\ep^{-T_j+\ii\theta_j}$, $T_j\geq0$, for the \emph{additional} sewing parameter
at rim $j$, so that the product of the two end coordinates is
$p_j q_j$. Write $K_q(X,Y)=f(Y)S(T)R(\theta)i(X)$.

For $\alpha=(\rho,\ell)$ the term of this matrix entry at $\alpha$
is
\begin{equation}\label{modes:polynomial}
 \ep^{-\rho\cdot T+\ii\ell\cdot\theta}
 f(Y)\exp\Big(-\sum_j T_jN_j\Big)[X]_\alpha .
\end{equation}
Here the exponential involving the nilpotents is a finite polynomial.
We use the finite-order identification in
Sections~\ref{sec:joint} and~\ref{sec:shifts}. In particular the
coefficient with all log degrees zero, in the additional parameters,
is
\[
 C_\alpha(X,Y)=f(Y)[X]_\alpha.
\]
Exchanging the caps preserves the marked sewing at every $q$. By
uniqueness of the joint coefficients, $C_\alpha$ is symmetric.
Extend it bilinearly to the formal span of caps. Its radical is the
kernel of $X\mapsto[X]_\alpha$, since the columns separate $H$.
This map is onto $V_\alpha$ by density of the rows and finite
dimension. Thus
\begin{equation}\label{modes:pairing}
 B_\alpha([X]_\alpha,[Y]_\alpha)=C_\alpha(X,Y)
\end{equation}
is a perfect symmetric complex bilinear pairing on $V_\alpha$. Write
$B$ for the direct sum pairing, with distinct labels orthogonal.
The same construction separates the counts $r$, since the matrix
vanishes between different counts. We use the graded pairing and
mode conventions of \cite[\S\S5.1--5.2]{Products} and
\cite[\S\S11.2--11.3]{Sphere}. Here we test the radical against
caps of every genus and implement the modes by varying the caps
themselves.

\begin{theorem}[Modes at a cut]\label{modes:actions}
At each rim $j$, the space $V$ carries two commuting Virasoro actions
of central charge zero. They preserve $r$ and commute with all actions
at the other rims. With $e_j$ the $j$th coordinate vector, put
\[
 \alpha_{j,n}^{\sigma}=(\rho-ne_j,\ell-\sigma ne_j),
 \qquad n\in\Z,\quad \sigma\in\{+1,-1\}.
\]
The operators and their transposes for $B$ satisfy
\begin{equation}\label{modes:shifts}
 \begin{aligned}
 L_{j,n}V_\alpha&\subseteq V_{\alpha_{j,n}^{+}},
 &L_{j,n}^{\top}&=L_{j,-n},\\
 \bL_{j,n}V_\alpha&\subseteq V_{\alpha_{j,n}^{-}},
 &\bL_{j,n}^{\top}&=\bL_{j,-n}.
 \end{aligned}
\end{equation}
On $V_\alpha$ the zero modes are given by
\begin{equation}\label{modes:zero}
 L_{j,0}+\bL_{j,0}=H_j=\rho_j I+N_j,\qquad
 L_{j,0}-\bL_{j,0}=J_j=\ell_j I.
\end{equation}
Products of modes on projected caps are derivatives of successive
collar deformations at the resulting grade.
\end{theorem}

The domain in this statement allows transitions out of any fixed
finite list of grades. We make no boundedness assertion for these
modes on $H$. We prove the theorem in the next four subsections.

\subsection{Realizing a word by sewings}

Suppress the rim index and write $\gamma=\ep^{-a+\ii u}$ and
$\delta=\ep^{-b+\ii v}$ for the two offsets. In the disk coordinates
$z,w$ the sewing reads $zw=\gamma\delta q$. In the outward coordinates
\[
 \zeta=\gamma/z,\qquad \omega=\delta/w
\]
it reads $\omega=1/(q\zeta)$. Each cap has a free annulus up to
radius one, starting at $|\gamma|$ or $|\delta|$. Use the local flows
\begin{equation}\label{modes:flow}
 g_0(\tau)(\zeta)=\ep^\tau\zeta,\qquad
 g_n(\tau)(\zeta)=\zeta(1-n\tau\zeta^n)^{-1/n}\quad(n\ne0)
\end{equation}
of $\zeta^{n+1}\partial_\zeta$. The branch is the one through the
identity. On any fixed compact annulus in $\C^\times$ the maps are
univalent for sufficiently small complex $\tau$, as is seen by using
the inverse flow on a slightly larger annulus.

In the free annulus of $X$ insert the transition
$\zeta_{\rm out}=g_n(\tau)(\zeta_{\rm in})$. Retain the inner piece
and complete the outer side to infinity in $\zeta_{\rm out}$. Choose
a fixed $\gamma'$ with $|\gamma'|<1$ and with $|\gamma'|$ strictly
beyond the transition and its buffered overlap. The new end chart
$z'=\gamma'/\zeta_{\rm out}$ then has room beyond its closed unit
disk, and we use $\gamma'$ as the new offset. Denote this cap by
$X_n(\tau)$. The ordinary marks, their frames and the other ends stay
fixed. At $\tau=0$ the new cutoff gives the same scalar with every
opposite cap at every additional sewing, hence the same projected
vectors. The construction for $Y$ uses $\omega$.

For a finite word choose successive disjoint annuli in outward order,
leaving room between them for the intermediate cutoffs and room at the
end for the last disk. Once the annuli are fixed, shrink all parameter
neighborhoods. The maps and their inverses then continue across the
intervening compact annuli. Using them to change coordinates on the
overlaps gives the composite transition, with the outer factor on the
left. The same continuation permits moving a transition within an
empty collar. All comparisons fix the marked charts.

We will use a fixed graph for the entire parameter neighborhood of
each word. To construct it, write $D_s(\zeta)=s\zeta$. For $n\ne0$
choose a sufficiently small fixed $c\ne0$ and set $h=g_n(c)$. Scaling
the flow time gives
\begin{equation}\label{modes:dilations}
 h D_s h^{-1}D_s^{-1}=g_n\big(c(1-s^{-n})\big).
\end{equation}
The derivative of the time on the right at $s=1$ is $nc\ne0$.
Thus $s$ is a holomorphic function of the desired time near zero.
Use one inner ring for $D_s^{-1}$ in $\zeta$ and a separate outer ring for $D_s$
in the coordinate $\xi=h^{-1}(\zeta)$. Both rings fit with slack
by the smallness of $c$. The zero mode needs only one dilation.

In a dilation coordinate $\xi$ take a closed ring
$R_1\leq|\xi|\leq R_2$ strictly inside the available annulus,
$0<R_1<R_2$. Cap the inner piece with chart $R_1/\xi_{\rm in}$
and the outer piece with chart $\xi_{\rm out}/R_2$. Sewing with
product $sR_1/R_2$ imposes precisely
$\xi_{\rm out}=s\xi_{\rm in}$, at strictly positive clearance for
$s$ close to one. Apply this construction also to inverse dilations.
Cutting at all these rings gives fixed vertices with disjoint
extended unit disks, including the final end disks on both sides.
This works simultaneously for words on either cap and at several
rims. The original $k$ edges remain free to vary independently, to
arbitrarily large depths. All auxiliary edges stay in a compact
region of positive clearance. The marked partition is unchanged.

\subsection{Differentiating a fixed coefficient}

The transfer across an annulus will multiply a derivative by
$q_j^{-n}$. In particular, errors in differentiating can grow
exponentially with the length. We give the finite-order estimate that
allows this multiplication.

\begin{lemma}\label{modes:comparison}
For every fixed finite word the projected cap at each grade is
real analytic in the deformation parameters near zero. For a word
on the two caps, derivatives of orders one and two of $K_q$ have,
through any prescribed total order, the joint coefficients obtained
by differentiating \eqref{modes:polynomial}. The same comparison
holds after multiplication by $q_j^{-n}$ or $\overline q_j^{-n}$,
with the corresponding shift of exponents and spins.
\end{lemma}

\begin{proof}
First fix a coefficient, including its log degrees. Apply the
coefficient extraction of Section~\ref{sec:geometry} to the original
edges of the graph just constructed. The auxiliary edges are left as
variables. Recall that the extraction in
\cite[\S\S8.3--8.4]{Sewing} uses a fixed contour projection whose
multiplier equals one near the desired order and vanishes at high
orders, followed by interpolation
in a finite list of exponential polynomials and characters. The
product bound makes the result holomorphic in the complexified
depths and twists of the remaining edges. At real auxiliary
parameters we may equally sew those edges first. The scalar on the
remaining real variables is the same, so its continuation and the
fixed interpolation give the actual coefficient for the deformed
caps, even at short auxiliary depths. Passing to the additional
parameters $q_j$ translates the log polynomials by fixed amounts and
rescales their coefficients. These are the polynomials in
\eqref{modes:polynomial}. Thus every coefficient is real analytic in
the word parameters. Testing against a fixed finite separating list
of columns gives the assertion for the projected vector.

For the second assertion let $T=u\mathbf{1}+s$, where $u\to\infty$
and $s$ varies over a bounded open box of positive lengths. Take
arbitrary real twists. Choose $A$ away from the total orders
$\sum_j\rho_j$. The finite sum of \eqref{modes:polynomial} through
total orders below $A$ has error $O_A(\ep^{-Au})$, uniformly for
the parameters of the word in a sufficiently small closed neighborhood.
Indeed, on the complementary spectral space the diagonal step of
length one has spectral radius strictly below $\ep^{-A}$.
The remaining fractional step, $S(s)$ and the rotations are
uniformly bounded. The row and column bounds of
Section~\ref{sec:joint} are uniform here because the mark disks are
unchanged and the new offsets have lengths bounded away from zero.

The joint continuation of \cite[Proposition~7.1]{Sewing} on our
fixed graph gives a uniform bound on the real derivatives through
order three in the word parameters. Indeed the complex neighborhoods
in the auxiliary depths and twists have fixed radii and the bound
there is independent of the real translations of the original
depths and twists. Apply Cauchy's estimate and the chain rule to
the auxiliary parameters. For the finite sum, the first part of
the proof gives bounds through order three by a polynomial in $u$
on a smaller neighborhood.

Take first or second differences in the real parameter coordinates
with step $\epsilon=\ep^{-Au/3}$, dividing by the corresponding
power of $\epsilon$. For a derivative of order $d=1,2$ the
undifferentiated error contributes at most
$O_A(\epsilon^{-d}\ep^{-Au})$. Taylor's formula costs at most
$O_A((1+u)^M\epsilon)$ for some $M$ in replacing both differences
by derivatives. The resulting error is
\[
 O_A\big((1+u)^M\ep^{-Au/3}\big).
\]
For a desired total order $L\geq0$ take $A>3(L+|n|)$ before
multiplying by either transfer factor. This leaves an error
$o(\ep^{-Lu})$ even after the multiplication.

To recover the individual labels, separate the characters in
$\theta$ and compare the distinct exponential rates and polynomial
powers of $u$ successively. At a fixed total rate the coefficient of
$u^0$ is a sum of terms $\ep^{-\rho\cdot s}P_\rho(s)$, with the full
translated polynomials evaluated at $T=s$. Independence of exponential
polynomials on intervals, applied in each coordinate of $s$, separates
all these terms even when their total rates coincide. This also works
for the shifted labels, including any negative orders produced by a
transfer factor. We have used only finite expansions.
\end{proof}

\subsection{Transfer and descent}

Fix $q$ with nonzero entries and work first at rim $j$, suppressing
$j$ on the deformed caps. The exact geometric identity is
\begin{equation}\label{modes:transfer}
 K_q(X_n(\tau),Y)
   =K_q\big(X,Y_{-n}(\tau q_j^{-n})\big).
\end{equation}
Indeed, let $I_*(\zeta)=1/\zeta$. The relation
$\omega=I_*D_{q_j}g_n(\tau)\zeta$ is equivalent to
\[
 g_{-n}(\tau q_j^{-n})\omega=I_*D_{q_j}\zeta .
\]
For $n\ne0$ the first relation reads
$\omega^n=(q_j\zeta)^{-n}-n\tau q_j^{-n}$, and the opposite flow
adds back the subtracted term. The branches agree at the identity.
For $n=0$ this is the dilation rule. Continuing the coordinate
change over the intervening empty annulus gives a biholomorphism
fixing the marks and frames. Its domain in $\tau$ need only be a
neighborhood of zero for the fixed $q$. It can shrink as the seam
lengthens.

Take Wirtinger derivatives at zero in \eqref{modes:transfer}.
Write $\partial^+=\partial_\tau$ and
$\partial^-=\partial_{\overline\tau}$. The factors on the right
are $q_j^{-n}$ and $\overline q_j^{-n}$, respectively. They
multiply every power of the log polynomial by the same exponential
and character. For $\alpha'=\alpha_{j,n}^{\sigma}$, comparison of
the constant coefficients by Lemma~\ref{modes:comparison} gives
\begin{equation}\label{modes:descent}
 B_{\alpha'}\big(\partial^\sigma[X_n(\tau)]_{\alpha'},[Y]_{\alpha'}\big)
 =
 B_\alpha\big([X]_\alpha,\partial^\sigma[Y_{-n}(\tau)]_\alpha\big),
 \qquad \tau=0 .
\end{equation}
If a linear combination of caps has zero projection at $\alpha$,
the corresponding derivative on the left pairs to zero against
every test at $\alpha'$. Perfection forces the derivative vector to
vanish. The argument includes a missing source grade by taking its
coefficient to be zero, and a missing target gives the zero map.
We may therefore define
\begin{equation}\label{modes:definition}
 L_{j,n}[X]_\alpha
   =\left.\partial_\tau[X_n(\tau)]_{\alpha_{j,n}^{+}}\right|_0,
 \qquad
 \bL_{j,n}[X]_\alpha
   =\left.\partial_{\overline\tau}[X_n(\tau)]_{\alpha_{j,n}^{-}}\right|_0 .
\end{equation}
The deformations preserve the names. Interchanging the roles of
the caps identifies the right derivative of
\eqref{modes:descent} with the opposite mode of the same chirality.
This proves \eqref{modes:shifts}.

The change $\zeta\mapsto\ep^\tau\zeta$ replaces $q_j$ by
$q_j\ep^\tau$. Thus $T_j$ decreases by $\Re\tau$ and $\theta_j$
increases by $\Im\tau$. Differentiating
\eqref{modes:polynomial} inserts
$(\rho_j I+N_j+\ell_j I)/2$ for $\partial_\tau$ and
$(\rho_j I+N_j-\ell_j I)/2$ for $\partial_{\overline\tau}$.
Testing the constant terms proves \eqref{modes:zero}. In particular
the plus sign of $N_j$ comes from the negative exponent in the
propagator. The nilpotent that generates translation of the log
polynomial in \cite[\S5.1]{Products} is $-N_j$ in this convention.

For a product, apply \eqref{modes:definition} to the outermost
letter while the inner letters have fixed small parameters.
Its input is the projection of the already deformed cap at the
intermediate grade. Differentiate this identity in the inner
parameters. The outer operator is a fixed linear map between
finite-dimensional spaces, so it passes through those derivatives.
Iteration identifies any product, in outer-to-inner order, with the
corresponding mixed derivative of the cap projected at the final
grade. This argument applies even if an intermediate grade is absent.

\subsection{Comparing two orders of insertion}

Analyticity along each word separately would leave a question about
the derivatives of \emph{different} words. We compare them at fixed
nonzero $q$ in a common chart of marked deformations.

Put the transitions $g_m(s)g_n(\tau)$ and $g_n(\tau)g_m(s)$ in
the same ring, using the continuation across empty annuli described
above. To see the dependence on the composite $g$, choose a smooth
cutoff $\chi$ on this ring, equal to one near the inner boundary and
zero near the outer boundary. In the outer coordinate use
\[
 \zeta\longmapsto \zeta+\chi(\zeta)\big(g(\zeta)-\zeta\big)
\]
to identify the original surface with the changed one. This matches
the identity in the retained charts and gives a diffeomorphism by
smallness in $C^1$ and degree one. Its Beltrami coefficient is
supported away from the marks and depends smoothly on $g$ near
the identity. By Section~\ref{sec:geometry} the framed scalar is
smooth in this deformation chart, also on components with
automorphisms. In particular we can apply the real second-order
chain rule to the same function for the two composites.

Their first derivatives agree. Hence the second differential of
the scalar as a function of the transition cancels in the difference
of mixed derivatives. In the holomorphic component the difference
of the mixed transition terms at zero is
\[
 \begin{aligned}
 &\partial_s\partial_\tau
   \big(g_m(s)g_n(\tau)-g_n(\tau)g_m(s)\big)(\zeta)\big|_{0}\\
 &\hspace{2em}=(m+1)\zeta^m\zeta^{n+1}
                 -(n+1)\zeta^n\zeta^{m+1}
              =(m-n)\zeta^{m+n+1}.
 \end{aligned}
\]
These Wirtinger derivatives annihilate the conjugate transition.
The scalar difference is therefore $m-n$ times the first derivative
for $g_{m+n}$. Conjugating the differentiation variables gives the
same calculation in the reflected component. For
$\partial_s\partial_{\overline\tau}$ both mixed transition terms
vanish, since the transition itself is holomorphic in the parameters
and its conjugate is antiholomorphic. Deformations at distinct rims
commute by disjoint support.

Compare the coefficients of these identities by
Lemma~\ref{modes:comparison}. The product rule for projected caps
just proved, followed by separation by the opposite caps, gives
\begin{equation}\label{modes:brackets}
 \begin{aligned}
 {[L_{j,m},L_{j,n}]}&=(m-n)L_{j,m+n},\\
 {[\bL_{j,m},\bL_{j,n}]}&=(m-n)\bL_{j,m+n},\\
 {[L_{j,m},\bL_{j,n}]}&=0 .
 \end{aligned}
\end{equation}
The comparison includes $m+n=0$. The intrinsic scalar on the
marked surface is unchanged by the coordinate identifications, so
there is no extra factor in comparing the two orders. This proves
Theorem~\ref{modes:actions}.

\subsection{A disk and the vacuum}

Take one rim and a spherical cap with ordinary marks $u_i$ in
the inner $\zeta$-disk, in translation frames. For $n\geq-1$ the
flow extends across the whole interior for small time. We can put
the changed cap back into the original exterior by moving the
marks to $g_n(\tau)(u_i)$. The frame factor from
\cite[\S1]{Surface} is
$\prod_i |g_n(\tau)'(u_i)|^x$. Thus in scalar tests the derivative
on the cap acts by
\[
 \sum_i\left(u_i^{n+1}\partial_{u_i}
           +h(n+1)u_i^n\right),\qquad h=x/2=5/96 ,
\]
where the weight term is zero for $n=-1$. This agrees with the disk
Ward rule of Section~\ref{sec:geometry}.

Let $\Omega$ be the empty spherical vacuum at $(0,0)$, normalized
by $B(\Omega,\Omega)=1$. The vacuum line has zero radial and
angular generators. Positive modes kill it by the lower bound on
orders. Suppress the rim index. Equations~\eqref{modes:shifts}
and~\eqref{modes:brackets} give
\[
 B(L_{-2}\Omega,L_{-2}\Omega)
   =B(\Omega,4L_0\Omega)=0 .
\]
The vector is nevertheless nonzero. Take a disk $Y$ with two
distinct marks $u,v$ in one private block. By transposition its
pairing at grade $(2,2)$ is obtained by applying the cubic
derivative on $Y$ to the capped two-point density. Indeed the
coefficient at $(0,0)$ is the unsown product, and the empty cap
contributes one. With $C$ the sphere constant of
\cite[Theorem~1.1]{Surface}, the result is
\begin{align*}
 B\big(L_{-2}\Omega,[Y]_{(2,2)}\big)
 &=\big(u^3\partial_u+v^3\partial_v+3h(u^2+v^2)\big)
      C|u-v|^{-2x}\\
 &=h(u-v)^2 C|u-v|^{-2x}\ne0 .
\end{align*}
Thus a zero self-pairing here is compatible with detection by
ordinary marks.

\subsection{The obstruction after cyclic restriction}

There is a different way to record the dependence on a handle.
Take the unmarked two-hole sphere as a single row, propagate it,
and retain only the space it generates. Its two rim lengths enter
through their sum, as do the two angles. This forces an eigenspace
bound that already fails for the level-two Virasoro descendants.

\begin{proposition}\label{modes:cyclic}
Consider the cyclic realization of Section~\ref{sec:joint} for the
unmarked two-hole sphere. Also allow the quotient by the common
kernel of all two-ended columns at base lengths $\log 2$ and zero
angles, together with their positive shifts and rotations.
Write $H_{\rm c}$ and $J_{\rm c}$ for the radial and angular
generators in the convention of \eqref{modes:zero} for this one seam.
On its algebraic sum of finite blocks there is no charge-zero
Virasoro action with
$L_0=(H_{\rm c}+J_{\rm c})/2$ and shifts
$(\rho,\ell)\mapsto(\rho-n,\ell-n)$.
\end{proposition}

\begin{proof}
Recall the length normalization of
\cite[\S4.2]{Surface}. Take $k=2$, $r=0$, with sphere end
coordinates $z,4/z$ and base lengths $\log 2$ on both sides of
each rim, with zero angles. For the additional propagation
$S((t/2,t/2))R((\theta/2,\theta/2))$ elimination of $z$ gives
\[
 y_1 y_2= \tfrac1{64}\ep^{-t+\ii\theta}
\]
in the opposite end coordinates. In particular order $x$ in
$|y_1y_2|$ is order $x$ in this evolution. To detect it take a
column consisting of two spheres with one end and one mark each,
and require the marks to form a private pair. By
\cite[Theorem~1.1]{Surface} the capped value is zero and the
coefficient of $|y_1y_2|^x$ is the product of two positive pair
densities divided by $C$. This test belongs to the stated column
family, so the grade $(x,0)$ occurs in both realizations.

At each grade the projected cyclic row and its translates span the
block. The rotation is scalar there and the radial translates span
the powers of one nilpotent on that row. Thus there is at most one
Jordan chain, also after the column quotient. In particular the
joint eigenspace has dimension at most one.

Suppose the indicated action exists. Choose a nonzero joint
eigenvector $v$ at $(x,0)$, of chiral weight $h=5/96$. Every
positive mode kills it since $x<1$ and all orders are nonnegative.
The vectors $L_{-2}v$ and $L_{-1}^2v$ would both be joint
eigenvectors at $(x+2,2)$ if nonzero. Indeed the shifts fix their
spin, and commuting $L_0$ through either word increases the weight
by two. Testing them by $L_2$ and $L_1^2$, in that order, gives
the matrix of multiples of $v$
\[
 \begin{pmatrix}
  4h & 6h\\
  6h & 4h(2h+1)
 \end{pmatrix}.
\]
For example, $[L_2,L_{-1}]=3L_1$ gives the upper right entry,
and $L_1L_{-1}^2v=2(2h+1)L_{-1}v$ gives the lower right.
The determinant $h^2(32h-20)$ is nonzero at $5/96$. The two
vectors would be independent, contradicting the eigenspace bound.
\end{proof}

The actions in Theorem~\ref{modes:actions} use the two rims
independently, before making this cyclic restriction.
\section{Two tori and the information lost on disks}\label{sec:tori}

One can use ordinary marks on a disk to distinguish an exterior of
genus $g$ from every exterior of smaller genus
\cite[Theorem~1.3]{Disk}. What can escape disk tests on \emph{both}
sides of a circle? We will make each torus use the handle of the
other. On each side a ring keeps the marked clusters away from
their own handle. The same ring admits the clusters arriving from
the opposite side.

Take one rim and no shared names. A disk test means an ordinary
diagram of genus zero on the component carrying the rim, with
arbitrary admissible chart and marks. Components away from the
rim contribute a scalar, possibly zero. Write
$C_{\rho,\ell,j}(X,Y)$ for the coefficient of
$e^{-\rho T+\ii\ell\theta}T^j$ in the pairing with
\[
 zy=q=\tfrac14 e^{-T+\ii\theta}.
\]
Thus $X,Y$ start at length $\log 2$ and angle zero when we apply
the realization of Section~\ref{sec:joint}. We suppress these
initial offsets. Set
\[
 m=2n+4,\qquad a(n)=\frac{(2m)^2-1}{12},\qquad n\ge2.
\]

\begin{theorem}[Two fixed tori]\label{tori:pair}
There are two tori with fixed sewing charts such that for every
integer $n\ge2$ and every finite $L\ge a(n)$ one can choose finite
real combinations $X$ on the first torus and $Y$ on the second.
Each diagram in $X$ has exactly two private blocks and each in
$Y$ has exactly $n$. For every disk test $Z$,
\[
 C_{\rho,\ell,j}(X,Z)=C_{\rho,\ell,j}(Z,Y)=0
 \qquad (\Re\rho\le L).
\]
On the pair $(X,Y)$ all coefficients with $\Re\rho<a(n)$ vanish,
as do those with $\Re\rho=a(n)$ and $j>0$. Moreover
\[
 C_{a(n),0,0}(X,Y)>0 .
\]
\end{theorem}

Gandolfi's planar separator tests already give these numerical
orders and a spin-zero projection with a positive pairing
\cite[\S14.3, Lemma~14.2 and Corollary~14.3]{Gand}, taking
$n+1$ separators. Here both combinations consist of ordinary
exact partitions and each annihilates every disk partner through
the prescribed order. The combinations may depend on $n$ and $L$.

In the $r=0$ summand $H^{(0)}$ of $H$ put
\[
 D_0=\overline{\operatorname{span}}\{i(Z): Z\text{ a disk test}\},
 \qquad
 A_0=\bigcap_{Z\text{ a disk test}}\ker f(Z),
\]
where both families now include all positive offsets and all
twists. We distinguish the map
\[
 U(t):A_0\longrightarrow H^{(0)}/D_0,\qquad
 U(t)v=S(t)v+D_0
\]
from the action $S_K(t)$ induced by $S(t)$ on the Hilbert quotient
\begin{equation}\label{tori:quotient}
 K=A_0/(A_0\cap D_0).
\end{equation}
Here and in the next section $K$ with no arguments denotes this
quotient. Invariance follows from the row and column shift
identities.

\begin{corollary}\label{tori:rank}
For every $n\ge2$ there are a rotation-invariant
$v_n\in A_0\cap\Pi_{(a(n),0)}H$ and a continuous functional $h_n$
on $H^{(0)}$ vanishing on $D_0$ such that
\begin{equation}\label{tori:diagonal}
 h_n S(t)v_p=\id_{\{n=p\}}c_n e^{-a(n)t},\qquad
 c_n>0,\qquad t\ge0 .
\end{equation}
In particular $U(t)$ has infinite rank even after any fixed positive
shift. For each $N\ge1$ its $N$th singular value satisfies
\[
 s_N(U(t))\ge C_N e^{-a(N+1)t}\qquad(t>0)
\]
with $C_N>0$. On $K$ the operator $S_K(t)$ is trace class for
$t>0$ and has each $e^{-a(n)t}$ as an eigenvalue. In particular
\[
 \|S_K(t)\|_{\rm op}\ge e^{-85t/4},\qquad
 \|S_K(t)\|_1\ge\sum_{n\ge2}e^{-a(n)t}.
\]
\end{corollary}

We prove the theorem by first using positive weights on the two
tori. They let us estimate a nonnegative scalar from above and
below. The passage back to ordinary marks must preserve the
pairing of the two limiting tests as well as their values on disks.

\subsection{Seeds, chords and the two charts}

For $n=2$ put four seeds at each end. In order around a short arc
the required pairs are $A,B,A,B$. Close each of the two open paths
joining partners by a straight chord in a local chart. If neither
path hits the foreign chord, the resulting cycles have odd
intersection. Thus, if we can also exclude the local handle, both
paths must go through the neck. This accounts for four open arms
from each end, hence eight in total and sixteen alternating arms.
The corresponding rate is $a(2)=85/4$.

Keep this arrangement on the left. On the right take the word
\begin{equation}\label{tori:word}
 A,\ B_1,\ldots,B_{n-1},\ A,\ B_{n-1},\ldots,B_1 .
\end{equation}
Equal letters at the same end form one private block. Even the
two blocks called $A$ at opposite ends must be distinct. In each
collar use coordinates $(s,u)$ given by argument and log modulus
of the sewing coordinate, with $u>0$ pointing into the torus.
Place the seeds in order on $u=u_0+s^2$, $u_0>0$, in a small
rectangle and join partners by straight chords $I_i$. The $A$
chord crosses each $B_i$ chord once and the $B_i$ chords are nested.
Every seed has a route at constant $s$ down to the seam missing
every foreign chord. Indeed each chord whose horizontal interval
contains that seed lies strictly above it by strict convexity.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \begin{scope}[shift={(0,.24)}]
  \draw[ink] (-2.84,0)--(2.84,0);
  \draw[ink!50,thin] plot[domain=-2.63:2.63,samples=41]
       (\x,{1+.19*\x*\x});
  \draw[clay,line width=1.15pt] (-2.5,2.1875)--(.5,1.0475);
  \draw[sea,line width=1.15pt] (-1.5,1.4275)--(2.5,2.1875)
        (-.5,1.0475)--(1.5,1.4275);
  \foreach \p/\h/\markname in
   {-2.5/2.1875/A,-1.5/1.4275/B_1,-.5/1.0475/B_2,
      .5/1.0475/A,1.5/1.4275/B_2,2.5/2.1875/B_1}{
    \draw[ink,densely dashed,->] (\p,\h)--(\p,.06);
    \fill[ink] (\p,\h) circle (1.65pt);
    \node[below] at (\p,0) {$\markname$};
   }
 \end{scope}
 \begin{scope}[shift={(6,1.45)}]
  \draw[ink] (-2.15,-1.45) rectangle (2.15,1.45);
  \draw[clay,line width=1.15pt] (-2.15,0)--(2.15,0);
  \draw[sea,line width=1.15pt] (-.41,-1.45)--(-.41,1.45)
      (.41,-1.45)--(.41,1.45);
  \draw[draw=ink,fill=ink!4] (0,0) circle (1.02);
  \foreach \p in {-1,1}{
    \node at ({.76*\p},0) {$A$};
    \node at (-.31,{.57*\p}) {$B_1$};
    \node at (.31,{.57*\p}) {$B_2$};
  }
 \end{scope}
\end{tikzpicture}
\caption{The right seeds for $n=3$ and the routes they need in the
left handle. On the left of the picture the dashed segments lead
to the seam. On the right identify opposite sides of the rectangle.
Removing the central disk leaves three disjoint arcs with the
prescribed order of mouths.}\label{tori:picture}
\end{figure}

Choose a full annular strip $b<u<b'$ beyond the rectangle in the
same collar. The forbidden region $F_i$ for pair $i$ consists of
this strip and the open $4\ve$-neighborhoods of all foreign chords
at its end. Choose $\ve>0$ small enough that the routes of pair
$i$ have positive clearance from $\overline F_i$. All forbidden
regions have closure away from the unit disk. They may overlap.
The choices can shrink with $n$.

We specify the tori so that the neck and both seed patches can
be read on a single regular grid at each fixed $q$. On a first
torus start with a disk coordinate $z_0$. Approximate $1/z_0$
on a slightly enlarged annulus around its unit circle by a
development $w$ as in \cite[Lemma~2.1 and Proposition~A.7]{Surface}.
In that construction one maps into a face of the tetrahedron by
a similarity before Runge approximation and undoes the similarity
in the flat development. Fix one sufficiently close approximation.
It is univalent there, its image covers an annulus about $|w|=1$,
and the side of larger $|w|$ faces the old puncture. Replace
the disk on that side by a disk in the coordinate $z=1/w$, using
this transition across a collar. This fixes the left torus and
its chart. The part retained from the lift has only finitely many
exceptional points. Make all the above choices within the regular
collar.

On the right fix a flat torus with a large coordinate disk in $y$.
Use $w=y/q$ there. The neck is $1\le |w|\le |q|^{-1}$.
For the grid of mesh $\delta$ on the left round the two right
periods in $w$ to lattice vectors of that grid. Match in the
overlaps by lattice polygons winding once, with one variable per
site. At fixed $q$ the change of periods tends to zero. In the
$y$ coordinate a smooth identification to the original torus
can be chosen equal to the identity on a smaller disk, by cutting
off the small linear correction there. The mesh hypotheses and
convergence follow from \cite[Lemma~2.1, Theorem~A.1 and
Propositions~A.7--A.8]{Surface}. This grid will be used to estimate
individual entries. For a finite matrix we will use the common
collar construction below.

\subsection{Two penalties and a common finite-dimensional space}

On the exact partition event $E$ let $C_i$ be the entire open
cluster of pair $i$. Use the local coordinate $\zeta=z$ or $y$
for the seed frames and for area. The mass at one end is
\begin{equation}\label{tori:mass}
 M=\sum_i\int_{F_i}
 \id_{\{[w(\zeta)]_\delta\in C_i\}}
 \frac{|w'(\zeta)|^x}{\pi_\delta(1)}\,\dd^2\zeta .
\end{equation}
Here $[\,\cdot\,]_\delta$ denotes the nearest site,
$\pi_\delta(1)$ is the one-site open arm probability to radius
one and $x=5/48$. In a chart approximation we use its actual
development in this formula. Write $M'$ for the right mass.
Each integral samples only the cluster's own end.

Let $G_{\lambda,\kappa}(T,\theta)$ be the normalized expectation
of $\id_E e^{-\lambda M-\kappa M'}$ in the limit, with mark
factors as in \cite[Theorem~A.1]{Surface}. We also allow one
ordinary partner in place of either weighted end. At fixed
$T,\theta$ and finite nonnegative penalties take the mesh limit
first and then remove any chart approximation. An infinite
penalty denotes the subsequent decreasing limit. Put
$G=G_{\infty,\infty}$.

\begin{lemma}\label{tori:finite}
These limits exist. At each finite cutoff $L$ the pairings have
a common finite expansion with a strict remainder
$O(e^{-(L+\eta)T})$, $\eta>0$, uniform in twists and penalties
for fixed $n$ and fixed ordinary partners. The two infinite
penalty tests can be represented simultaneously through $L$
by finite real combinations as in Theorem~\ref{tori:pair}.
The representation preserves their coefficients against every
ordinary partner and against each other.
\end{lemma}

\begin{proof}
We extend the construction for one disk in
\cite[\S3.1, Lemma~3.1]{Disk}. We need uniformity in both penalties
and must retain the bilinear pairing in passing to the limit.

\paragraph{Moments at finite penalties.}
Expand the exponentials. In a moment of degree $d$ at one end,
assign each new point to a pair $i$ and integrate it in $F_i$
as an additional mark of that private block. Membership in $C_i$
gives precisely this insertion on $E$. Off the diagonals,
\eqref{tori:mass} supplies the ordinary frame factors. To justify
the expansion write $s_0$ for the number of fixed seeds at that
end, either $4$ or $2n$. Let $d_i$ be the distances to the nearest
other point among all $s_0+d$ points, capped at a small constant
so that the seed caps are disjoint and all boxes have clearance
to the rim. For $x<\beta<1/5$ the normalized arm cost at this end
is bounded by
\[
 C_n^{d+1}\prod_{i=1}^{s_0+d} d_i^{-\beta}.
\]
Each point must reach a distant member of its block. Use disjoint
boxes of radii a small multiple of $d_i$ and the dyadic one-arm
ratio of \cite[Lemma~A.4]{Surface} as in
\cite[proof of Lemma~3.1]{Disk}. Below a fixed multiple of the
mesh in local coordinates, omit that arm and use the same bound
for the point normalization. This includes coincident nearest
sites. Bounded distortion on the patches costs a constant per
factor. Mesh domination here may depend on the fixed sewing.
The same majorant for the continuum endpoint costs in
\cite[Proposition~4.1]{Surface} is independent of the depth
since the mark disks are in the fixed end coordinates.

For the moving points the squared product of the inverse powers
has integral at most $C_n^{d+1}(d+s_0+1)^d$. Indeed, expand each
factor using a constant plus a sum over possible nearest neighbors.
Draw one arrow per moving point to its chosen neighbor or the
constant. Integrate points with no incoming arrows first. In
each remaining cycle one integration breaks the cycle at bounded
cost by Cauchy--Schwarz, since $4\beta<2$. For the fixed seeds
expand the squared factors using only points inside the respective
caps. A moving point can then enter at most one singular factor.
The bound for this integral is $C_n^{d+1}(d+1)^{s_0}$.
Cauchy--Schwarz, including the assignments in the constant, gives
\[
 C_n^{d+1}(d+s_0+1)^{d/2}(d+1)^{s_0/2}.
\]
This is summable against $\lambda^d/d!$ for every finite
$\lambda$. Use the product of the bounds at the two ends.
Thus the limiting moments give the Taylor series, independently
of the regular mesh realization. The ordinary strict error
estimate and finite interpolation of its truncation justify
coefficient extraction term by term. The same domination gives
continuity in the offsets at finite penalties.

\paragraph{Uniformity in the penalties.}
For this step use the shifted matrices of
\cite[Proposition~4.1]{Surface}, adjoining both kinds of weighted
tests to the ordinary ones. At
$T=dh+a+b$, $\theta=u+v$, with $d\ge1$ an integer, $h>0$ and
$a,b\ge0$, the common development is
\[
 \xi=\frac{e^{-a+\ii u}}{2z}=2e^{dh+b-\ii v}y .
\]
In each finite minor extend the prescribed annulus on a weighted
end through its seed and sampling patches. This is a single
univalent reciprocal or linear coordinate on a compact annulus
away from the chart center. Apply \cite[Lemma~2.1]{Surface} on
slightly larger sets, with this one prescription also determining
the cells and derivative factors there. At fixed $d,h$ every
initial mesh and its sampling cells depend only on the row, and
likewise for each column. The moment argument identifies precisely
the desired limits.

At each site sample independent Poisson counts of types $i$,
independently of the site colors. The mean of type $i$ is the
penalty times the integral of the density in \eqref{tori:mass}
over the cell in $F_i$. Reject if a count of type $i$ is positive
anywhere in $C_i$. The two ends use independent counts. This
implements the exponential weight conditionally on the colors.

Use the band conditioning of Gandolfi
\cite[Lemma~5.4 and Theorem~5.5]{Gand} and the record of
\cite[\S4.1]{Surface}. For a weighted row keep the private identities of its
demands. For an ordinary row keep the anonymous demand grouping
of the cited construction. Retain the set of hit types on \emph{every} surviving
physical class, even one without a seed. Take unions at mergers.
Check the hit and ordinary demand conditions before dropping a
class, since it can have no later connection. Separate pieces of
one demand retain their own bits until actually joined. At the
last step sample the whole column and check its hits on the fully
joined classes. For instance a column seed may connect through the
past to a column component bearing a hit and initially containing
no seed. This is why checking the separate column clusters would
be insufficient.

For $p$ transmitting components the extra choices are bounded by
$C_n^{p+1}$, absorbed by the Gaussian tail in
\cite[\S4.1]{Surface}. Each transition density relative to the
next band law times counting measure is still at most one.
Dropping the hit tests leaves the necessary short arms at the
seeds and ordinary marks, so the endpoint estimates are uniform
in both penalties. In particular the determinant bound in the
proof of \cite[Proposition~4.1]{Surface} holds for this enlarged
matrix. For a minor of size $s$ its bound after division by the
endpoint costs is
\[
 C_{h,n}^{s}\left(\frac{B_{h,n}}{\sqrt{s}}\right)^{(d-1)s}.
\]
All extra offsets are allowed and the normalized entries are
bounded by dropping the penalties. The order-zero product of
capped values also follows from the finite moment expansion.
The analytic argument of \cite[\S3.5]{Sphere} as applied in
\cite[Proposition~4.1]{Surface} therefore gives the common list
and strict error uniformly over finite penalties. Uniqueness
identifies these coefficients with the integrated ordinary ones.

Evaluate the finite list on finitely many large real depths and
angles making its evaluation matrix invertible. The strict
remainder and the unweighted bound give bounded coefficient
vectors. The nonnegative scalars have a unique joint decreasing
limit as both penalties increase. Any subsequential coefficient
limit expands this same scalar with the common strict error.
Uniqueness through $L$ gives convergence. The argument applies
also with a fixed ordinary partner.

\paragraph{Realizing the two limits together.}
On the real span of all ordinary diagrams in this sector take
the quotient by the common radical of the real and imaginary
parts of all coefficient forms through $L$. Exchanging the
two pieces preserves $zy=q$, including the angle, so the forms
are symmetric. Each has finite rank by the translated rank bound
of \cite[Proposition~4.1]{Surface} and finite interpolation. Thus
the quotient is finite dimensional. Choose coordinates from the
coefficient evaluations against fixed ordinary diagrams, which
separate it by construction.

For each end the moment series converges in these coordinates
at finite penalty. Its vector lies in the subspace spanned by
diagrams on that torus with its fixed chart and number of private
blocks, since this subspace is closed. The coordinates converge
at infinite penalty by the preceding argument. The limit stays
in that same subspace. At finite penalties bilinear evaluation
of the two vectors gives the two-sided coefficients by the
absolutely convergent series. Bilinear continuity now gives the
joint limiting coefficients. Represent the two limit vectors by
finite real combinations in their respective spans.
\end{proof}

\subsection{Every pair needs the opposite handle}

\begin{lemma}\label{tori:upper}
Either limiting weighted end gives zero against every ordinary
disk partner. On the two tori, uniformly in $\theta$ for large $T$,
\[
 0\le G(T,\theta)\le C_n e^{-a(n)T}.
\]
\end{lemma}

\begin{proof}
Fix the sewing first. We may discard in this estimate any
configuration where a marked cluster touches a foreign chord
at its end, allowing a mesh-sized error, or traverses its own
forbidden ring. Indeed a simple open path then crosses a band at
distances between $\ve$ and $2\ve$ from the chord, or a middle
subband of the ring. These bands have room inside the forbidden
region and away from all seeds. Cover them by finitely many
regular patches. A crossing contains a subpath of fixed positive
diameter in a compact part of one patch, by taking the diameter
threshold sufficiently small.

By \cite[Lemma~3.2]{Disk}, except on a local event of probability
tending to zero as $\tau\downarrow0$ after mesh limsup, the
component of any such path in the enlarged patch has normalized
mass at least $\tau$ in its flat development. This is a bound
on mass attached to the path. The weights in \eqref{tori:mass}
give at least $c\tau$ there by the regular change of coordinates,
also for the approximating collars against a disk partner.
The exceptional event is independent of the necessary short arms
in small boxes at all the marks. Those arms pay for the point
normalizations, so the same exceptional probability bound up to
a fixed factor holds for the normalized contribution. Off the
exception the weight is at most $e^{-c\lambda\tau}$ for a left
encounter, and similarly on the right. Send the penalties to
infinity and then $\tau$ to zero. This argument bounds an
iterated limit without identifying a continuum event of zero mass.

On the remaining configurations take any simple open paths
joining partners of $A$ and $B_i$ at one end. Close them by
their own chords with short endpoint corrections. The two
cycles intersect once modulo two. The open paths are disjoint
by exactness, each misses the foreign chord, and the chords
cross once. With a disk on the far side both cycles would be
supported in a disk, since the local ring bars access to their
own handle. This proves the first assertion.

With both tori present, suppose a partner path stays on the near
side of the opposite rim. The resulting cycle is supported in the
annulus between the local ring and that rim. Its core separates the sewn surface,
so the cycle would be null-homologous. Each pair has at least one
other pair giving odd intersection, and the contradiction applies
to \emph{every} choice of partner path. No independence of the
$n$ homology classes is required.

Start at each seed and follow a partner path up to its first
arrival at the far rim. Two such pieces from the same end cannot
be joined before that rim. Distinct pairs are globally separate,
and a join of partners would give a forbidden choice of partner
path. Trim at the last near-rim contact. Applying this argument
at both ends gives $m=2n+4$ distinct open crossing components of
the neck, since blocks from opposite ends also stay distinct.
One can move both rims a small fixed distance into the neck and
round to lattice contours. In the sector between consecutive
open crosscuts, triangular-site duality supplies a closed crossing,
as an open join would merge the two components. Thus a slightly
shorter annulus has $2m=4n+8$ alternating arms.

We recall the fixed-ratio estimate used here and below from
\cite[\S3.3]{Disk}. For any fixed even $j$, the mesh limsup and
liminf of the alternating-arm probability at ratio $R$ are
comparable to $R^{-(j^2-1)/12}$, also for box annuli with
separated fenced landings. Indeed \cite[\S4, (9), Remark~6 and
(16)]{SW} gives comparison for circles to a fixed-ratio limiting
quantity $b(R)=R^{-(j^2-1)/12+o(1)}$. Separation, extension and
quasi-multiplicativity \cite[Theorem~10 and Propositions~11
and 16]{Nolin} transfer the comparison to boxes and bounded
changes of radii. At ratios $1:R:RR'$ take the mesh limit first
to get $b(RR')\asymp b(R)b(R')$ with constants independent of
large $R,R'$. Iteration to $R^k$ and taking $k$th roots gives
the two-sided power bound.

Use the common $w$ grid for this entry. The annulus has ratio
comparable to $|q|^{-1}$ and is disjoint from short seed arm
boxes. The seed costs cancel the normalizations up to constants
by \cite[Lemma~A.4]{Surface}. In particular a fixed right seed
box has radius of order $|q|^{-1}$ in $w$, whose arm ratio gives
a factor of order $|q|^x$ after the mesh limit. This cancels
$|dw/dy|^x=|q|^{-x}$. Taking $j=2m$ proves the bound.
\end{proof}

\subsection{Routing the two sets of arms}

\begin{lemma}\label{tori:lower}
For all sufficiently large $T$,
\[
 \int_0^{2\pi}G(T,\theta)\,\frac{\dd\theta}{2\pi}
 \ge c'_n e^{-a(n)T},\qquad c'_n>0 .
\]
\end{lemma}

\begin{proof}
The winding of the arms need not have any prescribed distribution.
We arrange the two ends so that each possible cyclic shift of
the arms works on an interval of twists.

\paragraph{The two groups of windows.}
In the $w$ grid use a box annulus inside the neck from a large
fixed radius to a small fixed multiple of $|q|^{-1}$. Prescribe
$2m$ alternating arms with separated fenced landings on both
rims. By the arm estimate in the proof of Lemma~\ref{tori:upper}
the mesh liminf of their probability is at least a positive
constant times $e^{-a(n)T}$. Leave fixed-aspect collars on both sides for
continuation in cyclic order to round rims with $m$ equally spaced
open windows and intervening closed windows. The basic annulus
and grid are independent of $\theta$ at fixed $T$.

Reserve four consecutive open windows on the left for the left
seeds, ordered according to their routes to the seam. The other
$2n$ windows go to the left handle. On the right reserve $2n$
consecutive windows for the right seeds and four for the right
handle. In the spare collar at each end interpolate in cyclic
order to the seed routes and to a separate subarc away from the
seed rectangle. Carry the handle windows through that subarc
across the local ring, then spread them beyond it. They carry the
\emph{other} end's clusters, for which this ring is unrestricted.

For the left handle use a square torus with a small central disk
removed, as in Figure~\ref{tori:picture}. Take a horizontal period
line through its center and $n-1$ vertical period lines at distinct
horizontal offsets of magnitude less than half the disk radius.
Removing the disk deletes every intersection. Around its rim the
horizontal endpoints separate the two vertical lists, which are
in reverse order. This gives exactly \eqref{tori:word}. The case
of a single vertical line gives the right handle matching. Carry
the arcs to the fixed punctured tori, move the mouths in a collar
and perturb the arcs off the finite exceptional set. Thicken them
to disjoint tubes. Their widths may depend on $n$.

Read both annular lists in the $w$ orientation. Disjoint arms
match the open lists by a cyclic shift. For shift zero place the
right handle group opposite the left seed group, so the other
groups also correspond. The orientation within each group is
fixed by the coordinate changes. Use the reflected square model
if needed so that the matching agrees in that order. A shift by
$k$ windows is offset by changing the twist by $-2\pi k/m$
in the right-coordinate comparison $y=qw$. This restores the
same within-group matching. The spare collars allow a whole
interval about each such twist of length bounded below for fixed
$n$. For instance, when $n=2$ one may put the left seeds in
windows $0$ through $3$ and the left handle in $4$ through $7$.
At shift zero the right handle uses $0$ through $3$ and its seeds
use $4$ through $7$. In each group opposite positions are paired.

\paragraph{Gluing without selecting a successful family.}
Along each seed route prescribe an open connection meeting an
open circuit about the seed and a short seed arm crossing that
circuit. Close the flanks by a closed cap behind the seed. Along
each handle tube prescribe an open connection with a closed rail
on either side. Where neighboring routes share a closed landing,
join both branches by transverse crossings and overlapping
longitudinal crossings. The routes and their buffers have positive
clearance from the forbidden sets of the pair they carry. They
use finitely many regular patches for fixed $n$.

We give the dependence argument since the successful twist
interval may depend on the shift. For each $k$ use the union over
all admissible basic path families of shift $k$ that admit the
required fences. Condition on the basic annulus up to and including
its rims. Each such union is increasing in the favorable variables
of the fresh buffers, open for an open corridor and closed for a
closed one. Buffers of opposite colors are disjoint. Use the
extension in \cite[\S3.4]{Disk} with the fences of
\cite[Definitions~6--8, Theorem~10, Proposition~11 and
Lemma~12]{Nolin}. In rim units choose windows of length $\eta$
separated by much more than $\sqrt\eta$. At each window a fresh
longitudinal crossing starts one lattice step beyond the rim,
inside the common span of the possible transverse fences, and
runs beyond their far edge. Appending one edge back to the rim
forces it to meet the fence. A meeting at the appended vertex
already gives adjacency in the required color. Thus the new test
prescribes no old rim variable.

Continue by overlapping rectangles and transverse joins. Harris
association conditionally on the basic annulus bounds the joint
probability below by the fenced probability times the cost of
these fresh tests. By RSW and association this cost is at least
a fixed constant times the product of the short seed arm
probabilities, uniformly on the chosen interval. The union over
the $m$ shifts covers the separated event. At each fixed $T$
pass to a mesh subsequence on which a single shift retains at
least $1/m$ of the separated lower bound in liminf. The same
basic grid works for its whole twist interval. We may round the
right periods separately at each $\theta$.

\paragraph{Exactness on the mesh.}
As in \cite[\S3.4]{Disk} extend the paths to new rims in the
separate corridors before caps and branching, keeping spare length
past those rims. Take simple crosscuts from last inner contact to
first outer hit. They stay disjoint even if the short links
detour. Indeed an intersection of same-color crosscuts would
supply a simple arc between their inner terminals cutting off
one of the two inner boundary intervals. Each interval contains
an opposite-color terminal needing to reach the outer rim.

Every pair has nonadjacent open windows, since each of its
chords crosses another. Thus the two arms of a pair have four
distinct flanking closed crosscuts. The two strips between their
respective flanks are disjoint rectangles even with winding.
Cap the strips at the seeds and join them at the far side by the
assigned handle tube. This gives a disk containing the pair and
missing all other seeds and its own forbidden region.

Fix one of the two seed sites $p$ and any other pair's seed or
any site $r$ whose cell meets the forbidden region for this pair.
The margins allow this cell rounding. The closed-site walk
following the four crosscuts and the caps and rails is homologous
modulo two to the disk boundary in the complement of $p,r$.
Indeed keep the crosscuts unchanged and deform the remaining
pieces within their contractible corridors off $p,r$. This works
separately for each pair even at shared branches. Every path
from $p$ to $r$ must meet the walk, precluding an open connection.
Together with the prescribed open joins this proves exactness
and $M=M'=0$ on the mesh.

The lower bound therefore applies at every finite penalty.
The seed arm costs cancel up to fixed factors as before.
At each angle in the selected interval the intrinsic limit is
independent of the subsequence. Take the decreasing penalty
limit there and use nonnegativity on the remaining angles.
The uniform positive length of the interval gives the assertion.
\end{proof}

\subsection{The detected coefficient and the quotient}

\begin{proof}[Proof of Theorem~\ref{tori:pair}]
Apply the expansion of Lemma~\ref{tori:finite} through $L$ to
$G$. By Lemma~\ref{tori:upper} its coefficients vanish below
real order $a(n)$ and in every positive degree at that real
order. Indeed take an angular Fourier coefficient and divide by
the real exponential of its least order and by the largest
power of $T$ at that order. A forbidden term would yield a
nonzero trigonometric polynomial in $T$ tending to zero, which
its mean square rules out.

By Lemma~\ref{tori:lower} the angular average times $e^{a(n)T}$
is bounded below by a positive constant. It is a finite
trigonometric polynomial in $T$ plus $o(1)$. Its mean in $T$
selects exactly the coefficient at $(a(n),0,0)$, which is
therefore strictly positive. Against any disk partner the
limiting scalar on either side vanishes by
Lemma~\ref{tori:upper}. The simultaneous representation in
Lemma~\ref{tori:finite} preserves all these coefficients.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{tori:rank}]
For each $n$ take the combinations at $L=a(n)$, writing them
as $X_n,Y_n$. In the realization of Section~\ref{sec:joint}
put
\[
 P_n=\Pi_{(a(n),0)},\qquad
 v_n=P_n i(X_n),\qquad h_n=f(Y_n)P_n .
\]
Write $N_n$ for the radial nilpotent on this block. The spectral
comparison, also \cite[Theorem~2.1 and \S2.3]{Disk} for one rim,
gives
\[
 C_{a(n),0,j}(X,Y)
   =\frac{(-1)^j}{j!}f(Y) N_n^j P_n i(X).
\]
The offsets $\log 2$ on both sides already account for the
factor $1/4$ in $q$. For every disk column $Z$ all
$f(Z)N_n^j v_n$ vanish. Translating its offset by $s\ge0$ amounts
on this block to composing with $e^{-a(n)s}e^{-sN_n}$, and a twist
acts trivially. The same formula applies to smaller positive
offsets by inverting the finite matrix that translates them up
to $\log 2$. Thus $v_n\in A_0$. Using disk rows in the same
argument shows that $h_n$ annihilates $D_0$.

The projections commute with propagation and
$P_nP_p=\id_{\{n=p\}}P_n$. The positive powers on the pair
$(X_n,Y_n)$ vanish by the theorem, giving \eqref{tori:diagonal}
with $c_n=C_{a(n),0,0}(X_n,Y_n)$. In particular
\[
 \|U(t)\|\ge
 \frac{c_n e^{-a(n)t}}{\|h_n\|\|v_n\|}.
\]
This conclusion uses only finite blocks. The individual $v_n$
may be generalized eigenvectors.

For the singular values compose $U(t)$ on the right with the
map from $\C^N$ sending the standard basis to
$v_2,\ldots,v_{N+1}$ and on the left with the map to $\C^N$
whose coordinates are the induced $h_2,\ldots,h_{N+1}$.
The product is diagonal. Its smallest singular value is at
least $(\min_{2\le n\le N+1}c_n)e^{-a(N+1)t}$. Dividing by the
two fixed map norms proves the assertion.

On the quotient \eqref{tori:quotient} use the orthogonal lift
into $A_0$ and the quotient projection after propagation. This
preserves trace class at $t>0$. The orbit span of $v_n$ lies
in $A_0$ and its finite block, and has nonzero image in $K$
since $h_n(v_n)>0$. On that image $S_K(t)$ is $e^{-a(n)t}$
times a unipotent matrix. This gives the indicated eigenvalue
in $K$, in particular the operator norm bound from $n=2$.
For any finite list take the invariant span of corresponding
eigenvectors. The trace of the compression is the sum of the
listed eigenvalues and is bounded by $\|S_K(t)\|_1$. Increase
the list to obtain the trace-norm bound.
\end{proof}

Taking $n$ up to a fixed multiple of $t^{-1/2}$ already gives
$\|S_K(t)\|_1\gtrsim t^{-1/2}$ as $t\downarrow0$, independently
of the norms of the witnesses. In particular, at $n=4$ we have
a nonzero class from the block $(575/12,0)$. In
Section~\ref{sec:growth} we use the conformal action to obtain
a stronger bound from this class.
\section{Growth of the states invisible to disks}\label{sec:growth}

The spin-zero state of order $575/12$ from Section~\ref{sec:tori}
forces the trace norm of propagation outside the disk data to grow
at least exponentially in $1/t$. Its two conformal weights are both
$-1/24$ modulo integers. The modes preserve these residues, which
allow us to test linear independence of descendants modulo three.

\subsection{Two quotients of the disk kernel}

Take one rim and no shared names. Work throughout in the corresponding
summand of $H$ for the intrinsic critical triangular-site densities.
A disk test means a genus-zero cap with any allowed private demands,
positive offset and twist. Recall the closed spaces of
Section~\ref{sec:tori},
\[
 D_0=\overline{\operatorname{span}}\{i(X)\mid X\text{ a disk test}\},
 \qquad
 A_0=\bigcap_{Y\text{ a disk test}}\ker f(Y).
\]
Disk columns give zero on $A_0$. Some of these undetected states
might themselves be limits of disk rows. To count the states that
also escape generation by disk rows, we work with the Hilbert quotient
\begin{equation}\label{growth:K}
 K=A_0/(A_0\cap D_0).
\end{equation}
Here $K$ denotes the quotient throughout this section. Its norm measures
distance to $A_0\cap D_0$ within $A_0$. The map from $A_0$ to $H/D_0$
uses distance to the whole of $D_0$. This distinction matters when
estimating trace norms. Write $S_K(t)$ and $R_K(\theta)$ for the
induced length and twist operators.

We also need a quotient on which every mode acts. Write $E_\alpha$
for the finite block $\Pi_\alpha H$ in our summand, with
$\alpha=(\rho,\ell)$. Put
\[
 O_\alpha=\operatorname{span}\{\Pi_\alpha i(X)\mid X\text{ a disk test}\},
 \qquad
 A_\alpha=O_\alpha^{\perp_{B_\alpha}}\subset E_\alpha .
\]
The orthogonality here uses the perfect symmetric bilinear form of
Section~\ref{sec:modes}. Put $O=\bigoplus_\alpha O_\alpha$ and
$A=\bigoplus_\alpha A_\alpha$, taking algebraic sums. Define
\begin{equation}\label{growth:W}
 W=A/(A\cap O)=\bigoplus_\alpha W_\alpha,\qquad
 W_\alpha=A_\alpha/(A_\alpha\cap O_\alpha).
\end{equation}
We divide out exactly the radical of the form restricted to
$A_\alpha$. Indeed $A_\alpha^{\perp_{B_\alpha}}=O_\alpha$ by
finite-dimensional duality. In particular the induced pairing on
each $W_\alpha$ is perfect.

\begin{theorem}[Growth in the disk kernel]\label{growth:thm}
The two commuting Virasoro actions of central charge zero descend to
$W$. In each action the modes of opposite index are transposes of
one another for the induced pairing. The natural map $W\to K$ is
injective and intertwines length and twist. Its image is
dense in the realization with trace-norm reconstruction of
\cite[Theorem~1.2]{Sewing} or Section~\ref{sec:shifts}.

There is a nonzero $v\in W$ with weights $h,h'\in -\tfrac1{24}+\Z$
such that
\[
 L_0v=hv,\qquad \bL_0v=h'v,\qquad
 L_nv=\bL_nv=0\quad(n>0).
\]
For every $t>0$ the induced operator on $K$ is trace class and satisfies
\begin{equation}\label{growth:product}
 \|S_K(t)\|_1\ge
 \ep^{-t(h+h')}
 \prod_{\substack{j\ge1\\3\nmid j}}
 (1+\ep^{-tj}+\ep^{-2tj})^2 .
\end{equation}
Consequently
\begin{equation}\label{growth:rate}
 \liminf_{t\downarrow0}t\log\|S_K(t)\|_1\ \ge\ \frac{4\pi^2}{27}.
\end{equation}
\end{theorem}

Only the density assertion uses trace-norm reconstruction. The main
issue in counting descendants is that the quotient may impose
relations among them. We will use positive modes to test independence
inside the quotient.

\subsection{Invariance and comparison with the Hilbert quotient}

We suppress the rim index on the modes. For each disk cap $X$ the
variations defining $L_n$ and $\bL_n$ in Section~\ref{sec:modes}
retain genus zero. All the varied projections belong to the same
finite-dimensional disk span in the target grade. Their
derivatives belong to that span as well. Since the projections
generate $O$, every mode preserves $O$. By transposition,
\[
 B(L_n w,o)=B(w,L_{-n}o)=0
 \qquad (w\in A,\ o\in O),
\]
and the same holds for the barred modes. Thus $A$ and $A\cap O$
are invariant. Both actions and the transpose identities pass to
\eqref{growth:W}.

To compare \eqref{growth:W} with \eqref{growth:K}, we first show that
the finite spectral projections preserve both closed spaces $D_0$
and $A_0$. The shift identities for $i(X)$ and $f(Y)$ give invariance
of these spaces under $S(t)$ and $R(\theta)$. Hence $S_K(t)$ and
$R_K(\theta)$ are well defined. Orthogonal lifting to
$A_0\ominus(A_0\cap D_0)$, application of $S(t)$ and projection to
the quotient give $S_K(t)$. This proves the trace-class assertion
by the ideal property for $t>0$.

Let $M$ denote either closed space. Fix $s>0$ and write $T=S(s)$.
For $w\in M$, the resolvent series at infinity shows that
$(zI-T)^{-1}w$ belongs to $M$ for $|z|>\|T\|$. The spectrum of $T$
is compact and countable by compactness of $T$, so its complement
is connected. Indeed, any two points of the complement can be joined
by two segments through a third point chosen off the countably many
lines from either endpoint through a spectral point. Taking the
resolvent vector modulo $M$ now gives a holomorphic function vanishing
near infinity, hence zero throughout the resolvent set. Integration
around an isolated nonzero spectral point proves invariance of $M$
under the corresponding Riesz projection.

The circle projections preserve $M$ by integration of
$\ep^{-\ii\ell\theta}R(\theta)$ against normalized angular measure.
By Section~\ref{sec:joint}, for each finite block there is a cap
pairing that detects it. Thus every order is real by
\cite[Theorem~1.1]{Sewing}. The Riesz projection of $T$ at
$\ep^{-s\rho}$ selects just the order $\rho$, including its
generalized eigenvectors. Its product with the circle projection
of spin $\ell$ is $\Pi_\alpha$. We obtain
\begin{equation}\label{growth:intersections}
 \Pi_\alpha D_0=D_0\cap E_\alpha=O_\alpha,\qquad
 \Pi_\alpha A_0=A_0\cap E_\alpha=A_\alpha .
\end{equation}
The identification with $O_\alpha$ follows from continuity of the
projection and closedness of the finite-dimensional projected span.
For $A_\alpha$, the required identity for $w\in E_\alpha$ is
\[
 f(Y)w=B_\alpha(w,\Pi_\alpha i(Y)).
\]
This identity also explains why the bilinear pairing on finite blocks
suffices throughout.

It follows that $A\subset A_0$ and $O\subset D_0$. If a finite sum
$w=\sum_\alpha w_\alpha\in A$ belongs to $D_0$, then each
$w_\alpha=\Pi_\alpha w$ belongs to $O_\alpha$ by
\eqref{growth:intersections}. Thus the map taking $w$ to its class
in $K$ has kernel exactly $A\cap O$. The resulting injection
$W\to K$ intertwines propagation, since the joint projections commute
with both shifts and \eqref{growth:intersections} holds grade by grade.

For density, use the realization in \cite[Theorem~1.2]{Sewing} or the
one-rim case of Section~\ref{sec:shifts}. On $E_\alpha$ write
$H_1=\rho I+N_\alpha$. The space $A_\alpha$ is invariant under
$N_\alpha$ by differentiating $\ep^{\rho t}S(t)|_{E_\alpha}$ at zero.
Consequently for each $w\in A_0$ and fixed $t>0$ the finite sums
\[
 \sum_\alpha \ep^{-tH_1}m_n(H_1)\Pi_\alpha w
\]
belong to $A$. Here each function of $H_1$ is evaluated on the
indicated block by its Taylor polynomial in $N_\alpha$. Trace-norm
convergence of the operators gives convergence of these vectors to
$S(t)w$. First let $n$ tend to infinity and then use strong continuity
as $t$ decreases to zero. We get $w\in\overline{A}$, which proves
density on passing to $K$. The modes act on the graded space.
Boundedness in the Hilbert norm is unnecessary.

\subsection{Choosing a highest weight}

In the family of Section~\ref{sec:tori}, take two private blocks on
the first torus and $n=4$ on the second. The corresponding order is
\[
 a(4)=\frac{(4\cdot4+8)^2-1}{12}=\frac{575}{12}.
\]
At $\alpha_*=(a(4),0)$ that construction gives a projected row
$w_*\in A_0\cap E_{\alpha_*}$ and a continuous functional vanishing
on $D_0$ with strictly positive value on $w_*$. By
\eqref{growth:intersections}, $W_{\alpha_*}\ne0$.

The two zero modes on a grade have eigenvalues
\[
 h_\alpha=\frac{\rho+\ell}{2},\qquad
 h'_\alpha=\frac{\rho-\ell}{2}.
\]
Both weights of $\alpha_*$ equal $575/24=24-1/24$. An unbarred
mode of index $n$ subtracts $n$ from the first weight, and a barred
mode subtracts $n$ from the second. Each leaves the other weight
unchanged. Among the nonzero $W_\alpha$ for which both weights are
in $-1/24+\Z$, choose one of smallest order $\rho$. There is such a
grade since the orders are nonnegative and locally finite. Every
positive mode maps this grade to zero in $W$ by minimality.

Set $h=h_\alpha$ and $h'=h'_\alpha$ there. The two zero modes are
$hI+N_\alpha/2$ and $h'I+N_\alpha/2$ with the same induced nilpotent
on $W_\alpha$. Choose a nonzero $v$ in its kernel. This gives the
highest-weight vector in Theorem~\ref{growth:thm}. The minimization
takes place after removing $A\cap O$. A positive mode applied to a
representative of $v$ in $A$ may give a nonzero element of that
intersection.

\subsection{Descendants that survive all relations}

Let $\mathcal P_d$ consist of the partitions of $d$ into positive
integers $j$ with $3\nmid j$, each used at most twice. Include the
empty partition at $d=0$. For a partition
$\lambda=(j_1,\ldots,j_b)$ in nonincreasing order put
\[
 F_\lambda=L_{-j_1}\cdots L_{-j_b},\qquad
 P_\lambda=L_{j_b}\cdots L_{j_1}.
\]
The empty word acts as the identity. A bar on a word replaces all its
letters by the barred modes.

\begin{lemma}\label{growth:tests}
For every $d,d'\ge0$ the vectors
\[
 F_\lambda\overline F_\mu v,\qquad
 \lambda\in\mathcal P_d,\quad \mu\in\mathcal P_{d'},
\]
are linearly independent in $W$. They have joint eigenvalues
$(h+d,h'+d')$ for the two zero modes.
\end{lemma}

\begin{proof}
First work in one chirality. Write $u=2h$. For partitions
$\eta,\lambda\in\mathcal P_d$ of lengths $a,b$ respectively, we
claim that
\begin{equation}\label{growth:scalar}
 P_\eta F_\lambda v=M_{\eta\lambda}(u)v,\qquad
 M_{\eta\lambda}\in\Z[u],\qquad
 \deg M_{\eta\lambda}\le\min(a,b).
\end{equation}
Indeed commute positive letters to the right by
\[
 L_iL_{-j}=L_{-j}L_i+(i+j)L_{i-j}\qquad (i,j>0).
\]
An interchange reduces the number of pairs with a positive letter
to the left of a negative letter. A commutator shortens the word.
When $i\ne j$ it reduces at least one of the two sign counts and
increases neither. For $i=j$ it gives $2iL_0$. If the suffix to the
right of $L_0$ has indices summing to $-s$, then $L_0$ on that suffix
applied to $v$ acts by $h+s$, by $[L_0,L_n]=-nL_n$. Thus the matching
commutator contributes $i(u+2s)$, consuming one letter of each sign.
The total sum of indices stays zero. Once all positive letters have
moved to the right, any remaining positive letter kills $v$, and a
word consisting solely of negative letters cannot have sum zero.
Only scalar terms survive, proving \eqref{growth:scalar}.

For $a=b$, a term of degree $a$ requires $a$ matching commutators
and the leading term from each. In particular no unequal pair can
have contributed a commutator. The lists of parts must therefore
coincide. If $m_j$ denotes the multiplicity of $j$ in $\lambda$,
then
\begin{equation}\label{growth:leading}
 [u^a]M_{\eta\lambda}(u)=
 \begin{cases}
 \displaystyle\prod_j j^{m_j}m_j! & \eta=\lambda,\\
 0 & \eta\ne\lambda
 \end{cases}
 \qquad(a=b).
\end{equation}
To see the factorials, move the rightmost positive letter past the
negative letters until choosing one equal part for its commutator.
Every such choice contributes the same leading factor $j$ and
removes that part. Continuing gives all bijections of equal parts
once each. For example, at level six the length-two partitions
$(5,1)$ and $(4,2)$ have leading diagonal entries $5$ and $8$.
Their mixed tests have degree at most one.

We now specialize $u$. For $h=k-1/24$ with $k\in\Z$,
\[
 u=\frac{24k-1}{12},\qquad u^{-1}=\frac{12}{24k-1}.
\]
The reciprocal lies in $3\Z_{(3)}$, where $\Z_{(3)}$ consists of the
rationals whose reduced denominators are prime to three. Divide each
row of length $a$ by $u^a$. By \eqref{growth:scalar} each entry in
the new row is a polynomial in $u^{-1}$ with integer coefficients.
Modulo three it reduces to the coefficient of $u^a$ before division.
All columns of length $b<a$ thus give zero. In the columns of length
$a$, \eqref{growth:leading} gives a diagonal matrix with every
diagonal entry a unit modulo three, since $3\nmid j$ and $m_j\le2$.
Ordering rows and columns alike by increasing length gives an upper
triangular reduction with nonzero determinant. The scaled matrix is
therefore invertible over the rationals, and so is the original
matrix at $2h$.

The same computation at $2h'$ applies to the barred words. By
commutation of the two actions, the simultaneous tests
$P_\eta\overline P_\nu$ give the tensor product of the two invertible
matrices, times $v$. Any linear relation in the quotient would give
zero under all these tests. Since $v\ne0$ in the quotient, every
coefficient of the relation vanishes. The zero-mode brackets give
the stated joint eigenvalues.
\end{proof}

\subsection{From the level counts to the trace norm}

Different pairs of levels in Lemma~\ref{growth:tests} have different
joint weights, so their families are independent together. Under
the injection into $K$ these vectors are eigenvectors of $S_K(t)$
with eigenvalues
\[
 \ep^{-t(h+h'+d+d')},
\]
because $L_0+\bL_0$ is the radial generator in the convention
$S(t)=\ep^{-tH_1}$ on each block. Take the span $V$ of any finite
list of these vectors and let $Q_V$ denote orthogonal projection
onto $V$ in $K$. Invariance of $V$ and positivity of the listed
eigenvalues give
\[
 \sum_{\text{list}}\ep^{-t(h+h'+d+d')}
 =\operatorname{Tr}(Q_V S_K(t) Q_V)
 \le \|Q_V S_K(t) Q_V\|_1
 \le \|S_K(t)\|_1 .
\]
The eigenvectors need no orthogonality or uniform norm estimates.
Increase the lists to include every pair of levels. For $0<q<1$,
summing over the three possible multiplicities of each allowed part
gives
\[
 \sum_{d\ge0}|\mathcal P_d|q^d
 =\prod_{\substack{j\ge1\\3\nmid j}}(1+q^j+q^{2j}).
\]
The product converges since $\sum_j q^j<\infty$. Taking $q=\ep^{-t}$
and multiplying the two level sums proves \eqref{growth:product}.

Finally let $g(x)=\log(1+\ep^{-x}+\ep^{-2x})$. This is continuous
at zero and decays exponentially at infinity. For $x>0$ its expansion
is
\[
 g(x)=\log(1-\ep^{-3x})-\log(1-\ep^{-x})
     =\sum_{m\ge1}\frac{\ep^{-mx}-\ep^{-3mx}}{m}.
\]
The summands are nonnegative, so integration gives
\[
 \int_0^\infty g(x)\,\dd x
 =\left(1-\tfrac13\right)\sum_{m\ge1}\frac1{m^2}
 =\frac{\pi^2}{9}.
\]
Subtracting the multiples of three in the Riemann sum yields
\[
 \lim_{t\downarrow0} t\sum_{\substack{j\ge1\\3\nmid j}}g(tj)
 =\lim_{t\downarrow0}\left(t\sum_{j\ge1}g(tj)
       -\tfrac13(3t)\sum_{j\ge1}g(3tj)\right)
 =\frac{2\pi^2}{27}.
\]
The prefactor in \eqref{growth:product} contributes
$-t^2(h+h')$ to the scaled logarithm. The two chiralities double
the last limit, giving \eqref{growth:rate} and completing the proof
of Theorem~\ref{growth:thm}. The quantity estimated here measures
propagation on the Hilbert quotient. Computing a percolation density
on a closed surface requires the corresponding connectivity test.
\section{Closing two rims of a state}\label{sec:closure}

Two rims of a surface may be sewn together while the others remain
available for testing. The resulting operation can change the genus.
To make it continuous we need control against tests of arbitrary
complexity, even tests with their own internal sewings. We construct a
norm with this property and show that it gives the same finite joint
blocks as Section~\ref{sec:joint}.

Use the diagrams there, now also allowing $k=0$. We keep the exact
partition convention, with $r$ ordered shared names, each present at
least once, and private blocks of size at least two. A block can meet
several components. All $k$ free rims have positive offsets $a_i$ and
angles $u_i$. Denote by $S_i(t,\theta)$ the addition of $t\ge0$ and
$\theta$ at rim $i$. For $i\ne j$ the partial closure $C_{ij}(t,\theta)$
sews by
\begin{equation}\label{closure:sew}
 z_i z_j=\exp\big(-a_i-a_j-t+\ii(u_i+u_j+\theta)\big).
\end{equation}
Even at $t=0$ the physical length is positive.

For a disjoint union $\boxtimes$ choose a partial matching of the
two lists of shared names, with each name used at most once. Each
matched pair becomes one block, either private or still shared.
Unmatched names remain shared. Keep all other blocks distinct and
order the resulting rims and shared names. For example, if one
cluster must meet three pieces, its name stays shared after the first
two are joined and can become private on adding the third.

\begin{theorem}[Continuous partial closure]\label{closure:theorem}
For the intrinsic critical triangular site densities there are complex
Banach spaces $B(k,r)$ spanned densely by the diagrams modulo the
radical of $K$. The symmetric bilinear pairing $K$ is nondegenerate
and has norm at most one. We have $B(0,0)=\C$ and $B(0,r)=0$ for $r>0$.
The disjoint unions above satisfy
$\|X\boxtimes Y\|\le\|X\|\|Y\|$, and
\[
 C_{ij}(t,\theta)\colon B(k,r)\longrightarrow B(k-2,r)
\]
are contractions. Disjoint sewings commute up to relabelling. These
operations give the physical amplitudes on every finite sewing graph.

The $S_i(t,\theta)$ are strongly continuous contractions. For $d>0$
and $t\ge d$ they and the partial closures admit the smooth windows
$m_n$ of \cite[\S7]{Disk} in operator norm, with errors at most
$C_d\exp(-c_d n/\log n)$ uniformly in twist. The windows act on the
full polynomial in length as in \eqref{closure:jet} below.

For $k\ge1$ the joint blocks are finite dimensional, span densely
and agree canonically with those of $H$ in Section~\ref{sec:joint},
including the nilpotents and coefficient pairings. The joint projections
separate points. The simultaneous shifts $\prod_i S_i(t_i,\theta_i)$
are nuclear when every $t_i>0$. Products of the windows converge to
them in nuclear norm as $\min_i n_i\to\infty$, uniformly for all
$t_i\ge d>0$ and all twists. These assertions about shifts and blocks
also hold on the $\ell^1$ sum of the $B(k,r)$ over $r$.
\end{theorem}

We first prove an estimate that allows us to include a window error
on each of several internal edges of a diagram at a prescribed cost.
It then takes an argument with long unfiltered shifts to show that
ordinary diagrams are dense for the resulting norm.

\subsection{A bound uniform in the number of edges}

Let $F$ be a closed graph density as in \cite[Theorem~1.1]{Sewing}.
This includes loops, parallel edges and disconnected graphs. In a
variable of length $\tau>0$ and twist $\theta$ denote by $P_n$ the
finite window whose action on a term is
\begin{equation}\label{closure:jet}
 e^{-\lambda\tau+\ii m\theta}\tau^p
 \ \longmapsto\
 e^{\ii m\theta}(-\partial_\lambda)^p
       [e^{-\lambda\tau}m_n(\lambda)] .
\end{equation}
Write $E_n=I-P_n$. We use $n\ge256$ and the formula for $m_n$ in
\cite[\S\S8.1, 8.3]{Sewing}, based on the random intervals of
\cite[\S\S3--4]{Products} and the contour and Taylor operations of
\cite[\S\S13.2, 13.4--13.5]{Sphere}, with the interval lengths
and contour of \cite[\S7.1]{Disk}. The multiplier equals one on
$[0,\lfloor n/\log^2 n\rfloor-2]$ and vanishes from $2n$ onwards.
All derivatives of positive order vanish on both regions.

We recall two consequences of \cite[\S\S8.2--8.4]{Sewing}.
Operations on different edges commute, and unfiltered edges may
be sewn first, absorbing them into the surface. Indeed the real
functions in the remaining variables agree, hence so do the contour
operations defining their windows. Also, inserting an unmarked sphere
with charts $\zeta,c/\zeta$, $c>1$, between two edges replaces them
on elimination by one edge. Its length is the sum of the two lengths
plus $\log c$, and its twist is the sum of the twists. A window on
either edge acts on this total length by \eqref{closure:jet}. For a
fixed added length $s$ the binomial expansion of $(\tau+s)^p$ gives
exactly the product rule for differentiating
$e^{-\lambda s}e^{-\lambda\tau}m_n(\lambda)$. This identity also
holds with windows on other edges.

For every mark $b$ choose a disk of radius $l_b$ in its frame, with
slack and disjoint from the other mark disks and sewing disks. Put
$d_j=2^{-j}$ for $j\ge0$.

\begin{lemma}\label{closure:cost}
There are positive integers $A$ and $A_j$, with $A_j$ nondecreasing
in $j$, for which the following bound holds on every such graph.
For any subset $J$ of distinct edges, with $\tau_e\ge d_{j_e}$ and
$n_e\ge256$ on $J$, we have
\begin{equation}\label{closure:product}
 \begin{gathered}
 \left|\left(\prod_{e\in J} E_{e,n_e}\right)F\right|
 \le D\prod_{e\in J} w_{j_e}(n_e),\\
 D=\prod_b (A l_b^{-5/48}),\qquad
 w_j(n)=A_j\exp\!\left(-\frac{n}{A_j\log n}\right).
 \end{gathered}
\end{equation}
All other lengths may be arbitrary positive numbers. The empty
product has value one.
\end{lemma}

\begin{proof}
We detail the dependence on the graph in the proof of
\cite[Theorem~1.1]{Sewing}. Absorb all edges outside $J$. This leaves
the required disks and mark frames intact. The initial exposure of
\cite[\S7.2]{Sewing} requires an open arm from each mark to a fixed
fraction of its mark disk radius, since each mark has to reach
another. These tests use disjoint boxes. After the normalization at
the marks, the one-arm ratio \cite[Lemma~A.4]{Surface} gives at most
$A l_b^{-5/48}$ per box in the limit, with an absolute $A$. Thus the
initial positive measure has mass bounded in the limit by $D$, with
unit mass for the empty list. This proves the assertion if $J$ is
empty.

Choose the compact and late collars of \cite[\S7.2]{Sewing} on each
remaining edge separately, using $d_{j_e}$ there. On a compact range
one uses one buffered band at each end. In the late range take $M_e$
bands of fixed radius ratio at each end and choose the onset of the
range after the bands. Write $N_e^0$ for the sum of the two switch
counts before any restarts. If $N_e^0\ge q_e>0$, one end has at least
$q_e/2$ switches. The disjoint trees of \cite[Lemma~7.2]{Sewing} then
give at least $q_e/4$ disjoint open crossings of each designated band
there. Conditional on the initial exterior, these necessary crossing
events for specified ends use disjoint fresh sites across edges.
This remains true when different ends lie on the same component.
Summing over the two choices at each positive threshold costs at most
a factor two per edge. Restarts only decrease the counts and discards
only decrease the mass. Thus for the final counts $N_e$ the joint
weighted tail is bounded, in the limiting estimates, by
\[
 D\prod_{e\in J} C_e e^{-\gamma_e q_e^2},\qquad
 \gamma_e=
 \begin{cases}
  \gamma(d_{j_e})>0 & \text{on a compact range},\\
  \beta M_e & \text{on a late range},
 \end{cases}
\]
where $\beta>0$ is independent of $M_e$. Here $C_e$ depends only on
the collar choices at $e$. Zero thresholds are allowed.

Given a history, the remaining annuli are independent. All connections
in the exterior enter through one indicator, which tests the join of
the exposed relation and the terminal partitions against the prescribed
partition. Its absolute value is at most one however many connections
it records. For $N$ switches on an edge the number of formal partitions
is at most $\Bell(N/2+2)\le C_\eta e^{\eta N^2}$ for every $\eta>0$.
By \cite[Proposition~6.1]{Sewing}, on a compact range the continued
weight of any one partition is at most $C_\eta e^{\eta N^2}$ after
narrowing the complex neighborhood. Use $2\eta<\gamma(d_{j_e})$.
On a late range the bound, with $Y=\Im\tau_e$, is
\[
 C_{M_e} e^{C_*N^2}(2+|Y|)^{N/2+1}.
\]
Crucially $C_*$ is fixed before $M_e$. Take $\beta M_e>C_*+\eta+1$.
We may now sum over the exact final counts with the preceding joint
tail. Each compact sum is bounded. Each late sum is bounded by a
constant times
\[
 \sum_{N\ge0} e^{-N^2+(N/2+1)\log(2+|Y|)}
 \le C\exp\big(C\log^2(2+|Y|)\big).
\]

In particular, fix $0<b_0<1$ and put $z_e=\tau_e-d_{j_e}$. The
continuation of \cite[Proposition~7.1]{Sewing} has the bound
\begin{equation}\label{closure:analytic}
 |F|\le D\prod_{e\in J}
 C_{j_e}\exp\big(C_{j_e}\log^2(2+|\Im z_e|)\big)
\end{equation}
on the product of the domains
\[
 \begin{aligned}
 z_e&\in\{z:\operatorname{dist}(z,[0,\infty))<\ve_j\}
       \cup\{z:\Re z>U_j+V_j|\Im z|^{b_0}\},\\
 |\Im\theta_e|&<\sigma_j,\qquad j=j_e ,
 \end{aligned}
\]
for positive constants depending only on $j$ and the fixed $b_0$.
Indeed the late domain lies in the logarithmic region of the clock
estimate for large enough $U_j,V_j$. A compact range overlapping
that domain covers the rest of the real ray. The finite-list lattice
comparisons of \cite[\S\S7.2--7.4]{Sewing} are made on each fixed
graph, with mesh tending to zero at fixed chart accuracy and fixed
positive parameters before chart errors are removed. The choices for
discarding bad histories and the required mesh accuracies can depend
on that graph. The bound just obtained holds for each assignment of
compact and late ranges. Normal limits agree on overlaps by uniqueness
from real boxes, so patching the ranges introduces no sum over
assignments.

Apply \cite[Lemma~8.1 and \S8.2]{Sewing} one coordinate at a time.
In each slice the other factors of \eqref{closure:analytic} are a
constant majorant. Acting by $E_n$ replaces the chosen factor by
$C_j\exp(-c_j n/\log n)$ for $n$ sufficiently large depending on
$j$, keeping the other domains. For completeness, for the remaining
finitely many indices at each $j$ the same operation is bounded on
the whole real ray. In the notation of \cite[\S8.1]{Sewing}, its
Taylor coefficients may be taken on $|\zeta|=1/2$. There
\[
 s_t(\zeta)=t+v+v^{-1}\log(1-\alpha\zeta),\qquad
 v=\sqrt{\log\log n},\quad \alpha=1-1/\log n,\quad t\ge0
\]
has real part at least $-1$ and imaginary part of modulus at most one.
For either contour order $q\in\{n,\lfloor n/\log^2 n\rfloor\}$ the
first contour bound in the proof of that lemma suffices on a bounded
initial interval. At large $h=\Re s_t(\zeta)$ its second bound costs
a constant times $e^{2h}(C_1 e^{-h})^q$ for the difference from the
function, which itself is bounded there by the slice estimate.
Both $q$ exceed two. Cauchy's formula now bounds the finite Taylor
operation, with constants allowed to depend on $j,n$. The contour
identity and finite Taylor formula of \cite[\S\S8.3--8.4]{Sewing}
give \eqref{closure:jet} also for these fixed indices. Increasing the
constants and taking successive maxima gives \eqref{closure:product}.
\end{proof}

\subsection{The norm and the closing tests}

Fix constants as in Lemma~\ref{closure:cost}. For a definite choice,
take the least $A$ and successively the least $A_j$ admitting an
extension to such a sequence. Every constraint concerns a finite
prefix. Enlarge the set of diagrams by allowing internal edges with
specified lengths $\tau_e$, twists and operations $E_{e,n_e}$. Each
such edge also records an index $j_e$ with $\tau_e\ge d_{j_e}$.
Call these enlarged diagrams generators. Prescribe shared names and
private blocks on the entire generator. Its weight is the right side
of \eqref{closure:product} with $J$ the set of internal edges.

Pair two generators by matching names, closing the $k$ free rims in
order, and applying the internal operations. As usual a mismatch of
name counts gives zero. Since the resulting partition has no
singletons, Lemma~\ref{closure:cost} bounds the pairing by the product
of the weights. Hence $K$ is symmetric bilinear of norm at most one
on the free weighted $\ell^1$ space. Define $B(k,r)$ as its quotient
by the closed subspace annihilated by every generator test. By
continuity and symmetry the induced form has the same bound and
separates points. Independence on disjoint closed pieces makes the
pairing at $(0,0)$ the product of two scalars. The empty generator
has weight and value one. At $(0,r)$ with $r>0$ a shared name could
never connect to the other side.

\paragraph{Retesting a union.}
The weights multiply under $\boxtimes$. To test $X\boxtimes Y$
against $Z$, test $X$ against the union of $Y$ and $Z$ with their
mutual rims already sewn. The exposed names in this test are precisely
the blocks meeting $X$ and at least one of $Y,Z$. In particular a
block meeting all three occurs just once on the test side. A block
confined to $Y,Z$ is either already private or has at least one mark
on each of those two pieces, so it is a valid private block there.
The resulting closed partition is unchanged. The same argument with
$X,Y$ exchanged proves descent in both variables, and the quotient
norm gives the bilinear contraction. Permutations are isometries by
retesting with their inverses. Shifts on free rims preserve the
generator weight and transpose to the same shifts on opposite rims
since lengths and angles add.

\paragraph{Retesting a closure.}
Sewing \eqref{closure:sew} absorbs an ordinary edge without changing
the weights. For $t>0$ its transpose adds to the test an unmarked
sphere with charts $\zeta,c/\zeta$, $1<c<e^t$, two positive offsets
of sum $t-\log c$, and angles of sum $\theta$. Elimination of the
sphere proves the identity, so the radical is preserved. At $t=0$
we first take $t\downarrow0$ in each pairing of generators. The
physical clearance is still positive, and continuity holds also
with the finitely many internal windows by
\cite[\S\S7--8]{Sewing}. The common weight bound extends convergence
against a fixed test to every input in the free space by approximation.
In particular the closed value for an input in the radical still
vanishes against every test. This gives the contraction $C_{ij}(t,\theta)$
for all $t\ge0$.

These operations commute on disjoint rims, with the indicated name
rules, by equality after every closing test. The same reasoning gives
\begin{equation}\label{closure:move}
 C_{ij}(t,\theta)
 =C_{ij}(0,0) S_i(t,\theta)
 =C_{ij}(0,0) S_j(t,\theta).
\end{equation}
To evaluate a finite graph start with its separate surfaces, using
a shared name for each block on several pieces. Privatize the name
at its last occurrence. Split each edge length into two positive
offsets and a nonnegative extra length, then close all pairs. The
verdict is the single partition test on the sewn surface. A path
using an annulus more than once sees the same sampled partition at
every visit.

\paragraph{Retesting a window error.}
At $t>0$ one can also close by appending an internal $E_n$ edge of
the length and twist in \eqref{closure:sew}. This has norm at most
$w_j(n)$ if $t\ge d_j$. To check descent, add to the test two
unmarked spheres as above joined by an internal $E_n$ edge of length
$t/2$ and twist $\theta$. Give each free end offset $t/8$ and angle
zero, and use $\log c=t/8$ on each sphere. The added length is
$t/2+4(t/8)=t$. The translation rule for \eqref{closure:jet} gives
the same test. The internal edge of the transpose may require a
larger index $j$, which has no effect on the identity of pairings.

For an error on a single free rim, join rim $i$ to one such sphere
by an $E_n$ edge of length $a_i+t/2$ and angle $u_i+\theta$.
Take $\log c=t/4$ and give the new free end offset $t/4$ and angle
zero. Eliminating the sphere gives the same operation on either
side of the pairing. Subtract this error from $S_i(t,\theta)$ and
denote the result by $T_{i,n}(t,\theta)$. On every generator test it
inserts $P_n$ on that rim, and
\begin{equation}\label{closure:window}
 \|T_{i,n}(t,\theta)-S_i(t,\theta)\|
 \le w_j(n) \qquad(t\ge 2d_j).
\end{equation}
All these bounds hold for arbitrary linear combinations with the
quotient norm. This is where the absence of a graph-dependent factor
in Lemma~\ref{closure:cost} is essential.

\subsection{Recovering the projections from ordinary shifts}

Fix a free rim and omit its index. In this subsection write
$\alpha=(\lambda,m)$ for a single order and spin. There is a common
list of these pairs and degree bounds, finite through every order,
for the variable of this rim in all generator tests. Indeed
\cite[\S\S4.1--4.3]{Surface} gives one list by using a sphere with
two holes for an edge. Its auxiliary depth $T$ and twist $\psi$ give
physical length $2T+\log 64$ and angle $2\psi$. Periodicity in
$\psi$ with period $\pi$ leaves only even frequencies, so one halves
both exponents and spins. Reality and nonnegativity follow from
\cite[Theorem~1.1]{Sewing}. Expand all other internal operations as
$I-P_n$. The mixed coefficient formula of \cite[\S8.4]{Sewing} and
translation at the ends show that the same list and degree bounds
suffice with those operations present.

For fixed $n$ the operator $T_n(t,\theta)$ is a finite exponential
polynomial in $t>0,\theta$, using the list through $2n$ with all
lower degrees included. To see this, first test on generators.
Fourier uniqueness separates the spins, and powers of
$\partial_t+\lambda'$ kill the polynomials times $e^{-\lambda't}$
at every unwanted exponent while preserving the degree at the
chosen exponent. Thus the listed functions are independent on any
positive interval times the circle. Finitely many evaluations there
give an invertible matrix. Invert it on the bounded operators at
those samples. The resulting coefficients reconstruct $T_n$ on all
generator tests and hence as an operator.

Let $B_{\alpha,p}$ denote the coefficient of
$e^{-\lambda t+\ii m\theta}t^p$ obtained with a window equal to one
near $\lambda$ on the nonnegative ray. It is zero for absent degrees.
All positive derivatives of the multiplier vanish there, so the
operator is independent of this choice by \eqref{closure:jet} on
generator tests. Thus for every $n$,
\begin{equation}\label{closure:expansion}
 T_n(t,\theta)=
 \sum_{\alpha,p} e^{\ii m\theta} B_{\alpha,p}
       (-\partial_\lambda)^p[e^{-\lambda t}m_n(\lambda)] .
\end{equation}
Only $\lambda\le 2n$ contribute. Translation gives
\[
 S(s,\phi)T_n(t,\theta)=T_n(s+t,\phi+\theta)
                    =T_n(t,\theta)S(s,\phi).
\]
Comparing coefficients on a plateau gives
\begin{equation}\label{closure:translate}
 S(s,\phi)B_{\alpha,p}
 =e^{-\lambda s+\ii m\phi}\sum_{q\ge0}
    \binom{p+q}{p}s^q B_{\alpha,p+q}.
\end{equation}

Each $B_{\alpha,p}$ sends a generator into a finite linear combination
of generators, by the interpolation construction. We can therefore
extract the coefficient at $(\beta,q)$ from the left side of
\eqref{closure:translate} by a second plateau on such an input.
The right side gives
\begin{equation}\label{closure:algebra}
 B_{\beta,q}B_{\alpha,p}
   =\id_{\{\alpha=\beta\}}\binom{p+q}{p}B_{\alpha,p+q}.
\end{equation}
In particular $\Pi_\alpha=B_{\alpha,0}$ are disjoint projections.
On their respective ranges put $N_\alpha=-B_{\alpha,1}$.
Then $N_\alpha$ is nilpotent and
$B_{\alpha,p}=(-N_\alpha)^p\Pi_\alpha/p!$.
All coefficients transpose to themselves for $K$. At different
rims the coefficients commute by the mixed window identity and
interpolation. A projection at just one rim may still have infinite
rank.

\begin{lemma}\label{closure:recovery}
Each $B_{\alpha,p}$ belongs to the operator norm closure of the
linear span of the ordinary shifts $S(t,\theta)$, $t>0$.
\end{lemma}

\begin{proof}
Fix $L>\lambda$ and $h>0$. Choose $n$ with $2n>L$ so large that
the right side of \eqref{closure:window} at $h$ is less than
$e^{-hL}$. Set
\[
 Q=I-\sum_{\beta=(\lambda',m'),\ \lambda'\le2n}\Pi_\beta .
\]
Its range is invariant and $T_n(h,0)$ vanishes there by
\eqref{closure:expansion} and \eqref{closure:algebra}. Hence
$S(h,0)$ has norm at most $e^{-hL}$ on this range. Taking powers
and using contraction for the residual time and twist gives
\begin{equation}\label{closure:tail}
 \|S(t,\theta)Q\|\le\|Q\|\exp(-hL\lfloor t/h\rfloor).
\end{equation}
Only one factor $\|Q\|$ occurs, with $n$ now fixed.

On the range of $I-Q$ use \eqref{closure:translate} at $p=0$. Interpolate
$S(R+s,\theta)$ in $s,\theta$ at fixed samples with $0<s<1$ for
this finite list. For the part on $I-Q$, the coefficient at
$(\alpha,q)$ in the translated variables is
\[
 e^{-\lambda R}\sum_{p\ge q}\binom pq R^{p-q}B_{\alpha,p}.
\]
Undo the translation by replacing $R$ by $-R$ in the polynomial
translation matrix and multiplying by $e^{\lambda R}$. The same
linear combination applied to the full shifts thus recovers
$B_{\alpha,p}$ with error at most a fixed polynomial in $R$ times
$e^{\lambda R}\|Q\|e^{-hL\lfloor R/h\rfloor}$. This tends to zero.
\end{proof}

The closed span of ordinary diagrams is preserved by the shifts,
hence by each $B_{\alpha,p}$ and each $T_n$ by
\eqref{closure:expansion}.
The $P_n$ version of a closure at $t>0$ is
\[
 C_{ij}(t/2,0)T_{i,n}(t/2,\theta)
\]
by elimination on every generator test. Subtracting from ordinary
closure shows that the $E_n$ version maps the closed span of ordinary
diagrams into the corresponding span with two fewer rims.
Now open every internal edge of a
generator into two additional free rims. Allocate a quarter of its
length to each end and use the remaining half for the corresponding
$E_n$ closure. The auxiliary index $j$ can be increased as necessary,
since different admissible choices have identical pairings.
This constructs every generator in the closed span of ordinary
diagrams. Ordinary columns consequently separate, and the algebraic
quotient on ordinary diagrams is exactly the one in
Section~\ref{sec:joint}.

By \eqref{closure:window} and \eqref{closure:expansion} the shifts
are norm continuous in both variables for $t>0$. An ordinary diagram
is $S_i(a_i/2,0)X'$ for the diagram $X'$ with its offset halved.
Thus continuity at time zero holds on ordinary diagrams and extends
by density and contraction to strong continuity everywhere. Rotations
are isometries by inversion. Finally \eqref{closure:move} gives the
claimed closure estimate by replacing $S_i$ by $T_{i,n}$ at positive
time.

\subsection{Identification on joint blocks}

Restore the rim index and let $\alpha=(\rho,\ell)$ be a joint label.
Write $\Pi_\alpha=\prod_i\Pi_{i,(\rho_i,\ell_i)}$ on $B(k,r)$,
and use a superscript $H$ on the corresponding Hilbert projection,
restricted here to the sector with the same $r$.
For ordinary diagrams $X,Y$ we have
\begin{equation}\label{closure:pairing}
 K(\Pi_\alpha X,Y)=f(Y)\Pi_\alpha^H i(X).
\end{equation}
Indeed, insert windows with every $\rho_i$ on a plateau, in the
independent extra shifts $s_i>0,\psi_i$ on $X$. The left side is
the constant polynomial coefficient at $\alpha$ in the resulting
pairing by \eqref{closure:expansion}. The same pairing is the
filtered graph density by elimination, so this is its unweighted
coefficient with the original offsets and angles retained.

To recall why the Hilbert block gives this coefficient, add a
common length $R$ in all slots. At a strict total cutoff $L$
avoiding the orders on both sides, the diagonal compact semigroup
of Section~\ref{sec:joint} has remainder $O(e^{-LR})$ for fixed
extra shifts. On the graph side use \cite[\S\S4.2--4.3]{Surface}
with a strict coordinate cutoff above $L$, then discard all totals
above $L$. At total order $\Lambda<L$ the coefficient of $R^0$
on the Hilbert side is
\[
 \sum_{\alpha:\,\sum_i\rho_i=\Lambda}
 e^{-\rho\cdot s+\ii\ell\cdot\psi}
 f(Y)\exp\!\left(-\sum_i s_iN_i^H\right)\Pi_\alpha^H i(X).
\]
On the graph side it is the sum of the terms of that total evaluated
at lengths $a+b+s$ and angles $u+v+\psi$. Uniqueness in continuous
$R$ identifies them. Separate the characters in $\psi$ and the
exponential polynomials in each $s_i$ as in
Section~\ref{sec:shifts}. This gives equality of the full polynomials
in $s$, in particular their constant coefficients. The comparison
uses the plateau only to extract coefficients on the Banach side.

For a linear combination of projected rows, vanishing is equivalent
to vanishing against all ordinary columns on either side of
\eqref{closure:pairing}. Thus the correspondence
$\Pi_\alpha X\mapsto\Pi_\alpha^H i(X)$ is a well-defined isomorphism
on those spans. The Hilbert span is dense in a finite-dimensional
block, hence is that block. The Banach span is therefore also finite
dimensional and closed in its range, where it is dense. The full
polynomials identify all nilpotent actions. In particular, writing
$H_i=\rho_i I+N_i$ on the block, we have
\[
 \begin{aligned}
 S_i(t,\theta)&=e^{-\rho_i t+\ii\ell_i\theta}\exp(-tN_i),\\
 T_{i,n}(t,\theta)&=S_i(t,\theta)m_n(H_i),\qquad
 m_n(H_i)=\sum_{q\ge0} \frac{m_n^{(q)}(\rho_i)}{q!}N_i^q .
 \end{aligned}
\]
The second identity follows directly from \eqref{closure:expansion}
by the product rule. Since the projections transpose to themselves,
the restrictions of $K$ agree with the bilinear coefficient forms
under this isomorphism.

By \eqref{closure:window}, products of the windows converge in
operator norm to simultaneous positive shifts. They have finite
rank by the joint identification and \eqref{closure:expansion}.
Taking the times down to zero now proves density of the joint blocks.
A vector killed by all joint projections is killed by every window
product, hence by all simultaneous positive shifts, so is zero.

\subsection{Counting dimensions and convergence in nuclear norm}

The estimates so far hold uniformly in the number $r$ of shared
names. On $\mathcal B_k=\bigoplus_{r\ge0}^{\ell^1}B(k,r)$ the
operators act componentwise. Strong continuity follows by truncating
the sum in $r$, and the same interpolation works simultaneously on
all sectors because the list for one edge is common. We give a
dimension estimate on this whole space.

\begin{lemma}\label{closure:dimension}
For fixed $k\ge1$ and $L\ge0$,
\[
 \sum_{\alpha:\,\sum_i\rho_i\le L}\dim \Pi_\alpha\mathcal B_k
 \ \le\ \exp\!\left(C_k\sqrt{1+L}\log^2(2+L)\right).
\]
\end{lemma}

\begin{proof}
By the identification above and Section~\ref{sec:joint}, the left
side is bounded by the translated diagonal rank through $L$ in
\cite[Proposition~4.1]{Surface}. In detail, the original translated
rows span and the original translated columns separate on the finite
sum of blocks through $L$. The diagonal truncation pairs them
through the sum of these projections. Even when several joint labels
have the same total order and spin, its rank counts their entire
dimension. Thus the bound is $B_{h,k}^2 e^{2hL}$ for any $h>0$.

We need the dependence of this transfer bound on a small step $h$.
We show
\begin{equation}\label{closure:thin}
 \log B_{h,k}\le C_k h^{-1}\log^2(2/h),\qquad 0<h\le1 .
\end{equation}
Recall the conditioning on a whole band of Gandolfi
\cite[\S\S4.1 and 5]{Gand} and the connectivity records of
\cite[\S4.1]{Surface}, using the cluster transfer rule of Jacobsen
and Saleur \cite[Appendix~A.1]{JS}. A layer consists of $k$ bands,
each the middle third in log radius of a step $h$. Given the colors
of the layer, let $p$ be the total number of its open components
touching both frontiers of their respective bands. The number of
records is at most
\[
 \Bell(p)^2\,2^p\sum_{r=0}^p (p)_r
 \le \exp\big(C(p+1)\log(p+2)\big),
\]
with falling factorials. The two partitions encode actual joins
through the past and required equalities of marked classes. The
flags specify marked classes and the last sum orders the shared
names. Thus this count already includes every $r$. The transition
kernel relative to layer law times counting measure on records is
bounded by one. A uniform upper bound on the mass of that measure
therefore bounds the Hilbert--Schmidt norm used for $B_{h,k}$.

For one band at radius comparable to $R$, the width is comparable
to $hR$, uniformly for $0<h\le1$. In the quadratic crossing argument
of Aizenman \cite[\S3]{Aiz}, for $p\ge C/h$ take
$J=\lfloor\epsilon hp\rfloor$ disjoint subbands with gaps, of
width comparable to $hR/J$. Cover each middle circle by at most
$M=\lceil C_1 J/h\rceil$ balls of radius a small fixed multiple of
$hR/J$ with slack for the doubled balls inside the subband. Each
traversing path crosses the annulus between one of these balls and
its double. For $p$ distinct traversing components there are disjoint
witnesses. At fixed counts of hits assigned to the balls, the van
den Berg--Kesten inequality and the uniform RSW bound for a closed
circuit give probability at most $(1-c)^p$ even when balls overlap.
There are at most $\binom{p+M}{M}$ assignments of counts. Since
$M/p\le C_1\epsilon+1/p$, the bound
$\binom{p+M}{M}\le(e(p+M)/M)^M$ lets us absorb this factor into
half the exponential loss by choosing $\epsilon$ small and then
$C$ large. These margins are possible also at mesh $\delta$.
The frontier size gives $p\le C_2 R/\delta$ whenever the event
is possible, with $C_2$ uniform for $h\le1$, so
$hR/J\ge\delta/(C_2\epsilon)$.

The subbands are independent and $J\ge\epsilon hp/2$ above the
threshold. Thus the one-band tail is at most $e^{-c' hp^2}$.
A union bound on the $k$ bands gives $k e^{-c_k hp^2}$ for the
total above $C_k/h$. Below this threshold the record bound alone
suffices. Above it use
\[
 C(p+1)\log(p+2)
 \le \tfrac12 c_k hp^2+C'_k h^{-1}\log^2(2/h).
\]
Indeed set $y=hp$, split the logarithm using
$p+2\le (y+2)/h$, and absorb $y\log(2+y)$ and $y\log(1/h)$
into a small multiple of $y^2$ plus $O_k(\log^2(2/h))$.
The remaining Gaussian sum is $O_k(h^{-1/2})$, proving
\eqref{closure:thin}. Taking $h=(1+L)^{-1/2}$ proves the lemma.
\end{proof}

To finish Theorem~\ref{closure:theorem}, write $\|\cdot\|_{\rm nuc}$
for the infimum of $\sum_j\|u_j\|\|g_j\|$ over representations
$Z=\sum_j u_j g_j$ by vectors and continuous linear functionals.
For an operator of finite rank $b$,
\[
 \|Z\|_{\rm nuc}\le b\|Z\|.
\]
Indeed choose a basis of its range maximizing the absolute determinant
in fixed coordinates among $b$ vectors in its closed unit ball.
Replacing one vector shows that each coordinate functional on the
range has norm at most one. Composing those functionals with $Z$
gives the required representation.

Fix $d>0$ and suppress the parameters $t_i\ge d,\theta_i$. In each
slot start with $T_{i,n_0}$ at a fixed $n_0\ge256$ and telescope
using $T_{i,2n}-T_{i,n}$ at $n=2^a n_0$, $a\ge0$. In a product let
$J$ denote the slots with differences and set $n_i=n_0$ in the other
slots. Its operator norm is bounded by
\[
 C_{k,d}\prod_{i\in J}\exp(-c_d n_i/\log n_i)
\]
by \eqref{closure:window}. Its range lies in the sum of the joint
blocks through total order $4\sum_i n_i$. By
Lemma~\ref{closure:dimension}, with $M=\max_i n_i$ the logarithm
of this rank bound is $O_k(\sqrt{1+M}\log^2(2+M))=o(M/\log M)$.
Once $M>n_0$ a difference in a largest slot supplies the loss
$\exp(-c_d M/\log M)$. There are at most
$O_k((1+\log M)^k)$ choices at that maximum. The products therefore
sum absolutely in nuclear norm. Their rectangular sums telescope,
and their operator norm limit is the simultaneous shift.

For independent final cutoffs $N_i\ge n_0$, stop each dyadic list
at $n_i\le N_i<2n_i$ and append $T_{i,N_i}-T_{i,n_i}$ there.
Each appended difference satisfies the same bounds as the dyadic
difference at $n_i$, including the rank restriction in a product.
Every omitted or appended product has a difference at index at
least $\min_i N_i/2$. The same summable majorant, allowing one
extra choice per slot, bounds their sum by a tail tending to zero.
This proves uniform nuclear convergence on $\mathcal B_k$ and on
each sector. The grouping into smooth window differences is used
throughout. The result gives no convergence assertion for sharp
cutoffs, nor does the finite-block identification equate the two
completed norms. In Section~\ref{sec:cups} we use
\eqref{closure:move} on the finite blocks to describe the functional
that closes a pair of rims.
\section{Closing a handle and taking a trace}\label{sec:cups}

An unmarked sphere with two sewing disks acts on one rim by radial
propagation. Closing its own rims gives an unmarked torus, of mass one
at every modulus. We first compare these two uses of the sphere one
spectral label at a time. Projecting the sphere to a nonvacuum label
and undoing the propagation there gives a state that acts by the
identity on that one-rim block and has closure zero.
This will give a lower bound on the dimension of the two-rim space.
We then ask how much of a marked torus amplitude can be recovered
if we retain the operators on \emph{all} one-rim spaces. A pair of
marks on a degenerating sphere will exhibit the information lost
when these operators preserve the given shared names.

\subsection{A two-rim state for each label}

We use the spaces $B(k,r)$ of Section~\ref{sec:closure}. Write
\[
 U_j(t,\theta)=S_j(t)R_j(\theta),\qquad
 C^\circ_{ij}=C_{ij}(0,0).
\]
Thus $C^\circ_{ij}$ still uses both positive offsets on a diagram.
The two ways of allocating additional length and twist give
\begin{equation}\label{cups:allocation}
 C_{ij}(t,\theta)
 = C^\circ_{ij}U_i(t,\theta)
 = C^\circ_{ij}U_j(t,\theta).
\end{equation}
Use $\alpha=(\rho,\ell)$ for a label on a single rim and
$\Pi_{j,\alpha}$ for its projection there. On its range,
\[
 U_j(t,\theta)
 =e^{-\rho t+\ii\ell\theta}\exp(-tN_{j,\alpha}),
 \qquad N_{j,\alpha}\ \text{nilpotent}.
\]
The nilpotence bound at a fixed label applies even with other rims
free. Only the simultaneous ranges at all rims need be finite
dimensional.

By the coefficient extraction of Section~\ref{sec:closure},
\eqref{cups:allocation} implies
\begin{align*}
 C^\circ_{ij}\Pi_{i,\alpha}
   &= C^\circ_{ij}\Pi_{j,\alpha},\\
 C^\circ_{ij}N_{i,\alpha}\Pi_{i,\alpha}
   &= C^\circ_{ij}N_{j,\alpha}\Pi_{j,\alpha}.
\end{align*}
Indeed the same linear combinations of real shifts and twists recover
each coefficient in the two slots in operator norm. Multiplication by
$\Pi_{j,\beta}$ in the first identity shows that unequal labels give
zero. The spins must agree with the same sign because the two angles
add in the sewing parameter and the pairing is bilinear. Shifts on
the remaining rims pass through the closure, as do their coefficient
operators. Likewise, shifting a rim of a disjoint union amounts to
shifting that factor before taking the union. Thus these operations
carry joint blocks to the prescribed blocks on the surviving rims.

For $E\in B(2,0)$ and $X\in B(k,r)$ let $I_i(E)X$ denote the
insertion obtained by joining rim $i$ of $X$ to the first rim of $E$
at zero extra length and twist. Place the second rim of $E$ in
position $i$ and keep all names of $X$. The bound
$\|I_i(E)X\|\le\|E\|\|X\|$ follows from the union and closure bounds.
In $Y\boxtimes E$ below, put the rims of $E$ in positions $i,j$ and
those of $Y$ in the remaining positions.

\begin{proposition}[The cup at a fixed label]\label{cups:cup}
For each $\alpha$ there is a state
$\eta_\alpha\in B(2,0)_{\alpha,\alpha}$ such that
\begin{align}
 K(C^\circ_{ij}\Pi_{i,\alpha}X,Y)
   &=K(X,Y\boxtimes\eta_\alpha),
       \label{cups:transpose}\\
 I_i(\eta_\alpha)X&=\Pi_{i,\alpha}X,
       \label{cups:insert}\\
 C^\circ_{12}\eta_\alpha&=
 \begin{cases}
  1 &\text{if }\alpha=(0,0),\\
  0 &\text{otherwise}.
 \end{cases} \label{cups:value}
\end{align}
Here $X\in B(k,r)$, and in \eqref{cups:transpose} we have $k\ge2$
and $Y\in B(k-2,r)$. The same state works for all $k,r$.
\end{proposition}

\begin{proof}
For $s>0$ take an unmarked sphere $A_s$ with sewing coordinates
$\zeta,c/\zeta$, where $1<c<e^s$. Give the rims zero angles and
positive offsets $b_1,b_2$ with $b_1+b_2+\log c=s$.
If the two exterior coordinates are $y_1,y_2$ and the
sewing parameters are $p_1,p_2$, eliminating $\zeta$ gives
\[
 y_1y_2=p_1p_2/c.
\]
Consequently the state depends only on $s$. This follows by testing
against all ordinary two-rim exteriors, which separate by
Section~\ref{sec:closure}. The same elimination gives
\begin{align}
 U_1(t,\theta)A_s&=U_2(t,\theta)A_s,\qquad
 U_1(t,0)A_s=A_{s+t},\label{cups:legs}\\
 K(C_{ij}(s,0)X,Y)&=K(X,Y\boxtimes A_s),\qquad
 I_i(A_s)X=U_i(s,0)X .\label{cups:sphere}
\end{align}
For the insertion identity one can test the retained rim together
with every other free rim of $X$. The equations hold first on
diagrams and extend by continuity.

The first identity of \eqref{cups:legs} equates the two projections
on $A_s$. Since the projections commute,
$\Pi_{1,\alpha}A_s=\Pi_{1,\alpha}\Pi_{2,\alpha}A_s$.
For each slot $j$ put
\[
 D_{j,\alpha}(s)=e^{\rho s}\exp(sN_{j,\alpha})\Pi_{j,\alpha}.
\]
This bounded operator uses a finite polynomial on the projected
range, with $U_j(s,0)D_{j,\alpha}(s)=\Pi_{j,\alpha}$.
Define the cup by
\begin{equation}\label{cups:def}
 \eta_\alpha=D_{1,\alpha}(s)A_s .
\end{equation}
The second identity of \eqref{cups:legs} gives
$D_{1,\alpha}(s+t)A_{s+t}=D_{1,\alpha}(s)A_s$. This proves
independence of $s$ without a backwards shift on the full space.
Either leg can be used in \eqref{cups:def} by equality of the
coefficient operators on $A_s$.

The projections and nilpotent coefficients transpose to themselves
under $K$, so $D_{j,\alpha}(s)$ does too. Apply the first identity of
\eqref{cups:sphere} to $D_{i,\alpha}(s)X$. Its left side becomes
$K(C^\circ_{ij}\Pi_{i,\alpha}X,Y)$ by \eqref{cups:allocation}.
On the right, transposition places $D_{1,\alpha}(s)$ on the
sphere factor. This proves \eqref{cups:transpose}. For
\eqref{cups:insert} use the second leg in \eqref{cups:def}. Its
coefficient operators act on the retained rim, hence
\[
 I_i(\eta_\alpha)X
   =D_{i,\alpha}(s)I_i(A_s)X
   =D_{i,\alpha}(s)U_i(s,0)X
   =\Pi_{i,\alpha}X .
\]

Finally, for $s>0$ the pairing
$K(U_1(t,\theta)A_{s/2},A_{s/2})$ equals one for every $t,\theta$.
The surface is an unmarked torus
\cite[Theorem~A.1]{Surface}. Take the constant polynomial
coefficient at $\alpha$ in the additional variables $t,\theta$.
Writing $\mathbf 0=(0,0)$, we obtain
\[
 \id_{\{\alpha=\mathbf 0\}}
   =K(\Pi_{1,\alpha}A_{s/2},A_{s/2})
   =C^\circ_{12}\Pi_{1,\alpha}A_s
   =C^\circ_{12}U_1(s,0)\eta_\alpha .
\]
Here the middle equality uses \eqref{cups:sphere} with no remaining
rims. Strong continuity as $s\downarrow0$ gives \eqref{cups:value}.
\end{proof}

For positive time the cups compute the partial closure. With
the smooth windows $m_n$ of \cite[Section~7.1]{Disk} one has
\begin{equation}\label{cups:window}
 C_{ij}(t,\theta)=
 \lim_{n\to\infty}\sum_{\alpha=(\rho,\ell)}
 e^{-\rho t+\ii\ell\theta}
 C^\circ_{ij}\exp(-tN_{i,\alpha})
 m_n(\rho I+N_{i,\alpha})\Pi_{i,\alpha}.
\end{equation}
Here $m_n(\rho I+N)=\sum_{a\ge0}m_n^{(a)}(\rho)N^a/a!$, a finite
sum by nilpotence. The label sum is finite for each $n$ and
\eqref{cups:transpose} evaluates every summand against an arbitrary
remaining exterior, since the input to $C^\circ_{ij}$ already lies in
the projected range. By \eqref{cups:allocation} and the operator norm
estimate of Section~\ref{sec:closure}, the error is at most
$C_d\exp(-c_d n/\log n)$ for $t\ge d>0$, uniformly in $\theta$.
This estimate uses the window on one rim as a whole. It requires no
summation of the norms of the individual projections.

\subsection{The dimension of a private block}

The argument here is the neck-cutting test of Khovanov
\cite[Sections~2.3 and 2.5, especially the remark on p.~21]{Khovanov}.
A decomposition of the tube into a basis and a dual basis forces
its closure to equal the dimension. We apply this test to a single
radial label after removing the auxiliary lengths on that block.

Write $V_\alpha=\Pi_{1,\alpha}B(1,0)$. All marks in this space
belong to private blocks. If $u,v,w\in B(1,0)$, then
\begin{equation}\label{cups:rankone}
 I_1(u\boxtimes v)w=K(w,u)v,\qquad
 C^\circ_{12}(u\boxtimes v)=K(u,v).
\end{equation}
In fact the first operation closes $u$ against $w$ and leaves $v$
free. With no shared names the scalar factors out by independence
on disjoint unions. This calculation extends from ordinary diagrams
by the bounds on the operations.

\begin{proposition}\label{cups:excess}
The disjoint union map embeds $V_\alpha\otimes V_\alpha$ in
$B(2,0)_{\alpha,\alpha}$. Whenever $\alpha\ne\mathbf 0$ and
$V_\alpha\ne0$, its image omits $\eta_\alpha$ and
\[
 \dim B(2,0)_{\alpha,\alpha}\ \ge\ (\dim V_\alpha)^2+1 .
\]
\end{proposition}

\begin{proof}
The restriction of $K$ to $V_\alpha$ is nondegenerate. Indeed, for
$u\in V_\alpha$ we have $K(u,w)=K(u,\Pi_{1,\alpha}w)$ for every
$w$. The map from $V_\alpha\otimes V_\alpha$ to endomorphisms of
$V_\alpha$ in \eqref{cups:rankone} is therefore an isomorphism.
Since it factors through disjoint union, this proves injectivity.

Take a basis $(v_b)$ of $V_\alpha$ and its $K$-dual basis $(v^b)$.
The unique product sum in this image inducing the identity is
\[
 E_\alpha=\sum_b v^b\boxtimes v_b .
\]
By \eqref{cups:insert} the cup induces the same identity.
For $\alpha\ne\mathbf 0$, closing the two candidates gives
\[
 C^\circ_{12}E_\alpha=\sum_b K(v^b,v_b)=\dim V_\alpha,\qquad
 C^\circ_{12}\eta_\alpha=0
\]
by \eqref{cups:rankone} and \eqref{cups:value}. Hence for
$V_\alpha\ne0$ the cup supplies an additional independent vector.
\end{proof}

Even allowing arbitrary private one-rim factors in a finite sum
cannot produce this cup. Projecting the two rims to $\alpha$
projects each factor separately. The argument also applies to a
norm limit of such sums since the projected image is finite
dimensional. Section~\ref{sec:tori} provides examples at every label
\[
 \alpha_n=\left(\frac{(4n+8)^2-1}{12},0\right),
 \qquad n=2,3,\ldots .
\]
Indeed the nonzero constant coefficient on the two marked tori
forces a nonzero private one-rim block by the comparison in
Section~\ref{sec:closure}. The first of these labels is $(85/4,0)$.

\subsection{The ordinary trace on one rim}

The same discrepancy persists when the positive-time propagator is
traced on $B(1,0)$. Since this is a Banach space, we first justify
that the nuclear trace used here is intrinsic. Choose a finite-rank
window $F_j$ approximating $S_1(1/j)$ within $1/j$ in operator norm
by Section~\ref{sec:closure}. The operators $F_j$ are uniformly
bounded and converge strongly to the identity. For a nuclear
operator $Z$ on $B(1,0)$ with representation
\[
 Zw=\sum_b f_b(w)u_b,\qquad
 \sum_b\|f_b\|\|u_b\|<\infty ,
\]
the ordinary finite-rank trace gives
\[
 \operatorname{Tr}(F_j Z)
   =\sum_b f_b(F_j u_b)
   \ \longrightarrow\ \sum_b f_b(u_b).
\]
The first equality follows by restricting to the finite-dimensional
range of $F_j$ and summing the absolutely convergent series there.
The limit uses uniform boundedness and dominated convergence. Thus
the last sum is independent of the representation of $Z$ and its
absolute value is bounded by the nuclear norm.

For $t>0$, Section~\ref{sec:closure} gives nuclear norm convergence
of the windows for $S_1(t)$. On a single block, terms of positive
degree in $N_{1,\alpha}$ have trace zero. We obtain
\begin{align}
 \operatorname{Tr}_{B(1,0)} S_1(t)
 &=\lim_{n\to\infty}
   \sum_{\alpha=(\rho,\ell)}
   e^{-\rho t}m_n(\rho)\dim V_\alpha \notag\\
 &=\sum_{\alpha=(\rho,\ell)}e^{-\rho t}\dim V_\alpha
 >1 .\label{cups:trace}
\end{align}
Indeed the dimensions through order $L$ sum to at most
$\exp(O(\sqrt{1+L}\log^2(2+L)))$ by Section~\ref{sec:closure}.
Grouping into unit intervals proves absolute summability at every
$t>0$. The orders are real, and $0\le m_n\le1$ with $m_n$ eventually
one at each fixed order \cite[Section~7.1]{Disk}. The vacuum has
dimension one by Section~\ref{sec:joint}, and the labels above
contribute strictly positive terms. The same multiplicity sum gives
the Hilbert trace on the private sector by
Section~\ref{sec:joint}. The sphere $A_t$ realizing this propagation
in \eqref{cups:sphere} has physical closure one. The trace comparison
uses the common finite blocks and needs no identification of the
completed spaces.

\subsection{The operators preserving all shared names}

We now keep every shared count. Set
\[
 \mathcal E=\bigoplus_{r\ge0}^{\ell^1}B(1,r),\qquad
 L_X w=I_1(X)w\quad (X\in B(2,0),\ w\in B(1,r)).
\]
In this operation all the names of $w$ pass unchanged to the output.
Every mark of $X$ retains its original private demand. Thus
$L_X$ records the matrix elements obtained by putting a one-rim
input on the first rim and a one-rim test of the same count on the
second. The bound $\|L_X\|_{\mathcal E\to\mathcal E}\le\|X\|$
holds simultaneously for all counts. Write $S(s)$ for the
one-rim shift on $\mathcal E$ and $\|\cdot\|_{\mathrm{nuc}}$ for
the Banach nuclear norm.

\begin{theorem}[Connected spheres and their projections]\label{cups:connected}
There are connected spheres $X_R$ with two free rims and a single
private pair of marks, with fixed positive rim offsets $a_1,a_2$,
such that as $R\to\infty$,
\begin{align}
 \|L_{X_R}\|_{\mathcal E\to\mathcal E}&\longrightarrow0,\qquad
 \|L_{X_R} S(s)\|_{\mathrm{nuc}}\longrightarrow0
       \quad(s>0), \label{cups:operatorlimit}\\
 C_{12}(t,0)X_R&\longrightarrow
 C_{\mathrm{sph}}e^{-x(a_1+a_2+t)}>0
       \quad(t>0).\label{cups:toruslimit}
\end{align}
Here $x=5/48$ and $C_{\mathrm{sph}}$ is the sphere two-point density
at $0,\infty$ in the frames $z,1/z$. Fix $t>0$. No linear functional
continuous in operator norm gives the torus closure from $L_{X_R}$
on all these spheres. For each fixed $s>0$ the same holds in nuclear
norm for the data $L_{X_R}S(s)$.

Put $\gamma=(x,0)$ and $P=\Pi_{1,\gamma}\Pi_{2,\gamma}$.
On the linear span of the $PX_R$ the map $X\mapsto C_{12}(t,0)X$
does not even factor algebraically through $X\mapsto L_X$.
\end{theorem}

\begin{proof}
\emph{The limiting pair.}
Take two spheres with coordinates $z_1,z_2$, each with its unit
sewing disk about zero, offset $a_i$ and angle zero. Place a mark at
each infinity with frame $1/z_i$. Require the two marks to form
\emph{one} private block across the components. Call this diagram
$X_\infty\in B(2,0)$.

For any ordinary one-rim input $w$ and test $v$ with $r$ shared
names, the scalar $K(L_{X_\infty}w,v)$ vanishes. After both
sewings the two marked spheres still lie in distinct connected
components. Matching a name prescribes a connection event on the
surface and creates no path between components. The private pair
therefore has zero mass \cite[Theorem~A.1]{Surface}. By separation
and density this proves $L_{X_\infty}=0$ on $\mathcal E$.
Figure~\ref{cups:figure} shows the two ways to test the pair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   spherepart/.style={circle,draw=ink,fill=ink!4,minimum size=8mm,inner sep=0pt},
   test/.style={draw=ink,rounded corners=2pt,minimum size=7mm,inner sep=1pt},
   seam/.style={draw=sea,line width=1.4pt},
   demand/.style={draw=clay,line width=1pt,densely dashed}]
 \begin{scope}
  \node[test] (in) at (-2.4,0) {$w$};
  \node[spherepart] (a) at (-.95,0) {$a$};
  \node[spherepart] (b) at (.95,0) {$b$};
  \node[test] (out) at (2.4,0) {$v$};
  \draw[seam] (in)--(a);
  \draw[seam] (b)--(out);
  \draw[demand] (a.north) to[out=55,in=125] (b.north);
  \node at (0,-.9) {$K(L_{X_\infty}w,v)=0$};
 \end{scope}
 \begin{scope}[xshift=6.25cm]
  \node[spherepart] (c) at (-.95,0) {$a$};
  \node[spherepart] (d) at (.95,0) {$b$};
  \draw[seam] (c)--(d);
  \draw[demand] (c.north) to[out=55,in=125] (d.north);
  \node at (0,-.9) {$C_{12}(t,0)X_\infty>0$};
 \end{scope}
\end{tikzpicture}
\caption{The circles stand for the spheres carrying the marks $a,b$.
The dashed arc asks for membership in one cluster. Only solid
segments sew surfaces. At left each sphere is attached to a
separate one-rim diagram. At right the two spheres are sewn
directly to one another.}
\label{cups:figure}
\end{figure}

Direct closure uses $z_1z_2=p$ with $p=e^{-a_1-a_2-t}$.
In the global coordinate $z=z_1$ the two marks now have frames
$1/z$ at infinity and $z/p$ at zero. The frame change multiplies
the mass by $|p|^x$ \cite[Section~3.1 and Theorem~A.1]{Surface}.
Hence
\begin{equation}\label{cups:pair}
 C_{12}(t,0)X_\infty=C_{\mathrm{sph}}e^{-x(a_1+a_2+t)} .
\end{equation}
This density is positive since the resulting sphere is connected.

In fact $PX_\infty=X_\infty$. To see this, test against any
ordinary two-rim exterior with coordinates $y_i$. In the sewn
surface $z_i y_i=p_i$ the cap from sphere $i$ simply supplies the
mark at $y_i=0$ with frame $y_i/p_i$. With the pair demand
unchanged, a shift $(s,\phi)$ on this rim replaces $p_i$ by
$p_i e^{-s+\ii\phi}$. Frame covariance and separation give
\[
 U_i(s,\phi)X_\infty=e^{-xs}X_\infty\qquad (i=1,2).
\]
The constant coefficient at $(x,0)$ is thus $X_\infty$ on both
rims. This proves the assertion about $P$.

\emph{A connected approximation.}
Add one small sewing disk to each sphere, disjoint from the unit
disk and the mark, and fix positive offsets on the two new rims
$3,4$, with zero angles. Let $Z\in B(4,0)$ be the resulting
diagram and set
\[
 X_R=C^\circ_{34}U_3(R,0)Z .
\]
Joining the added disks makes a connected sphere. Closing its two
original rims makes a torus.

We verify convergence in the norm of $B(2,0)$, since convergence of
each fixed matrix element would give no uniform estimate over the
one-rim sectors. Take a window for $U_3(1,0)$ whose operator norm
error is some $q<1$ on $B(4,0)$. Let $Q$ be the identity minus
the sum of the slot-$3$ projections through the upper end of this
window. By Section~\ref{sec:closure} the window vanishes on the
invariant range of $Q$, so
\[
 \|U_3(R,0)Q\|\le\|Q\| q^{\lfloor R\rfloor}.
\]
The other part is a finite sum of operator polynomials in $R$
times $e^{-\rho R}$. The positive orders tend to zero. At order
zero the polynomial is constant by boundedness of the shifts,
since all orders are real and we are taking zero twist. It follows
that $X_R$ has a norm limit.

To identify it, pair with any fixed ordinary two-rim exterior $Y$
and sew the original two rims first. The only remaining variable
is the length of the added neck. On this fixed normalization the
constant term is the density with the added disks capped
\cite[Theorem~1.2 and Section~4.2]{Surface}. Capping restores
the original pair with its private demand, so
\[
 \lim_{R\to\infty} K(X_R,Y)=K(X_\infty,Y).
\]
The density here is taken at each fixed geometry before the limit
in $R$. Separation identifies the norm limit as $X_\infty$.

\emph{The two conclusions.}
We have $\|L_{X_R}\|\le\|X_R-X_\infty\|\to0$. At fixed $s>0$
the shift $S(s)$ is nuclear on the whole sum $\mathcal E$ by
Section~\ref{sec:closure}, and
\[
 \|L_{X_R} S(s)\|_{\mathrm{nuc}}
 \le \|X_R-X_\infty\|\,\|S(s)\|_{\mathrm{nuc}} .
\]
Continuity of closure and \eqref{cups:pair} give
\eqref{cups:toruslimit}. Any continuous linear functional of
the indicated operator data would tend to zero along this family.

Finally $PX_R\to PX_\infty=X_\infty$ in a finite-dimensional
joint block. The linear span of the $PX_R$ is therefore closed
and contains $X_\infty$. On that span $0$ and $X_\infty$ induce
the same one-rim operator and have different closures by
\eqref{cups:pair}. This gives the algebraic obstruction.
\end{proof}

For the connected spheres themselves the argument uses continuity.
The algebraic conclusion concerns the span of the \emph{projected}
spheres. In both assertions the operator carries
the given names through the sewing. A procedure that exposes marks
of a private block as new shared names would supply different data
and falls outside the theorem.
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}